\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsfonts,amsthm,mathtools}
\usepackage{aliascnt}
\usepackage{geometry}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{array}
\usepackage{xcolor}
\usepackage{hyperref}
\usepackage{bookmark}
\usepackage[nameinlink,capitalize]{cleveref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdftitle={Finite Valuation Words and Terminal Obstructions for the Accelerated Syracuse Map},
  pdfauthor={Tosho L. Karadzhov}
}

\setlist[itemize]{leftmargin=2.2em}
\setlist[enumerate]{leftmargin=2.2em}

\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}
\newtheorem{definition}[definition]{Definition}
\aliascntresetthe{definition}
\newaliascnt{conjecture}{theorem}
\newtheorem{conjecture}[conjecture]{Conjecture}
\aliascntresetthe{conjecture}
\newaliascnt{problem}{theorem}
\newtheorem{problem}[problem]{Problem}
\aliascntresetthe{problem}
\newaliascnt{axiom}{theorem}

\aliascntresetthe{axiom}
\theoremstyle{remark}
\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}

\crefname{theorem}{Theorem}{Theorems}
\Crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\Crefname{definition}{Definition}{Definitions}
\crefname{conjecture}{Conjecture}{Conjectures}
\Crefname{conjecture}{Conjecture}{Conjectures}
\crefname{problem}{Problem}{Problems}
\Crefname{problem}{Problem}{Problems}
\crefname{axiom}{Axiom}{Axioms}
\Crefname{axiom}{Axiom}{Axioms}
\crefname{remark}{Remark}{Remarks}
\Crefname{remark}{Remark}{Remarks}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Ztwo}{\mathbb Z_2}

\newcommand{\Odd}{\mathcal O}
\newcommand{\Syr}{\operatorname{Syr}}
\newcommand{\Col}{\operatorname{Col}}
\newcommand{\nuTwo}{\nu_2}

\title{Finite Valuation Words and Terminal Obstructions\\
for the Accelerated Syracuse Map}
\author{Tosho L. Karadzhov\\
\small Independent Researcher, Sofia, Bulgaria}
\date{July 4, 2026}

\begin{document}
\maketitle

\begin{abstract}
We develop a finite-word obstruction framework for the accelerated Syracuse map on
positive odd integers.  A finite valuation word determines an exact iterate
formula and a unique realization class modulo a power of two; compatible infinite
prefixes define a natural two-adic inverse-limit object together with least
positive representatives.  The first part records the exact finite-word
congruence machinery, finite-descent equivalence, terminal-surplus identity,
terminal-ceiling break criterion, bad-prefix windows, activated density collapse,
stabilization criterion, and strict-jump bookkeeping.  The second part uses these
tools to isolate terminal obstruction classes for a hypothetical counterexample:
a bounded branch leading to a nontrivial accelerated cycle, and an unbounded
eventual no-jump branch, successively reduced through a chain of geometric and
combinatorial normal forms to a packet-surplus compensation target.  The
resulting reduction spine is lossless: Collatz follows from exclusion of
nontrivial accelerated cycles together with a packet-surplus, or stronger
record-ladder, compensation theorem for the unbounded branch.  As a closed
module, we include a closed class-exclusion theorem showing that no eventually
periodic infinite low-surplus valuation chain is realized by a positive odd
integer.  On the bounded branch, we
further record, as an explicit unproved roadmap step, that the terminal-ceiling
strict-jump obstruction reduces to a single recurrent valuation-mismatch
statement.  This manuscript proves the architecture stated in its theorems,
propositions, lemmas, and corollaries; it states the remaining terminal
exclusions explicitly as problems, conjectures, or roadmap steps, and does not
claim a completed proof of the full Collatz conjecture.
\end{abstract}

\noindent\textbf{Keywords.} Collatz conjecture; \(3x+1\) problem; accelerated Syracuse map; valuation words; terminal obstructions; terminal surplus; terminal ceilings; bad-prefix windows; inverse limits; least positive representatives; strict jumps; no-jump tails; deficit coding; dyadic scale walk; packet compensation; record ladders; suffix stress; logarithmic shallow returns; base-scale localization; exponential length cost; long quiet packets; neutral cores; rotation-window pruning; continued-fraction returns; boundary corridors; middle escape; selected-scale near returns; low-surplus chains.

\tableofcontents

\section{Introduction}
\label{sec:introduction}

The Collatz problem asks whether every positive integer eventually reaches
\(1\) under
\[
  \Col(N)=
  \begin{cases}
    N/2, & N\equiv 0 \pmod 2,\\
    3N+1, & N\equiv 1 \pmod 2.
  \end{cases}
\]
After deleting the forced even steps, the problem is equivalently studied on the
positive odd integers by the accelerated Syracuse map
\[
  \Syr(n)=\frac{3n+1}{2^{\nu_2(3n+1)}}.
\]
This paper attacks the obstruction side of the problem through finite valuation
words.  A finite valuation word records the successive exponents of \(2\)
removed in an accelerated orbit segment.  Such words carry exact arithmetic
information: they determine finite-iterate formulas, a unique residue class of
realizing initial values, and height windows for prefixes that have not yet
descended below their starting value.

The purpose of the present paper is not to repackage the completed class-exclusion theorem
of the companion Paper A as a proof of Collatz.  Its purpose is to build a self-contained
finite-word and terminal-obstruction framework for the remaining global problem.
The paper identifies the exact objects that a hypothetical counterexample must
produce after the finite-word, ceiling, least-representative, and scale-packet
reductions have all been applied.

The main reduction principle is the following.  A counterexample must be either a
nontrivial accelerated cycle or an unbounded terminal no-jump escape.  The
bounded case is represented by an explicit cycle certificate
\[
  n_0=\frac{B_m}{2^{K_m}-3^m},
\]
attached to a periodic valuation word.  The unbounded case is represented by an
eventual no-jump tail whose least representatives remain terminal-ceiling
compatible and whose scale-packet surplus escapes every finite bound.  Thus the
full closure problem is reduced to two terminal fronts: exclusion of nontrivial
accelerated cycles and exclusion of unbounded packet-compensating no-jump tails.

\subsection*{Unconditional contributions}

The unconditional parts proved in the paper are the following.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item Exact finite-iterate and congruence formulas for finite valuation words.
  \item A finite-descent equivalence reducing Collatz to the assertion that every
  odd \(n>1\) has an accelerated iterate below \(n\).
  \item A terminal-surplus identity rewriting descent as the exact renewal
  inequality
  \[
    A_m>1+\frac1{3n}\sum_{i=0}^{m-1}A_i.
  \]
  \item A terminal-ceiling identity rewriting one-step descent as the exact break
  condition
  \[
    a_m>\log_2\left(3\frac{\Syr^m(n)}{n}+\frac1n\right).
  \]
  \item Exact bad-prefix windows, activated density collapse,
  least-representative stabilization, and strict-jump bookkeeping.
  \item A strict-jump/no-jump trap showing that a true counterexample must
  eventually appear as a non-fixed no-jump tail whose least representatives are
  terminal-ceiling compatible.
  \item Deficit coding, dyadic scale-walk, scale-up block, scale-packet budget,
  record-ladder reductions, an amplification split, suffix-stress pruning, and base-scale localization for the unbounded terminal
  branch.
  \item A lossless two-front reduction: Collatz follows from nontrivial cycle
  exclusion together with a packet-surplus, or stronger record-ladder,
  compensation theorem on the unbounded branch.
  \item A closed class-exclusion module: no eventually periodic infinite
  low-surplus valuation chain is realized by a positive odd integer.
\end{enumerate}

\subsection*{What is not claimed}

The paper does not claim a proof of the full Collatz conjecture.  The remaining
terminal fronts are stated explicitly as problems, conjectures, or roadmap
steps: exclusion of
nontrivial accelerated cycles, exclusion of arbitrary nonperiodic low-surplus
realization beyond the closed eventually periodic subclass, exclusion of
post-activation singleton survivors, and packet-surplus compensation for the
unbounded terminal branch.  Conditional gateway theorems and propositions
explain how these targets would imply Collatz, but they are not used as
established facts.

\subsection*{Organization}

\cref{sec:dynamics,sec:normal-form,sec:finite-descent,sec:terminal-surplus,sec:terminal-ceiling}
contain the bridge from Collatz to finite valuation words, terminal surplus, and
terminal ceiling inequalities.  \Cref{sec:cycle-obstruction,sec:admissible-paths,sec:density-after-activation,sec:activation-incompatibility}
develop the finite-word window, density, and inverse-limit theory.
\Cref{sec:stabilization-jump-calculus,sec:strict-jump-traps} give the
least-representative stabilization and strict-jump mechanisms.
\Cref{sec:terminal-obstruction-dichotomy,sec:deficit-coding,sec:scale-walk,sec:scaleup-blocks,sec:scale-packet-budget,sec:packet-compensation-core}
treat the unbounded terminal branch and its packet/record-ladder reductions.
\Cref{sec:amplification-splitting} gives the first amplification split of the
escape front into multiplicative-surplus and offset-dominance channels.
\Cref{sec:reduction-spine} records the final dependency map, while
\cref{sec:eventually-periodic-class,sec:status} state the closed low-surplus
class theorem and final status.

\subsection*{Status discipline}

Every theorem, proposition, lemma, and corollary below is intended as an
unconditional statement unless explicitly introduced as part of a roadmap or
conditional closure scheme.  Every unproved terminal assertion is labelled as a
\emph{Problem}, a \emph{Conjecture}, or is explicitly flagged in the text as a
roadmap step.  The manuscript should therefore be read as a finite-word
reduction and obstruction framework for the full problem, not as a completed
proof of Collatz.

\section{The accelerated Syracuse dynamics}
\label{sec:dynamics}

\begin{definition}[Accelerated Syracuse map]
For \(n\in \Odd\), define
\[
  a(n):=\nuTwo(3n+1),
  \qquad
  \Syr(n):=\frac{3n+1}{2^{a(n)}}.
\]
The integer \(a(n)\geq 1\) is called the \emph{valuation jump} of \(n\).
\end{definition}

The basic iteration notation is
\[
  n_0=n,
  \qquad
  n_{j+1}=\Syr(n_j),
  \qquad
  a_j=a(n_j)=\nuTwo(3n_j+1).
\]
For \(m\geq 1\) set
\[
  K_m:=\sum_{j=0}^{m-1}a_j,
  \qquad
  K_0:=0.
\]
The word
\[
  \mathcal W_m(n):=(a_0,a_1,\ldots,a_{m-1})
\]
is the length-\(m\) valuation word attached to the orbit segment starting at \(n\).

\section{Exact valuation-word normal form}
\label{sec:normal-form}

\begin{definition}[Offset polynomial attached to a valuation word]
For a length-\(m\) valuation word \(\mathcal W=(a_0,\ldots,a_{m-1})\), define partial sums
\[
  K_i=a_0+\cdots+a_{i-1},\qquad K_0=0,
\]
and define
\[
  B_m(\mathcal W):=
  \sum_{i=0}^{m-1}3^{m-1-i}2^{K_i}.
\]
\end{definition}

\begin{theorem}[Exact finite-iterate formula]
\label{thm:iterate-formula}
Let \(n\in\Odd\), and let \(n_j=\Syr^j(n)\).  Then for every \(m\geq 1\),
\[
  n_m=
  \frac{3^m n+B_m(\mathcal W_m(n))}{2^{K_m(n)}}.
\]
\end{theorem}

\begin{proof}
For \(m=1\), the identity is exactly
\[
  n_1=\frac{3n+1}{2^{a_0}},
\]
with \(B_1=1\) and \(K_1=a_0\).  Assume the formula holds for \(m\).  Then
\[
  n_{m+1}
  =\frac{3n_m+1}{2^{a_m}}
  =\frac{3(3^mn+B_m)+2^{K_m}}{2^{K_m+a_m}}.
\]
Thus
\[
  n_{m+1}
  =\frac{3^{m+1}n+(3B_m+2^{K_m})}{2^{K_{m+1}}}.
\]
Since
\[
  3B_m+2^{K_m}
  =\sum_{i=0}^{m-1}3^{m-i}2^{K_i}+2^{K_m}
  =\sum_{i=0}^{m}3^{m-i}2^{K_i}
  =B_{m+1},
\]
the induction closes.
\end{proof}

\begin{corollary}[Logarithmic form]
For every \(m\geq 1\),
\[
  \log n_m
  =\log n+m\log 3-K_m\log 2+
  \log\left(1+\frac{B_m}{3^m n}\right).
\]
Equivalently,
\[
  \log\frac{n_m}{n}
  =m\log 3-K_m\log 2+
  \log\left(1+\frac{B_m}{3^m n}\right).
\]
\end{corollary}

\begin{proof}
Take logarithms in \cref{thm:iterate-formula} and factor \(3^m n\) from the numerator.
\end{proof}

\section{Finite descent and equivalence to Collatz}
\label{sec:finite-descent}

This section isolates the exact bridge between the ordinary Collatz conjecture and the accelerated finite-descent problem used in the rest of the paper.

\begin{definition}[Finite descent property]
\label{def:finite-descent-property}
The accelerated Syracuse map has the \emph{finite descent property} if for every odd integer \(n>1\) there exists an integer \(m\geq 1\) such that
\[
  \Syr^m(n)<n.
\]
\end{definition}

\begin{theorem}[Finite descent equivalence]
\label{thm:finite-descent-equivalence}
The ordinary Collatz conjecture for positive integers is equivalent to the finite descent property for \(\Syr\) on positive odd integers.
\end{theorem}

\begin{proof}
Assume first the ordinary Collatz conjecture.  Let \(n>1\) be odd.  The ordinary Collatz orbit of \(n\) reaches \(1\).  Removing all intermediate even values gives the accelerated Syracuse orbit on odd values.  Hence \(\Syr^r(n)=1<n\) for some \(r\geq1\), and finite descent holds.

Conversely, assume finite descent.  We prove by strong induction on odd positive integers that every odd starting value reaches \(1\) under \(\Syr\).  The claim is trivial for \(n=1\).  Let \(n>1\) be odd, and assume the claim for all smaller positive odd integers.  By finite descent there is \(m\geq1\) such that
\[
  n':=\Syr^m(n)<n.
\]
The value \(n'\) is positive and odd, so it reaches \(1\) by the induction hypothesis.  Therefore \(n\) reaches \(1\) under the accelerated map.  Finally, every positive integer reaches an odd integer after finitely many divisions by \(2\), and reinserting those deleted even steps gives the ordinary Collatz orbit.  Thus the ordinary Collatz conjecture follows.
\end{proof}

\begin{definition}[Bad prefixes and terminally bad starts]
\label{def:bad-prefix-terminal-path}
Let \(n\in\Odd\).  A realized prefix of length \(m\) is \emph{bad through level \(m\)} if
\[
  \Syr^j(n)\geq n
  \qquad(1\leq j\leq m).
\]
An odd integer \(n>1\) is \emph{terminally bad} if
\[
  \Syr^j(n)\geq n
  \qquad(j\geq1).
\]
\end{definition}

\begin{proposition}[Terminal badness is the obstruction to finite descent]
\label{prop:terminal-bad-obstruction}
The accelerated Syracuse map has the finite descent property if and only if there is no terminally bad odd integer \(n>1\).
\end{proposition}

\begin{proof}
If finite descent holds, every odd \(n>1\) has an accelerated iterate below \(n\), so no such \(n\) is terminally bad.  Conversely, if finite descent fails, then for some odd \(n>1\) one has \(\Syr^j(n)\geq n\) for every \(j\geq1\).  That \(n\) is terminally bad.
\end{proof}

\begin{corollary}[Bad-path formulation]
\label{cor:bad-path}
The Collatz conjecture is equivalent to the assertion that there is no terminally bad odd integer \(n>1\).
\end{corollary}

\begin{proof}
Combine \cref{thm:finite-descent-equivalence} with \cref{prop:terminal-bad-obstruction}.
\end{proof}

\begin{proposition}[Exact descent inequality]
\label{prop:descent-inequality}
Let \(n\in\Odd\), and let \(K_m=K_m(n)\) and \(B_m=B_m(\mathcal W_m(n))\) be attached to the first \(m\) accelerated steps of \(n\).  For every \(m\geq1\),
\[
  \Syr^m(n)<n
  \quad\Longleftrightarrow\quad
  2^{K_m}>3^m+\frac{B_m}{n}.
\]
\end{proposition}

\begin{proof}
By \cref{thm:iterate-formula},
\[
  \Syr^m(n)=\frac{3^m n+B_m}{2^{K_m}}.
\]
Since \(n>0\) and \(2^{K_m}>0\),
\[
\begin{aligned}
  \Syr^m(n)<n
  &\Longleftrightarrow
  \frac{3^m n+B_m}{2^{K_m}}<n \\
  &\Longleftrightarrow
  3^m n+B_m<2^{K_m}n \\
  &\Longleftrightarrow
  2^{K_m}>3^m+\frac{B_m}{n}.
\end{aligned}
\]
\end{proof}

\begin{corollary}[Logarithmic surplus criterion]
\label{cor:surplus-criterion}
For every \(m\geq1\), descent at level \(m\) is equivalent to
\[
  K_m-m\log_2 3
  >
  \log_2\left(1+\frac{B_m}{3^m n}\right).
\]
\end{corollary}

\begin{proof}
The displayed inequality is equivalent, by exponentiating base \(2\), to
\[
  \frac{2^{K_m}}{3^m}
  >
  1+\frac{B_m}{3^m n}.
\]
Multiplying by \(3^m\) gives exactly the inequality in \cref{prop:descent-inequality}; the reverse implication is the same calculation in reverse.
\end{proof}

\section{Terminal surplus closure module}
\label{sec:terminal-surplus}

The exact descent inequality contains the offset term \(B_m/n\).  This section rewrites that offset as a renewal sum of normalized surplus variables.  The results are exact identities and conditional reductions; they do not assert that the terminal inequalities must eventually break.

\begin{definition}[Surplus sequence]
\label{def:surplus-sequence}
For a realized orbit segment define
\[
  \alpha:=\log_2 3,
  \qquad
  \sigma_m:=K_m-m\alpha,
  \qquad
  A_m:=2^{\sigma_m}=\frac{2^{K_m}}{3^m}
  \qquad(m\geq0),
\]
with \(K_0=0\), so \(A_0=1\).  Also put
\[
  T_m:=\sum_{i=0}^{m-1}A_i,
  \qquad
  T_0:=0.
\]
A level \(m\geq1\) is \emph{activated} if \(A_m>1\), equivalently \(2^{K_m}>3^m\).
\end{definition}

\begin{lemma}[Offset as a surplus sum]
\label{lem:offset-surplus-sum}
For every realized valuation prefix of length \(m\),
\[
  \frac{B_m}{3^m}
  =\frac13\sum_{i=0}^{m-1}\frac{2^{K_i}}{3^i}
  =\frac13\sum_{i=0}^{m-1}A_i
  =\frac{T_m}{3}.
\]
\end{lemma}

\begin{proof}
Using the offset formula,
\[
  B_m=\sum_{i=0}^{m-1}3^{m-1-i}2^{K_i}.
\]
Dividing by \(3^m\) gives
\[
  \frac{B_m}{3^m}
  =\sum_{i=0}^{m-1}\frac{2^{K_i}}{3^{i+1}}
  =\frac13\sum_{i=0}^{m-1}\frac{2^{K_i}}{3^i}.
\]
The remaining equalities are the definitions of \(A_i\) and \(T_m\).
\end{proof}

\begin{theorem}[Terminal-surplus descent identity]
\label{thm:terminal-surplus-identity}
Let \(n>1\) be odd.  For every \(m\geq1\),
\[
  \Syr^m(n)<n
  \quad\Longleftrightarrow\quad
  A_m>1+\frac{T_m}{3n}.
\]
Equivalently,
\[
  \Syr^m(n)<n
  \quad\Longleftrightarrow\quad
  2^{K_m-m\log_2 3}
  >1+\frac1{3n}\sum_{i=0}^{m-1}2^{K_i-i\log_2 3}.
\]
\end{theorem}

\begin{proof}
By \cref{prop:descent-inequality}, descent at level \(m\) is equivalent to
\[
  2^{K_m}>3^m+\frac{B_m}{n}.
\]
After division by \(3^m\), this becomes
\[
  \frac{2^{K_m}}{3^m}
  >1+\frac{B_m}{3^m n}.
\]
The left-hand side is \(A_m\), and \cref{lem:offset-surplus-sum} gives \(B_m/(3^m n)=T_m/(3n)\).  This proves the first equivalence.  Expanding \(A_m\) and \(T_m\) proves the second.
\end{proof}

\begin{corollary}[Terminal-surplus form of Collatz]
\label{cor:surplus-collatz-equivalence}
The Collatz conjecture is equivalent to the following statement: for every odd integer \(n>1\), there exists \(m\geq1\) such that
\[
  A_m(n)>1+\frac{1}{3n}\sum_{i=0}^{m-1}A_i(n).
\]
\end{corollary}

\begin{proof}
Combine \cref{thm:finite-descent-equivalence} and \cref{thm:terminal-surplus-identity}.
\end{proof}

\begin{proposition}[Terminal-bad recurrence]
\label{prop:terminal-bad-recurrence}
Assume that \(n>1\) is odd and bad through level \(m\).  Then, for every \(0\leq j\leq m\),
\[
  A_j\leq1+\frac{T_j}{3n}.
\]
Consequently,
\[
  T_{j+1}\leq 1+\left(1+\frac1{3n}\right)T_j
  \qquad(0\leq j\leq m),
\]
and, for \(0\leq j\leq m+1\),
\[
  T_j\leq 3n\left[\left(1+\frac1{3n}\right)^j-1\right].
\]
In particular, for \(0\leq j\leq m\),
\[
  A_j\leq\left(1+\frac1{3n}\right)^j,
\]
and for \(1\leq j\leq m\),
\[
  K_j-j\log_2 3
  \leq
  j\log_2\left(1+\frac1{3n}\right).
\]
\end{proposition}

\begin{proof}
For \(j=0\), the displayed inequality is \(A_0=1\leq1\).  For \(1\leq j\leq m\), badness through level \(m\) gives \(\Syr^j(n)\geq n\), so the strict descent inequality in \cref{thm:terminal-surplus-identity} fails at level \(j\).  Hence \(A_j\leq1+T_j/(3n)\).  Since \(T_{j+1}=T_j+A_j\), the recurrence follows.

Put \(\lambda=1+1/(3n)\).  Induction from \(T_0=0\) gives
\[
  T_j\leq1+\lambda+\cdots+\lambda^{j-1}
  =\frac{\lambda^j-1}{\lambda-1}
  =3n(\lambda^j-1).
\]
Substitution into \(A_j\leq1+T_j/(3n)\) yields \(A_j\leq\lambda^j\).  Taking base-\(2\) logarithms gives the final inequality.
\end{proof}

\begin{corollary}[Narrow surplus strip]
\label{cor:narrow-surplus-strip}
If \(n>1\) is terminally bad, then every prefix satisfies
\[
  K_m\leq m\log_2 3+m\log_2\left(1+\frac1{3n}\right).
\]
Thus a terminally bad orbit remains in a narrow strip above the critical line \(K=m\log_2 3\).
\end{corollary}

\begin{proof}
Apply \cref{prop:terminal-bad-recurrence} at arbitrary depth.
\end{proof}

\begin{proposition}[First-activation bottleneck]
\label{prop:first-activation-bottleneck}
Let \(n>1\) be terminally bad.  Suppose \(\tau\geq1\) is the first activated level, meaning that
\[
  A_\tau>1,
  \qquad
  A_i\leq1\quad(1\leq i<\tau).
\]
Then \(A_i<1\) for \(1\leq i<\tau\), and
\[
  0<K_\tau-\tau\log_2 3
  <\log_2\left(1+\frac{\tau}{3n}\right).
\]
Equivalently,
\[
  K_\tau\in\Z\cap
  \left(
    \tau\log_2 3,
    \tau\log_2 3+
    \log_2\left(1+\frac{\tau}{3n}\right)
  \right).
\]
\end{proposition}

\begin{proof}
The lower bound is exactly \(A_\tau>1\), since \(\log_2 A_\tau=K_\tau-\tau\log_2 3\).  For \(1\leq i<\tau\), non-activation gives \(A_i\leq1\).  Equality would imply \(2^{K_i}=3^i\), impossible for \(i\geq1\), so \(A_i<1\).  Because \(A_0=1\),
\[
  T_\tau=\sum_{i=0}^{\tau-1}A_i<\tau.
\]
Terminal badness at level \(\tau\), together with \cref{prop:terminal-bad-recurrence}, gives
\[
  A_\tau\leq1+\frac{T_\tau}{3n}
  <1+\frac{\tau}{3n}.
\]
Taking base-\(2\) logarithms gives the claimed upper bound.
\end{proof}

\begin{theorem}[Terminal obstruction split]
\label{thm:terminal-obstruction-split}
Let \(n>1\) be an odd terminally bad starting value.  Exactly one of the following alternatives occurs.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item No prefix is activated.  Then the realized valuation sequence of \(n\) is an infinite low-surplus chain positively realized by \(n\).
  \item A first activation time \(\tau\) exists.  It satisfies \cref{prop:first-activation-bottleneck}.  Moreover, for the bad-prefix sets \(S(\mathcal W)\) of \cref{def:bad-prefix-set},
  \[
    \#S(\mathcal W_m(n))=1
  \]
  for every sufficiently large \(m\), and the unique element is \(n\).
\end{enumerate}
\end{theorem}

\begin{proof}
The alternatives are mutually exclusive and exhaustive.  If no activated level exists, every finite realized prefix is low-surplus, and the same positive integer \(n\) realizes all prefixes.  This gives alternative \textup{(i)}.

If a first activation time \(\tau\) exists, then \cref{prop:first-activation-bottleneck} applies.  Since \(n\) is terminally bad, each realized word \(\mathcal W_m(n)\) is bad through level \(m\), so \(n\in S(\mathcal W_m(n))\) for every \(m\).  After activation, \cref{thm:activated-density-collapse} gives \(\#S(\mathcal W_m(n))\leq1\) for all sufficiently large \(m\).  Since \(n\) remains in every one of these sets, the cardinality is exactly one and the unique survivor is \(n\).  This gives alternative \textup{(ii)}.
\end{proof}

\begin{problem}[Terminal-surplus closure problem]
\label{prob:terminal-surplus-closure}
Prove that for every odd integer \(n>1\) there exists \(m\geq1\) such that
\[
  A_m(n)>1+\frac{1}{3n}\sum_{i=0}^{m-1}A_i(n).
\]
By \cref{cor:surplus-collatz-equivalence}, this is exactly the finite-descent form of the Collatz conjecture.
\end{problem}

\begin{problem}[Activated singleton exclusion]
\label{prob:activated-singleton-exclusion}
Let \(n>1\) be odd and suppose that its realized bad-prefix chain has a first activated level.  Prove that the terminal-bad inequalities in \cref{prop:terminal-bad-recurrence} cannot persist forever after that activation.  Equivalently, prove that the eventual singleton allowed by \cref{thm:terminal-obstruction-split} is always eliminated by some deeper prefix.
\end{problem}

\begin{proposition}[Two-target gateway to Collatz]
\label{prop:two-target-gateway}
Assume both of the following statements.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item No infinite low-surplus valuation chain is positively realized by an odd integer \(n>1\).
  \item No activated terminally bad singleton exists.
\end{enumerate}
Then the Collatz conjecture holds.
\end{proposition}

\begin{proof}
If Collatz failed, \cref{cor:bad-path} would give an odd terminally bad \(n>1\).  Apply \cref{thm:terminal-obstruction-split}.  Alternative \textup{(i)} contradicts assumption \textup{(i)}, and alternative \textup{(ii)} contradicts assumption \textup{(ii)}.  Therefore no terminally bad \(n>1\) exists, and Collatz follows from \cref{cor:bad-path}.
\end{proof}

\begin{remark}[Purpose of the terminal-surplus module]
The unconditional content of this section is the renewal identity, the terminal-bad envelope, the first-activation bottleneck, and the obstruction split.  A full proof still requires exclusion of arbitrary positive low-surplus realization and exclusion of the activated singleton survivor.
\end{remark}

\section{Terminal ceiling break module}
\label{sec:terminal-ceiling}

The terminal-surplus module is cumulative.  The complementary local viewpoint is a one-step height ceiling.  We keep the real ceiling \(\Gamma_m(n)\) separate from its integer floor \(C_m(n)\): the break criterion is real-valued, while admissible valuations are integral.

\begin{definition}[Relative height and terminal ceilings]
\label{def:relative-height}
Let \(n>1\) be odd, and write
\[
  n_m:=\Syr^m(n),
  \qquad
  R_m(n):=\frac{n_m}{n}.
\]
Define the real ceiling and integer ceiling by
\[
  \Gamma_m(n):=\log_2\left(3R_m(n)+\frac1n\right),
  \qquad
  C_m(n):=\lfloor\Gamma_m(n)\rfloor.
\]
The realized orbit of \(n\) is \emph{terminal-ceiling admissible through level \(M\)} if
\[
  a_j(n)\leq C_j(n)
  \qquad(0\leq j<M).
\]
It is \emph{terminal-ceiling admissible} if the same condition holds for every \(j\geq0\).
\end{definition}

\begin{lemma}[Relative height from surplus]
\label{lem:relative-height-surplus}
For every realized prefix of length \(m\),
\[
  R_m(n)=\frac1{A_m}\left(1+\frac{T_m}{3n}\right).
\]
\end{lemma}

\begin{proof}
By \cref{thm:iterate-formula} and \cref{lem:offset-surplus-sum},
\[
  R_m(n)
  =\frac{3^m n+B_m}{2^{K_m}n}
  =\frac{3^m}{2^{K_m}}\left(1+\frac{B_m}{3^m n}\right)
  =\frac1{A_m}\left(1+\frac{T_m}{3n}\right).
\]
\end{proof}

\begin{lemma}[Exact relative-height recurrence]
\label{lem:relative-height-recurrence}
For every \(m\geq0\),
\[
  R_{m+1}(n)=\frac{3R_m(n)+\frac1n}{2^{a_m(n)}}.
\]
\end{lemma}

\begin{proof}
Divide
\[
  n_{m+1}=\frac{3n_m+1}{2^{a_m(n)}}
\]
by the initial value \(n\).
\end{proof}

\begin{theorem}[Terminal ceiling break criterion]
\label{thm:terminal-ceiling-break}
For every odd \(n>1\) and every \(m\geq0\),
\[
  \Syr^{m+1}(n)<n
  \quad\Longleftrightarrow\quad
  R_{m+1}(n)<1
  \quad\Longleftrightarrow\quad
  a_m(n)>\Gamma_m(n).
\]
Equivalently,
\[
  \Syr^{m+1}(n)<n
  \quad\Longleftrightarrow\quad
  a_m(n)>
  \log_2\left(3R_m(n)+\frac1n\right).
\]
\end{theorem}

\begin{proof}
The equivalence \(\Syr^{m+1}(n)<n\Longleftrightarrow R_{m+1}(n)<1\) is the definition of \(R_{m+1}\).  By \cref{lem:relative-height-recurrence},
\[
  R_{m+1}(n)<1
  \quad\Longleftrightarrow\quad
  3R_m(n)+\frac1n<2^{a_m(n)}.
\]
Taking base-\(2\) logarithms gives \(a_m(n)>\Gamma_m(n)\).  All implications are reversible.
\end{proof}

\begin{corollary}[Terminal-bad ceiling rule]
\label{cor:terminal-bad-ceiling-rule}
An odd integer \(n>1\) is terminally bad if and only if, for every \(m\geq0\),
\[
  a_m(n)\leq\Gamma_m(n).
\]
Since \(a_m(n)\) is integral, this is equivalent to
\[
  a_m(n)\leq C_m(n)
  =\left\lfloor\log_2\left(3R_m(n)+\frac1n\right)\right\rfloor
  \qquad(m\geq0).
\]
\end{corollary}

\begin{proof}
Terminal badness is the assertion \(R_{m+1}(n)\geq1\) for every \(m\geq0\).  By \cref{thm:terminal-ceiling-break}, this is equivalent to the failure of \(a_m(n)>\Gamma_m(n)\) at every level.  Hence \(a_m(n)\leq\Gamma_m(n)\) for every \(m\).  Because \(a_m(n)\) is an integer, this is equivalent to \(a_m(n)\leq C_m(n)\).
\end{proof}

\begin{corollary}[Terminal-ceiling form of Collatz]
\label{cor:terminal-ceiling-collatz}
The Collatz conjecture is equivalent to the following statement: for every odd integer \(n>1\), there exists \(m\geq0\) such that
\[
  a_m(n)>\Gamma_m(n).
\]
\end{corollary}

\begin{proof}
By \cref{thm:terminal-ceiling-break}, the displayed inequality is equivalent to \(\Syr^{m+1}(n)<n\).  This is finite descent, which is equivalent to the Collatz conjecture by \cref{thm:finite-descent-equivalence}.
\end{proof}

\begin{proposition}[Height-band automaton]
\label{prop:height-band-automaton}
Let \(n>1\) be terminally bad and let \(k\geq1\).  If
\[
  R_m(n)\in
  \left[
    \frac{2^k-\frac1n}{3},
    \frac{2^{k+1}-\frac1n}{3}
  \right),
\]
then
\[
  a_m(n)\leq k.
\]
In particular,
\[
  1\leq R_m(n)<\frac{4-\frac1n}{3}
  \quad\Longrightarrow\quad
  a_m(n)=1,
\]
and
\[
  \frac{4-\frac1n}{3}\leq R_m(n)<\frac{8-\frac1n}{3}
  \quad\Longrightarrow\quad
  a_m(n)\leq2.
\]
\end{proposition}

\begin{proof}
The height band is equivalent to
\[
  2^k\leq 3R_m(n)+\frac1n<2^{k+1}.
\]
Thus \(C_m(n)=k\).  Since \(n\) is terminally bad, \cref{cor:terminal-bad-ceiling-rule} gives \(a_m(n)\leq k\).  In the lowest band, every accelerated valuation is at least \(1\), and the ceiling gives \(a_m(n)\leq1\), hence \(a_m(n)=1\).  The second special case is the case \(k=2\).
\end{proof}

\begin{proposition}[Forced growth in the lowest band]
\label{prop:lowest-band-growth}
Let \(n>1\) be terminally bad.  Suppose that, for some \(m\geq0\) and \(r\geq1\),
\[
  1\leq R_{m+i}(n)<\frac{4-\frac1n}{3}
  \qquad(0\leq i<r).
\]
Then
\[
  a_{m+i}(n)=1
  \qquad(0\leq i<r),
\]
and
\[
  R_{m+r}(n)+\frac1n
  =
  \left(\frac32\right)^r
  \left(R_m(n)+\frac1n\right).
\]
Consequently, a terminally bad orbit cannot remain in the lowest band forever.
\end{proposition}

\begin{proof}
By \cref{prop:height-band-automaton}, the valuation is \(1\) throughout the stated block.  If \(a_s(n)=1\), then \cref{lem:relative-height-recurrence} gives
\[
  R_{s+1}(n)+\frac1n
  =\frac32\left(R_s(n)+\frac1n\right).
\]
Iterating from \(s=m\) to \(s=m+r-1\) gives the displayed formula.  The right-hand side grows like \((3/2)^r\), while the lowest band has a fixed finite upper endpoint, so the orbit cannot remain in that band forever.
\end{proof}

\begin{problem}[No infinite terminal-ceiling-admissible orbit]
\label{prob:no-terminal-ceiling-orbit}
Prove that there is no odd integer \(n>1\) whose realized accelerated orbit satisfies
\[
  R_m(n)\geq1,
  \qquad
  a_m(n)\leq C_m(n)
  \qquad(m\geq0).
\]
By \cref{cor:terminal-bad-ceiling-rule}, this is exactly the terminal-ceiling obstruction to finite descent.
\end{problem}

\begin{problem}[Terminal ceiling strict-jump target]
\label{prob:terminal-ceiling-strict-jump}
Prove that every infinite extension chain, different from the fixed chain generated by \(1\), whose sufficiently deep prefixes are least-representative bad and terminal-ceiling compatible in the sense of \cref{def:least-representative-ceiling-compatible}, has infinitely many strict jumps
\[
  \rho(\mathcal W_{m+1})>\rho(\mathcal W_m).
\]
Equivalently, terminal-ceiling compatibility cannot be combined with eventual stabilization of the least representatives at a positive odd integer \(n>1\).
\end{problem}

\begin{proposition}[Single-target gateway to Collatz]
\label{prop:single-target-gateway}
A positive solution of \cref{prob:terminal-ceiling-strict-jump} implies the Collatz conjecture.
\end{proposition}

\begin{proof}
If Collatz failed, \cref{cor:bad-path} would give an odd terminally bad integer \(n>1\).  Its realized valuation prefixes form an infinite extension chain.  By \cref{cor:terminal-bad-ceiling-rule}, the realized orbit is terminal-ceiling admissible.  After stabilization, \cref{cor:post-stabilization-no-jump-tail} gives the least-representative terminal-ceiling compatibility required in \cref{prob:terminal-ceiling-strict-jump}.

Once \(M(\mathcal W_m(n))>n\), the least representative of the realization class containing \(n\) is exactly \(n\).  Hence the realized chain has only finitely many strict jumps, contradicting \cref{prob:terminal-ceiling-strict-jump}.  Therefore no terminally bad \(n>1\) exists, and Collatz follows from \cref{cor:bad-path}.
\end{proof}

\begin{remark}[Role of the ceiling module]
The terminal-surplus split separates low-surplus and activated-singleton obstructions.  The ceiling rule repackages both into one local obstruction: a terminally bad orbit must keep every actual valuation below a moving height-dependent ceiling.  A universal strict-jump theorem for least-representative ceiling-compatible chains would eliminate that obstruction.
\end{remark}

\section{Cycle obstruction}
\label{sec:cycle-obstruction}

\begin{theorem}[Arithmetic certificate for cycles]
\label{thm:cycle-certificate}
Suppose \(n\in\Odd\) belongs to a periodic orbit of exact accelerated length \(m\), with valuation word \(\mathcal W=(a_0,\ldots,a_{m-1})\).  Then
\[
  n=\frac{B_m(\mathcal W)}{2^{K_m}-3^m}.
\]
In particular, a necessary condition for a positive cycle is
\[
  2^{K_m}>3^m
\]
and
\[
  2^{K_m}-3^m\mid B_m(\mathcal W).
\]
\end{theorem}

\begin{proof}
A cycle based at \(n\) satisfies \(\Syr^m(n)=n\).  Using \cref{thm:iterate-formula},
\[
  n=\frac{3^mn+B_m}{2^{K_m}}.
\]
Therefore
\[
  (2^{K_m}-3^m)n=B_m.
\]
Since \(B_m>0\) and \(n>0\), one must have \(2^{K_m}>3^m\), and the displayed formula follows.
\end{proof}

\begin{remark}[Compatibility is essential]
Finite realization of a word is not enough to produce a cycle.  In addition to the divisibility condition in \cref{thm:cycle-certificate}, one must verify that the integer
\[
  n=\frac{B_m(\mathcal W)}{2^{K_m}-3^m}
\]
is positive, odd, integral, and realizes the cyclic valuation constraints
\[
  a_j=\nuTwo(3n_j+1)
\]
for every point along the orbit.  This cycle compatibility condition is where word enumeration becomes arithmetic rather than merely formal.
\end{remark}

\section{Admissible valuation paths}
\label{sec:admissible-paths}

\begin{definition}[Finite valuation word]
A finite word \(\mathcal W=(a_0,\ldots,a_{m-1})\) is a \emph{valuation word} if each \(a_j\geq 1\).  It is \emph{realized from \(n\)} if
\[
  \nuTwo(3\Syr^j(n)+1)=a_j
  \quad\text{for }j=0,1,\ldots,m-1.
\]
For such a word write
\[
  K_m(\mathcal W):=a_0+\cdots+a_{m-1},
  \qquad
  M(\mathcal W):=2^{K_m(\mathcal W)+1}.
\]
\end{definition}

\begin{theorem}[Exact congruence class for a finite word]
\label{thm:finite-word-congruence}
Let \(\mathcal W=(a_0,\ldots,a_{m-1})\) be a finite valuation word, and put \(K_m=a_0+\cdots+a_{m-1}\).  There is a unique odd residue class
\[
  r(\mathcal W)\pmod {2^{K_m+1}}
\]
such that
\[
  \mathcal W_m(n)=\mathcal W
  \qquad\Longleftrightarrow\qquad
  n\equiv r(\mathcal W)\pmod {2^{K_m+1}}.
\]
Consequently, \(\mathcal W\) is realized by infinitely many positive odd integers, and as \(X\to\infty\),
\[
  \#\{n\leq X:\ n\in\Odd,\ \mathcal W_m(n)=\mathcal W\}
  =
  \frac{X}{2^{K_m+1}}+O(1).
\]
\end{theorem}

\begin{proof}
Write
\[
  \beta_a(y):=\frac{2^a y-1}{3}.
\]
For a terminal odd integer \(y=n_m\), define recursively
\[
  n_j=\beta_{a_j}(n_{j+1}),
  \qquad j=m-1,m-2,\ldots,0.
\]
The composition has the form
\[
  n_0=\frac{2^{K_m}y-\Xi_m(\mathcal W)}{3^m}
\]
for an integer \(\Xi_m(\mathcal W)\) depending only on \(\mathcal W\).  Since \(2^{K_m}\) is invertible modulo \(3^m\), there is a unique residue class of \(y\pmod {3^m}\) for which \(n_0\in\Z\).  Restricting to odd \(y\) gives one class modulo \(2\cdot 3^m\).  Replacing \(y\) by \(y+2\cdot 3^m t\) replaces \(n_0\) by
\[
  n_0+2^{K_m+1}t.
\]
Thus the realizations form a single residue class modulo \(2^{K_m+1}\).  Choosing \(y\) sufficiently large makes every intermediate \(n_j\) positive.  Then
\[
  3n_j+1=2^{a_j}n_{j+1},
\]
and because \(n_{j+1}\) is odd, the valuation at step \(j\) is exactly \(a_j\).  Conversely, any realization of \(\mathcal W\) is obtained from the same inverse-branch composition with terminal value \(y=n_m\), so it lies in this residue class.  The counting estimate is the standard count for a fixed residue class modulo \(2^{K_m+1}\).
\end{proof}

\begin{corollary}[One-step extension criterion]
\label{cor:extension-criterion}
Let \(\mathcal W=(a_0,\ldots,a_{m-1})\), let \(b\geq 1\), and let \(\mathcal W^+=(a_0,\ldots,a_{m-1},b)\).  Among the integers realizing \(\mathcal W\), those realizing \(\mathcal W^+\) form the unique sub-class
\[
  n\equiv r(\mathcal W^+)\pmod {2^{K_m+b+1}}
\]
inside the class \(r(\mathcal W)\pmod {2^{K_m+1}}\).  Equivalently,
\[
  3^{m+1}n+B_{m+1}(\mathcal W^+)
  \equiv 2^{K_m+b}
  \pmod {2^{K_m+b+1}}.
\]
\end{corollary}

\begin{proof}
This is \cref{thm:finite-word-congruence} applied to the longer word.  The displayed congruence says exactly that the next quotient
\[
  \frac{3^{m+1}n+B_{m+1}(\mathcal W^+)}{2^{K_m+b}}
\]
is odd, hence that the next valuation is \(b\).
\end{proof}

\begin{definition}[Bad-prefix realization set]
\label{def:bad-prefix-set}
Let \(\mathcal W=(a_0,\ldots,a_{m-1})\) be a finite valuation word.  Define
\[
  R(\mathcal W):=\{n\in\Odd:\mathcal W_m(n)=\mathcal W\}
\]
and
\[
  S(\mathcal W):=
  \{n\in R(\mathcal W):\Syr^j(n)\geq n\ \text{for every }1\leq j\leq m\}.
\]
Thus \(S(\mathcal W)\) is the set of positive odd starting values for which \(\mathcal W\) is realized and bad.
\end{definition}

\begin{theorem}[Exact bad-prefix set]
\label{thm:bad-prefix-window}
Let \(\mathcal W=(a_0,\ldots,a_{m-1})\) be a finite valuation word.  For \(1\leq j\leq m\), let \(K_j\) and \(B_j\) denote the corresponding prefix data, and define
\[
  U(\mathcal W):=
  \min_{\substack{1\leq j\leq m\\2^{K_j}>3^j}}
  \frac{B_j}{2^{K_j}-3^j},
\]
with \(U(\mathcal W)=+\infty\) if the indexing set is empty.  Then
\[
  S(\mathcal W)=
  \left\{
    n\in\Odd:
    n\equiv r(\mathcal W)\pmod {2^{K_m+1}},
    \quad
    n\leq U(\mathcal W)
  \right\}.
\]
Let \(\rho(\mathcal W)\) be the least positive odd representative of the residue class \(r(\mathcal W)\pmod {M(\mathcal W)}\).  If \(U(\mathcal W)<+\infty\), then
\[
  \#S(\mathcal W)=
  \begin{cases}
    0, & U(\mathcal W)<\rho(\mathcal W),\\[0.4em]
    1+\left\lfloor\dfrac{U(\mathcal W)-\rho(\mathcal W)}{M(\mathcal W)}\right\rfloor,
    & U(\mathcal W)\geq \rho(\mathcal W).
  \end{cases}
\]
In particular,
\[
  \#S(\mathcal W)\leq
  1+\frac{U(\mathcal W)}{M(\mathcal W)}.
\]
\end{theorem}

\begin{proof}
By \cref{thm:finite-word-congruence}, \(n\) realizes \(\mathcal W\) if and only if
\[
  n\equiv r(\mathcal W)\pmod {2^{K_m+1}}.
\]
For such \(n\), \cref{thm:iterate-formula} gives
\[
  \Syr^j(n)=\frac{3^j n+B_j}{2^{K_j}}.
\]
The bad-prefix inequality \(\Syr^j(n)\geq n\) is automatic when \(2^{K_j}<3^j\), while for \(2^{K_j}>3^j\) it is equivalent to
\[
  n\leq \frac{B_j}{2^{K_j}-3^j}.
\]
The case \(2^{K_j}=3^j\) cannot occur for \(j\geq 1\).  Intersecting all such inequalities gives exactly \(n\leq U(\mathcal W)\).  The exact count follows because the positive representatives in one residue class modulo \(M(\mathcal W)\) are precisely
\[
  \rho(\mathcal W)+tM(\mathcal W),\qquad t\geq 0.
\]
\end{proof}

\begin{remark}[Where compatibility actually enters]
\Cref{thm:finite-word-congruence,cor:extension-criterion,thm:bad-prefix-window} give finite-prefix rigidity, but they do not by themselves rule out an infinite chain of nested residue classes and height windows.  That global obstruction is the main limitation of the finite-word results.
\end{remark}

\section{Limitations and density after activation}
\label{sec:density-after-activation}

The results above are finite-word results.  They give exact congruence classes and height windows for prescribed bad prefixes, but they do not by themselves exclude the possibility that one odd integer realizes a compatible bad prefix at every length.  The rest of the paper keeps only the language needed to describe this limitation and then proves a closed exclusion theorem for eventually periodic low-surplus chains.

\begin{definition}[Infinite extension chain and candidate bad chain]
An \emph{infinite extension chain} is a sequence
\[
  \mathcal W_1\prec \mathcal W_2\prec\cdots
\]
where \(\mathcal W_m\) has length \(m\) and \(\mathcal W_{m+1}\) extends \(\mathcal W_m\).  It is a \emph{candidate bad chain} if \(S(\mathcal W_m)\neq\emptyset\) for every \(m\).  Put
\[
  S_m:=S(\mathcal W_m),\qquad
  M_m:=2^{K_m+1},\qquad
  r_m:=r(\mathcal W_m),\qquad
  U_m:=U(\mathcal W_m).
\]
\end{definition}

\begin{lemma}[Nestedness]
\label{lem:nestedness}
For every infinite extension chain,
\[
  S_{m+1}\subseteq S_m
  \qquad(m\geq 1).
\]
\end{lemma}

\begin{proof}
If \(n\in S_{m+1}\), then \(n\) realizes \(\mathcal W_{m+1}\), hence realizes its prefix \(\mathcal W_m\).  The bad inequalities through time \(m+1\) include the bad inequalities through time \(m\).  Thus \(n\in S_m\).
\end{proof}

\begin{theorem}[Sharpened extension formula]
\label{thm:sharpened-extension}
Let \(\mathcal W^+=(a_0,\ldots,a_{m-1},b)\) be a one-step extension of \(\mathcal W=(a_0,\ldots,a_{m-1})\).  Define
\[
  H(\mathcal W^+):=
  \begin{cases}
  \dfrac{B_{m+1}(\mathcal W^+)}{2^{K_m+b}-3^{m+1}},
  & 2^{K_m+b}>3^{m+1},\\[1.0em]
  +\infty,
  & 2^{K_m+b}<3^{m+1}.
  \end{cases}
\]
Then
\[
  M(\mathcal W^+)=2^bM(\mathcal W),
  \qquad
  U(\mathcal W^+)=\min\{U(\mathcal W),H(\mathcal W^+)\},
\]
and
\[
  S(\mathcal W^+)=
  S(\mathcal W)
  \cap
  \{n:n\equiv r(\mathcal W^+)\pmod {M(\mathcal W^+)}\}
  \cap
  \{n:n\leq H(\mathcal W^+)\}.
\]
\end{theorem}

\begin{proof}
The modulus identity follows from \(K_{m+1}=K_m+b\).  The residue refinement is \cref{cor:extension-criterion}.  The only new bad-prefix inequality is the one at time \(m+1\), and by \cref{thm:bad-prefix-window} it is either automatic when \(2^{K_m+b}<3^{m+1}\), or equivalent to \(n\leq H(\mathcal W^+)\) when \(2^{K_m+b}>3^{m+1}\).  Intersecting this new condition with the previous exact description of \(S(\mathcal W)\) proves the formula.
\end{proof}

\begin{definition}[Density parameter]
For a finite valuation word \(\mathcal W\), define the extended nonnegative density parameter
\[
  D(\mathcal W):=\frac{U(\mathcal W)}{M(\mathcal W)}.
\]
For a one-step extension \(\mathcal W^+\) of \(\mathcal W\), define
\[
  Q(\mathcal W^+):=\frac{H(\mathcal W^+)}{M(\mathcal W)}.
\]
\end{definition}

\begin{theorem}[Density recurrence]
\label{thm:density-recurrence}
Let \(\mathcal W^+=(a_0,\ldots,a_{m-1},b)\) be a one-step extension of \(\mathcal W=(a_0,\ldots,a_{m-1})\).  Then
\[
  D(\mathcal W^+)=2^{-b}\min\{D(\mathcal W),Q(\mathcal W^+)\}.
\]
In particular,
\[
  D(\mathcal W^+)\leq 2^{-b}D(\mathcal W).
\]
\end{theorem}

\begin{proof}
By \cref{thm:sharpened-extension},
\[
  U(\mathcal W^+)=\min\{U(\mathcal W),H(\mathcal W^+)\}
\]
and
\[
  M(\mathcal W^+)=2^bM(\mathcal W).
\]
Dividing the first identity by the second gives the stated recurrence.  The inequality follows because \(\min\{D,Q\}\leq D\).
\end{proof}

\begin{remark}[Why density is the first invariant to test]
The recurrence shows that every extension gains a factor \(2^{-b}\) in the modulus.  Once \(U(\mathcal W)\) is finite, no compensation is possible: \(D\) contracts at least by \(2^{-b}\).  Thus the first remaining obstruction is not density decay after activation, but activation itself, namely ruling out globally realized chains with \(U=+\infty\) at every finite level.
\end{remark}

\begin{theorem}[Activated density collapse]
\label{thm:activated-density-collapse}
Let \((\mathcal W_m)\) be a candidate bad chain, not the fixed-point chain.  Assume \(U(\mathcal W_{m_0})<+\infty\) for some \(m_0\).  Then
\[
  \lim_{m\to\infty}D(\mathcal W_m)=0.
\]
In particular, there exists \(m\) such that \(D(\mathcal W_m)<1\), hence
\[
  \#S(\mathcal W_m)\leq 1.
\]
This estimate alone does not determine whether such a singleton is possible.
\end{theorem}

\begin{proof}
For \(m\geq m_0\), apply \cref{thm:density-recurrence} at each extension:
\[
  D(\mathcal W_{m+1})\leq 2^{-a_m}D(\mathcal W_m).
\]
Since every valuation \(a_m\geq 1\),
\[
  D(\mathcal W_m)\leq 2^{-(m-m_0)}D(\mathcal W_{m_0}),
\]
which tends to \(0\).  If \(D(\mathcal W_m)<1\), the bound
\[
  \#S(\mathcal W_m)\leq 1+D(\mathcal W_m)
\]
implies \(\#S(\mathcal W_m)\leq 1\).
\end{proof}

\begin{remark}[Remaining obstruction]
The theorem leaves two separate obstructions.  First, a chain may remain low-surplus, with \(U(\mathcal W_m)=+\infty\) at every finite level; this is the \(2\)-adic stabilization problem treated in the next sections.  Second, even after activation, the density argument alone leaves the possibility of one surviving starting value.  The main unconditional theorem of this paper addresses the first obstruction for the eventually periodic low-surplus class.
\end{remark}

\section{Activation and 2-adic incompatibility}
\label{sec:activation-incompatibility}

This section isolates the remaining \(U=+\infty\) obstruction.  It does not prove activation.  Its purpose is to make the obstruction exact: a terminally bad chain with no activated prefix is precisely a positive integer realization of an infinite low-surplus valuation chain.  Such a chain is controlled by nested residue classes and hence by one \(2\)-adic limit.

\begin{definition}[Low-surplus prefix]
\label{def:low-surplus}
A finite valuation word \(\mathcal W_m=(a_0,\ldots,a_{m-1})\) is called \emph{low-surplus} if, for every prefix length \(1\leq j\leq m\),
\[
  2^{K_j}<3^j,
  \qquad
  K_j=a_0+\cdots+a_{j-1}.
\]
For an infinite chain, we use the separate tail notation \((a_i)_{i\geq1}\); it is low-surplus if every finite prefix is low-surplus in the preceding sense.
\end{definition}

\begin{lemma}[Low-surplus prefixes have no height window]
\label{lem:low-surplus-no-window}
If \(\mathcal W_m\) is low-surplus, then \(U(\mathcal W_m)=+\infty\).  Moreover every positive integer in the exact residue class of \(\mathcal W_m\) is bad through length \(m\):
\[
  \Syr^j(n)>n\qquad(1\leq j\leq m).
\]
\end{lemma}

\begin{proof}
For a realized prefix, \cref{prop:descent-inequality} gives
\[
\begin{aligned}
  \Syr^j(n)-n&=\frac{3^jn+B_j}{2^{K_j}}-n\\
  &=\frac{(3^j-2^{K_j})n+B_j}{2^{K_j}}.
\end{aligned}
\]
If \(\mathcal W_m\) is low-surplus, then \(3^j-2^{K_j}>0\) for every \(j\leq m\), and \(B_j>0\).  Hence the displayed difference is positive for every positive \(n\) realizing the word.  Since there is no prefix with \(2^{K_j}>3^j\), the defining minimum for \(U(\mathcal W_m)\) is empty, so \(U(\mathcal W_m)=+\infty\).
\end{proof}

\begin{remark}
\Cref{lem:low-surplus-no-window} is the reason density collapse cannot begin before activation.  While \(U=+\infty\), the parameter \(D=U/M\) has no finite size to shrink.  The proof must instead rule out infinite positive realization of low-surplus residue chains.
\end{remark}

\begin{proposition}[The \(2\)-adic limit of an infinite valuation chain]
\label{prop:two-adic-limit}
Let \(\mathcal W_m\) be the length-\(m\) prefix of an infinite valuation chain.  The exact finite-word classes are compatible:
\[
  \rho(\mathcal W_{m+1})\equiv \rho(\mathcal W_m)\pmod {M(\mathcal W_m)}.
\]
Since \(M(\mathcal W_m)=2^{K_m+1}\to\infty\), these classes determine a unique \(2\)-adic integer
\[
  r_\infty\in\Ztwo.
\]
\end{proposition}

\begin{proof}
Compatibility follows because realizing the longer word implies realizing its prefix.  The moduli \(M(\mathcal W_m)\) are powers of \(2\) tending to infinity, so the nested residue classes define a unique element of the inverse limit \(\Ztwo\).
\end{proof}

\begin{proposition}[Positive realization equals eventual representative stabilization]
\label{prop:stabilization}
An odd positive integer \(n\) realizes the whole infinite chain if and only if
\[
  n\equiv \rho(\mathcal W_m)\pmod {M(\mathcal W_m)}
  \qquad\text{for every }m.
\]
Equivalently, \(n\) realizes the chain if and only if the least representatives eventually stabilize:
\[
  \rho(\mathcal W_m)=n
  \qquad\text{for all sufficiently large }m.
\]
\end{proposition}

\begin{proof}
The first statement is exactly the definition of realizing every finite valuation prefix.  For the second statement, suppose \(n\) realizes the chain.  Since \(M(\mathcal W_m)\to\infty\), eventually \(M(\mathcal W_m)>n\).  At every such level the least positive representative of the congruence class containing \(n\) must be \(n\) itself.  Conversely, if \(\rho(\mathcal W_m)=n\) eventually, then \(n\) belongs to all sufficiently deep classes; by nestedness it also belongs to every earlier finite class.
\end{proof}

\begin{corollary}[Activation/incompatibility equivalence]
\label{cor:low-surplus-target}
A non-fixed terminal bad path with no activated prefix exists if and only if there is an infinite low-surplus valuation chain whose \(2\)-adic limit \(r_\infty\) is an odd positive integer \(n>1\).
\end{corollary}

\begin{proof}
If \(n>1\) gives a terminal bad path and no prefix is activated, its realized valuation sequence is low-surplus.  By \cref{prop:stabilization}, the associated \(2\)-adic limit is the ordinary positive integer \(n\).  Conversely, if a low-surplus chain has \(2\)-adic limit equal to a positive odd integer \(n>1\), then \(n\) realizes every finite prefix.  By \cref{lem:low-surplus-no-window}, all finite iterates along those prefixes remain larger than \(n\), giving a terminal bad path with no activated prefix.
\end{proof}

\subsection*{Toy model: the all-one chain}

The simplest low-surplus chain is
\[
  (1,1,1,\ldots).
\]
It is useful because the desired incompatibility mechanism can be proved completely.

\begin{lemma}[All-one incompatibility]
\label{lem:all-one}
The all-one chain has finite residue classes
\[
  n\equiv -1\pmod {2^{m+1}}
\]
at length \(m\).  Hence its \(2\)-adic limit is \(-1\in\Ztwo\), and it has no positive integer realization.
\end{lemma}

\begin{proof}
If every valuation up to level \(m\) equals \(1\), then the forced iterates satisfy
\[
  n_j+1=\left(\frac32\right)^j(n+1)
  \qquad(0\leq j\leq m).
\]
The exact condition \(a_j=1\) is \(n_j\equiv3\pmod4\), equivalently \(4\mid n_j+1\).  Since \(3^j\) is odd, this condition is
\[
  2^{j+2}\mid n+1.
\]
For \(0\leq j\leq m-1\), the strongest condition is therefore \(2^{m+1}\mid n+1\), i.e.
\[
  n\equiv -1\pmod {2^{m+1}}.
\]
Letting \(m\to\infty\), the nested classes converge to \(-1\) in \(\Ztwo\).  No positive integer is congruent to \(-1\) modulo \(2^{m+1}\) for every \(m\).
\end{proof}

\subsection*{Diagnostic finite search}

The following table is not used as proof.  It records a small residue-lifting probe over low-surplus finite words.  The lesson is negative but important: low-surplus finite prefixes are abundant, and least representatives can remain constant for long finite stretches.  Thus a naive monotonicity claim for \(\rho(\mathcal W_m)\) is false.

\[
\begin{array}{c|r|c|r|r}
m & \#\{\text{low-surplus words}\} & \text{least-representative word} & \rho & M\\
\hline
1  & 1    & (1)                         & 3  & 4\\
2  & 2    & (1,1)                       & 7  & 8\\
3  & 3    & (1,1,2)                     & 7  & 32\\
4  & 7    & (1,2,1,1)                   & 27 & 64\\
8  & 173  & (1,2,1,1,1,1,2,2)           & 27 & 4096\\
12 & 8045 & (1,2,1,1,1,1,2,2,1,2,1,1)  & 27 & 131072
\end{array}
\]

The row \(m=12\) already shows why finite compatibility alone cannot close the argument: a fixed positive representative can survive many low-surplus levels.  The missing theorem must prove that such stabilization cannot persist forever for \(n>1\), not merely that finite low-surplus prefixes are rigid.

\begin{conjecture}[Low-surplus \(2\)-adic incompatibility]
\label{conj:low-surplus-incompatibility}
Let \((a_i)_{i\geq1}\) be an infinite low-surplus valuation chain, and let \(r_\infty\in\Ztwo\) be the \(2\)-adic limit of its nested exact residue classes.  Then \(r_\infty\) is not an odd positive integer \(n>1\).
\end{conjecture}

\begin{proposition}[Equivalent stabilization form]
\label{prop:equiv-stabilization}
\Cref{conj:low-surplus-incompatibility} is equivalent to the following statement: for every non-fixed infinite low-surplus chain, the least representatives \(\rho(\mathcal W_m)\) are not eventually constant at a positive value \(n>1\).
\end{proposition}

\begin{proof}
This is exactly \cref{prop:stabilization} restricted to low-surplus chains.
\end{proof}

\begin{remark}[Scope of the conjecture]
\Cref{conj:low-surplus-incompatibility} is a broader statement than the unconditional class theorem proved below.  It would rule out positive integer realization in the entire low-surplus branch, but it would still leave the post-activation singleton issue outside the scope of the present paper.
\end{remark}

\section{Stabilization and jump calculus}
\label{sec:stabilization-jump-calculus}

\subsection*{Four layers of the argument}

The later obstruction theory uses four distinct objects, and we keep them separate.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item A \emph{realized orbit} starts from a fixed positive odd integer \(n\) and has prefixes \(\mathcal W_m(n)\).
  \item A \emph{finite word} \(\mathcal W_m\) is an abstract valuation prefix with one realization class modulo \(M(\mathcal W_m)\).
  \item An \emph{infinite extension chain} is a nested sequence \(\mathcal W_1\prec\mathcal W_2\prec\cdots\) of finite words.
  \item The \emph{least-representative process} studies the least positive odd representatives \(\rho(\mathcal W_m)\) of these nested classes.
\end{enumerate}
A positive integer realization of an infinite chain is equivalent to eventual stabilization of the least representatives.  A strict jump is a change of this least representative under one-step refinement.

This section sharpens Conjecture~\ref{conj:low-surplus-incompatibility}.  Along a fixed nested valuation chain, the least representatives \(\rho(\mathcal W_m)\) are not arbitrary: they are nondecreasing, and every extension either keeps the same representative or makes a strict jump by a positive multiple of the previous modulus.  Consequently low-surplus \(2\)-adic incompatibility is equivalent to an infinite strict-jump theorem.

For the length-\(m\) prefix \(\mathcal W_m\), put
\[
  \alpha:=\log_2 3,\qquad
  \delta_m:=m\alpha-K_m.
\]
Thus \(\mathcal W_m\) is low-surplus exactly when
\[
  \delta_j>0\qquad(1\leq j\leq m).
\]

\begin{proposition}[Monotone jump decomposition]
\label{prop:jump-decomposition}
Let \(\mathcal W_{m+1}\) be a one-step extension of \(\mathcal W_m\) by the valuation \(b\).  Then there is a unique integer
\[
  t_m\in\{0,1,\ldots,2^b-1\}
\]
such that
\[
  \rho(\mathcal W_{m+1})=\rho(\mathcal W_m)+t_mM(\mathcal W_m).
\]
In particular,
\[
  \rho(\mathcal W_{m+1})\geq\rho(\mathcal W_m).
\]
The extension is a \emph{strict jump} precisely when \(t_m>0\).
\end{proposition}

\begin{proof}
The longer realization class refines the shorter one, hence
\[
  \rho(\mathcal W_{m+1})\equiv \rho(\mathcal W_m)\pmod {M(\mathcal W_m)}.
\]
Also
\[
  M(\mathcal W_{m+1})=2^bM(\mathcal W_m),
\]
and
\[
  1\leq \rho(\mathcal W_{m+1})<M(\mathcal W_{m+1}).
\]
Therefore \(\rho(\mathcal W_{m+1})\) has the unique form
\[
  \rho(\mathcal W_{m+1})=\rho(\mathcal W_m)+t_mM(\mathcal W_m),
  \qquad
  0\leq t_m\leq 2^b-1.
\]
The monotonicity and strict-jump criterion are immediate.
\end{proof}

\begin{corollary}[Stabilization versus infinite jumps]
\label{cor:stabilization-vs-jumps}
For any infinite nested valuation chain, the following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item the sequence \(\rho(\mathcal W_m)\) is eventually constant;
  \item only finitely many strict jumps occur.
\end{enumerate}
If infinitely many strict jumps occur, then \(\rho(\mathcal W_m)\to+\infty\), and the associated \(2\)-adic limit is not an ordinary positive integer.
\end{corollary}

\begin{proof}
By \cref{prop:jump-decomposition}, \(\rho(\mathcal W_m)\) is nondecreasing and changes value exactly at strict jumps.  Thus finitely many strict jumps are equivalent to eventual constancy.  If strict jumps occur infinitely often, then \(\rho(\mathcal W_m)\) is an unbounded nondecreasing sequence of positive integers.  An ordinary positive integer \(n\) represented in the inverse limit would force \(\rho(\mathcal W_m)=n\) for all sufficiently large \(m\), once \(M(\mathcal W_m)>n\).  Hence an infinite-jump chain cannot have a positive integer as its \(2\)-adic limit.
\end{proof}

\begin{remark}
The useful monotonicity statement is therefore true but too weak: \(\rho(\mathcal W_m)\) cannot decrease.  What is false, and contradicted by finite diagnostics such as the long survival of \(\rho=27\), is any naive strict-growth claim at every level.  The remaining question is eventual strict jumping along every non-fixed low-surplus chain.
\end{remark}

\subsection*{The no-jump criterion}

For a finite word \(\mathcal W_m\), define
\[
  x_m(\rho(\mathcal W_m)):=
  \frac{3^m\rho(\mathcal W_m)+B_m}{2^{K_m}}.
\]
Thus \(x_m(\rho(\mathcal W_m))=\Syr^m(\rho(\mathcal W_m))\), because \(\rho(\mathcal W_m)\) realizes \(\mathcal W_m\).

\begin{proposition}[No-jump criterion]
\label{prop:no-jump}
Let \(\mathcal W_{m+1}\) extend \(\mathcal W_m\) by the valuation \(b\), and let \(t_m\) be the jump parameter from \cref{prop:jump-decomposition}.  Put
\[
  x_m^\rho:=x_m(\rho(\mathcal W_m)),
  \qquad
  v_m^\rho:=\nu_2(3x_m^\rho+1).
\]
Then
\[
  t_m=0
  \quad\Longleftrightarrow\quad
  b=v_m^\rho.
\]
Equivalently, the least representative stays fixed under a one-step refinement exactly when the prescribed next valuation agrees with the actual next Syracuse valuation of the current least representative.
\end{proposition}

\begin{proof}
The number \(\rho(\mathcal W_m)\) already realizes the prefix \(\mathcal W_m\).  It realizes the extended word \(\mathcal W_{m+1}\) exactly when the next valuation of its current iterate is \(b\), namely when
\[
  \nu_2(3x_m^\rho+1)=b.
\]
If this equality holds, then \(\rho(\mathcal W_m)\) belongs to the refined realization class modulo \(M(\mathcal W_{m+1})\).  Since
\[
  0<\rho(\mathcal W_m)<M(\mathcal W_m)<M(\mathcal W_{m+1}),
\]
it is the least positive representative of that refined class, so \(\rho(\mathcal W_{m+1})=\rho(\mathcal W_m)\) and \(t_m=0\).  Conversely, if \(t_m=0\), then \(\rho(\mathcal W_{m+1})=\rho(\mathcal W_m)\).  Hence the old least representative realizes the extended word, forcing the displayed valuation equality.
\end{proof}

\begin{remark}[Explicit lifting form]
The representatives in the old class modulo \(M(\mathcal W_{m+1})=2^bM(\mathcal W_m)\) are
\[
  \rho(\mathcal W_m)+tM(\mathcal W_m),
  \qquad
  0\leq t<2^b.
\]
After \(m\) accelerated steps this becomes
\[
  x_m(\rho(\mathcal W_m))+2\cdot3^m t.
\]
The extension valuation \(b\) selects the unique \(t\) for which
\[
  \nu_2\!\left(3(x_m(\rho(\mathcal W_m))+2\cdot3^m t)+1\right)=b.
\]
The no-jump case is \(t=0\), equivalently \(b=\nu_2(3x_m(\rho(\mathcal W_m))+1)\).
\end{remark}

\subsection*{The low-surplus valuation ceiling}

\begin{lemma}[One-step low-surplus ceiling]
\label{lem:low-surplus-ceiling}
Assume \(\mathcal W_m\) is low-surplus, and put
\[
  c_m:=\left\lfloor\delta_m+\alpha\right\rfloor.
\]
A one-step extension by \(b\geq1\) remains low-surplus at the new level \(m+1\) if and only if
\[
  b\leq c_m.
\]
\end{lemma}

\begin{proof}
The new prefix remains low-surplus exactly when
\[
  K_m+b<(m+1)\alpha,
\]
or equivalently
\[
  b<\delta_m+\alpha.
\]
Since \(\alpha=\log_2 3\) is irrational, \(\delta_m+\alpha=(m+1)\alpha-K_m\) is not an integer.  Therefore, for integer \(b\), the strict inequality is equivalent to
\[
  b\leq\left\lfloor\delta_m+\alpha\right\rfloor.
\]
\end{proof}

\begin{corollary}[No-jump or forced-jump dichotomy]
\label{cor:no-jump-or-jump}
Let \(\mathcal W_m\) be low-surplus, and set
\[
  v_m:=\nu_2\!\left(3x_m(\rho(\mathcal W_m))+1\right).
\]
If \(v_m>c_m\), then every low-surplus one-step extension of \(\mathcal W_m\) forces a strict jump:
\[
  \rho(\mathcal W_{m+1})>\rho(\mathcal W_m).
\]
Following the no-jump extension instead activates the chain at level \(m+1\).
\end{corollary}

\begin{proof}
By \cref{lem:low-surplus-ceiling}, every low-surplus extension must choose a prescribed next valuation \(b\) satisfying
\[
  b\leq c_m.
\]
If \(v_m>c_m\), then every such low-surplus choice satisfies
\[
  b\leq c_m<v_m
  =
  \nu_2\!\left(3x_m(\rho(\mathcal W_m))+1\right).
\]
Thus \(b\neq v_m\), so \cref{prop:no-jump} implies \(t_m\neq0\).  Hence every low-surplus extension is a strict jump.  The no-jump extension instead has \(b=v_m>c_m\), so it violates the low-surplus inequality at level \(m+1\), i.e.\ it activates.
\end{proof}

\subsection*{Equivalent strict-jump criterion}

\begin{theorem}[Equivalent strict-jump form]
\label{thm:strict-jump-equivalence}
\Cref{conj:low-surplus-incompatibility} is equivalent to the following statement:

\medskip
\noindent
Every non-fixed infinite low-surplus valuation chain has infinitely many strict jumps
\[
  \rho(\mathcal W_{m+1})>\rho(\mathcal W_m).
\]
\end{theorem}

\begin{proof}
If infinitely many strict jumps occur, then by \cref{cor:stabilization-vs-jumps} the \(2\)-adic limit is not an ordinary positive integer.  Conversely, if only finitely many strict jumps occur, then \(\rho(\mathcal W_m)\) is eventually constant at some positive odd integer \(n\).  That integer realizes every sufficiently deep finite word, and hence every earlier prefix by nestedness.  Since the chain is low-surplus, every realized prefix is bad.  The case \(n=1\) is impossible because \(\Syr^j(1)=1\) for all \(j\), whereas \cref{lem:low-surplus-no-window} gives \(\Syr^j(n)>n\) for positive realizations of low-surplus prefixes.  Thus \(n>1\), which is exactly the forbidden positive integer realization in Conjecture~\ref{conj:low-surplus-incompatibility}.
\end{proof}

\begin{problem}[Valuation-ceiling diagnostic]
\label{prob:valuation-ceiling-route}
Prove that a no-jump low-surplus tail cannot persist forever.  Equivalently, for every putative stabilized positive representative \(n>1\), prove that at some finite level \(m\) the actual next valuation
\[
  \nu_2(3\Syr^m(n)+1)
\]
exceeds the low-surplus ceiling
\[
  \left\lfloor m\log_2 3-K_m(n)+\log_2 3\right\rfloor.
\]
By \cref{cor:no-jump-or-jump}, such a level forces either activation of the actual orbit or a strict jump away from \(n\) for every continuing low-surplus chain.
\end{problem}

\begin{problem}[Strict-jump diagnostic]
\label{prob:strict-jump-route}
Prove directly that every non-fixed infinite low-surplus chain has infinitely many levels at which the prescribed next extension valuation \(b_m\) disagrees with the actual next valuation of the current least representative:
\[
  b_m\neq \nu_2\!\left(3x_m(\rho(\mathcal W_m))+1\right).
\]
By \cref{prop:no-jump}, each such disagreement is exactly a strict jump of \(\rho(\mathcal W_m)\).
\end{problem}

\subsection*{Diagnostics}

\begin{remark}[All-one chain]
For the all-one chain \((1,1,1,\ldots)\), the representatives are
\[
  \rho(\mathcal W_m)=2^{m+1}-1.
\]
Thus every level is a strict jump, and the \(2\)-adic limit is \(-1\), not a positive integer.  This is the clean model for \cref{thm:strict-jump-equivalence}.
\end{remark}

\begin{remark}[The \(27\) diagnostic]
The accelerated orbit of \(27\) shows why finite-level survival is not enough.  Its low-surplus actual valuation prefix survives through length \(36\), and once the modulus exceeds \(27\) the least representative is stabilized at
\[
  \rho(\mathcal W_m)=27
\]
for a long finite interval.  At the next level the actual valuation is \(3\), while the low-surplus ceiling is \(2\).  Therefore the actual no-jump continuation activates at level \(37\); any formal low-surplus continuation must make a strict jump away from \(27\).  This is exactly the finite valuation contradiction one wants to force for every putative stabilized \(n>1\).
\end{remark}

\begin{remark}[Honest endpoint]
\Cref{prop:jump-decomposition,prop:no-jump,lem:low-surplus-ceiling,thm:strict-jump-equivalence} are unconditional.  What remains open is the infinite strict-jump theorem, or equivalently the valuation-ceiling diagnostic in \cref{prob:valuation-ceiling-route}.  Density collapse still begins only after activation.
\end{remark}

\section{Strict-jump forcing and no-jump traps}
\label{sec:strict-jump-traps}

The jump calculus shows that positive integer realization is the same as eventual stabilization of the least representatives.  This section records the exact finite-word trap that a counterexample to finite descent would have to generate.  The statements below are local and unconditional; the global no-eventual-no-jump assertion remains open.

\begin{definition}[Least-representative bad prefix and no-jump streak]
\label{def:least-representative-bad}
A finite valuation word \(\mathcal W\) is called \emph{least-representative bad} if
\[
  \rho(\mathcal W)\in S(\mathcal W).
\]
Equivalently, the least positive representative of its exact realization class realizes the word and remains at least as large as its starting value throughout the prefix.

For an infinite extension chain \((\mathcal W_m)_{m\geq1}\), a level \(m\) is called a \emph{no-jump level} if
\[
  \rho(\mathcal W_{m+1})=\rho(\mathcal W_m).
\]
A block \([p,q)\) is a \emph{no-jump streak} if every level \(m=p,p+1,\ldots,q-1\) is a no-jump level.  A tail is \emph{eventually no-jump} if all sufficiently large levels are no-jump levels.
\end{definition}

\begin{definition}[LR terminal-ceiling compatibility]
\label{def:least-representative-ceiling-compatible}
Let \(\mathcal W_m\) be least-representative bad and put
\[
  \rho_m:=\rho(\mathcal W_m),
  \qquad
  x_m^\rho:=x_m(\rho_m),
  \qquad
  v_m^\rho:=\nu_2(3x_m^\rho+1).
\]
Define the real and integer least-representative ceilings by
\[
  \Gamma_m^\rho:=
  \log_2\left(3\frac{x_m^\rho}{\rho_m}+\frac1{\rho_m}\right),
  \qquad
  C_m^\rho:=\lfloor \Gamma_m^\rho\rfloor.
\]
The no-jump continuation at level \(m\) is called \emph{least-representative terminal-ceiling compatible} if
\[
  v_m^\rho\leq \Gamma_m^\rho,
\]
equivalently if \(v_m^\rho\leq C_m^\rho\).  An eventual no-jump tail is terminal-ceiling compatible if this condition holds at every sufficiently large no-jump level.
\end{definition}

\begin{lemma}[Ceiling rule for the no-jump branch]
\label{lem:no-jump-ceiling-equivalence}
Let \(\mathcal W_m\) be least-representative bad and use the notation of \cref{def:least-representative-ceiling-compatible}.  Let
\[
  x_{m+1}^{(0)}:=\frac{3x_m^\rho+1}{2^{v_m^\rho}}
\]
be the next iterate of the least representative along the no-jump branch.  Then
\[
  v_m^\rho\leq\Gamma_m^\rho
\]
if and only if
\[
  x_{m+1}^{(0)}\geq \rho_m.
\]
Equivalently, the actual no-jump continuation of the least representative satisfies the terminal-ceiling rule exactly when its next iterate is still bad relative to \(\rho_m\).
\end{lemma}

\begin{proof}
The inequality \(v_m^\rho\leq\Gamma_m^\rho\) is equivalent to
\[
  2^{v_m^\rho}\leq \frac{3x_m^\rho+1}{\rho_m}.
\]
Multiplying by \(\rho_m\) and dividing by \(2^{v_m^\rho}\) gives
\[
  \frac{3x_m^\rho+1}{2^{v_m^\rho}}\geq \rho_m,
\]
which is the asserted inequality for \(x_{m+1}^{(0)}\).
\end{proof}

\begin{proposition}[No-jump bad-extension test]
\label{prop:no-jump-bad-extension-test}
Let \(\mathcal W_m\) be least-representative bad, and let \(\mathcal W_{m+1}^{(0)}\) be the one-step extension of \(\mathcal W_m\) by the actual least-representative valuation
\[
  v_m^\rho=\nu_2(3x_m(\rho(\mathcal W_m))+1).
\]
Then \(\mathcal W_{m+1}^{(0)}\) is least-representative bad if and only if
\[
  v_m^\rho\leq
  \log_2\left(3\frac{x_m(\rho(\mathcal W_m))}{\rho(\mathcal W_m)}+\frac1{\rho(\mathcal W_m)}\right).
\]
Equivalently, it is least-representative bad if and only if the no-jump continuation is least-representative terminal-ceiling compatible.  If the reverse strict inequality holds, then every one-step extension \(\mathcal W_{m+1}\) of \(\mathcal W_m\) that is least-representative bad must be a strict jump:
\[
  \rho(\mathcal W_{m+1})>\rho(\mathcal W_m).
\]
\end{proposition}

\begin{proof}
Because \(\mathcal W_m\) is least-representative bad, \(\rho_m:=\rho(\mathcal W_m)\) realizes \(\mathcal W_m\) and satisfies the bad inequalities up to time \(m\).  By \cref{prop:no-jump}, the extension by the actual valuation \(v_m^\rho\) is exactly the no-jump extension, so its least representative is still \(\rho_m\).  Therefore the longer word is least-representative bad precisely when the new iterate
\[
  x_{m+1}^{(0)}=\frac{3x_m(\rho_m)+1}{2^{v_m^\rho}}
\]
is at least \(\rho_m\).  This is exactly \cref{lem:no-jump-ceiling-equivalence}.

If the reverse strict inequality holds, then the no-jump extension is not least-representative bad.  Any one-step extension with no strict jump must coincide with the no-jump extension by \cref{prop:no-jump}.  Hence every least-representative bad extension must have a strict jump.
\end{proof}

\begin{proposition}[Eventual no-jump trap]
\label{prop:eventual-no-jump-trap}
Let \((\mathcal W_m)_{m\geq1}\) be an infinite extension chain.  Suppose that for some \(m_0\) and some odd integer \(n>1\),
\[
  \rho(\mathcal W_m)=n
  \qquad(m\geq m_0)
\]
and \(\mathcal W_m\) is least-representative bad for every \(m\geq m_0\).  Then \(n\) realizes the whole chain and is terminally bad:
\[
  \Syr^j(n)\geq n
  \qquad(j\geq1).
\]
Conversely, if an odd integer \(n>1\) is terminally bad and \(\mathcal W_m=\mathcal W_m(n)\) is its realized valuation-prefix chain, then \(\mathcal W_m\) is least-representative bad, terminal-ceiling compatible in the sense of \cref{def:least-representative-ceiling-compatible}, and \(\rho(\mathcal W_m)=n\) for all sufficiently large \(m\).
\end{proposition}

\begin{proof}
Assume first that the representatives stabilize at \(n\) and that all sufficiently long prefixes are least-representative bad.  Then \(n=\rho(\mathcal W_m)\) realizes \(\mathcal W_m\) for every \(m\geq m_0\), and hence realizes every finite prefix of the infinite chain.  Since \(n\in S(\mathcal W_m)\) for every \(m\geq m_0\), the inequalities
\[
  \Syr^j(n)\geq n
  \qquad(1\leq j\leq m)
\]
hold for arbitrarily large \(m\).  Therefore they hold for every \(j\geq1\), so \(n\) is terminally bad.

Conversely, let \(n>1\) be terminally bad.  Its realized prefix \(\mathcal W_m(n)\) satisfies \(n\in S(\mathcal W_m(n))\) for every \(m\).  Once \(M(\mathcal W_m(n))>n\), \cref{lem:stabilization-threshold} gives \(\rho(\mathcal W_m(n))=n\).  Hence the prefixes are least-representative bad for all sufficiently large \(m\).  The terminal-ceiling compatibility at those levels is exactly \cref{cor:terminal-bad-ceiling-rule} applied to the stabilized least representative.
\end{proof}

\begin{proposition}[No-eventual-no-jump gateway]
\label{prop:no-eventual-no-jump-gateway}
Assume that the fixed point chain generated by \(n=1\) is the only infinite extension chain having a tail which is simultaneously no-jump, least-representative bad, and terminal-ceiling compatible.  Then the Collatz conjecture holds.
\end{proposition}

\begin{proof}
If the Collatz conjecture failed, \cref{cor:bad-path} would give an odd terminally bad integer \(n>1\).  Applying \cref{prop:eventual-no-jump-trap} to the realized valuation-prefix chain of \(n\), we would obtain a tail that is no-jump, least-representative bad, and terminal-ceiling compatible, stabilized at \(n>1\).  This is excluded by the hypothesis.  Therefore no terminally bad odd integer \(n>1\) exists, and \cref{cor:bad-path} gives the Collatz conjecture.
\end{proof}

\begin{problem}[Uniform no-jump streak bound]
\label{prob:uniform-no-jump-streak-bound}
Prove that there exists an absolute constant \(L\geq1\) such that every infinite extension chain which is not the fixed point chain of \(1\) and whose prefixes are least-representative bad and terminal-ceiling compatible at all sufficiently large levels has a strict jump in every block of \(L\) consecutive sufficiently large levels.
\end{problem}

\begin{proposition}[Uniform streak bound implies Collatz]
\label{prop:uniform-streak-bound-gateway}
A positive solution of \cref{prob:uniform-no-jump-streak-bound} implies the Collatz conjecture.
\end{proposition}

\begin{proof}
A terminally bad odd integer \(n>1\) would, by \cref{prop:eventual-no-jump-trap}, produce an infinite chain whose sufficiently deep prefixes are least-representative bad, terminal-ceiling compatible, and whose least representatives are all equal to \(n\).  Such a tail has no strict jumps at all, hence contains no strict jump in any block of length \(L\).  This contradicts the asserted uniform no-jump streak bound.  Therefore no terminally bad \(n>1\) exists, and Collatz follows from \cref{cor:bad-path}.
\end{proof}

\begin{remark}[Why this is the next obstruction to attack]
\Cref{prop:no-jump-bad-extension-test} gives a local forcing rule: whenever the no-jump branch of a least-representative bad prefix breaks the terminal ceiling, every continuing least-representative bad extension must jump.  \Cref{prop:eventual-no-jump-trap} then shows that a true counterexample would have to avoid such forced jumps forever after the modulus passes the counterexample itself.  Thus the remaining proof-theoretic task may be expressed without probabilistic language: prove that non-fixed least-representative bad, terminal-ceiling compatible chains cannot have arbitrarily long no-jump tails.
\end{remark}

\begin{problem}[Height-dependent no-jump bound]
\label{prob:height-dependent-no-jump-bound}
A possible weaker route is to prove a height-dependent version of \cref{prob:uniform-no-jump-streak-bound}.  Namely, for each finite terminal-ceiling band, prove that there is a bound \(L(K)\) on the length of no-jump streaks whose least-representative relative heights remain in that band, unless the chain is already the fixed point chain of \(1\).  The complementary unbounded-height branch would then have to be handled by the terminal-surplus envelope in \cref{prop:terminal-bad-recurrence}.
\end{problem}

\section{Terminal obstruction dichotomy and scale-sensitive no-jump clocks}
\label{sec:terminal-obstruction-dichotomy}

The uniform no-jump-streak target in \cref{prob:uniform-no-jump-streak-bound} is a deliberately strong sufficient condition.  The exact obstruction can be localized more sharply.  For an actual starting value \(n\), the least representatives need not equal \(n\) at shallow levels; they must equal \(n\) only after the realization modulus exceeds \(n\).  This motivates a scale-sensitive clock.

\begin{definition}[First descent time, stabilization time, and post-stabilization clock]
\label{def:stabilization-clock}
Let \(n>1\) be odd and put \(n_m=\Syr^m(n)\).  Define the first descent time
\[
  \tau(n):=\inf\{m\geq1:n_m<n\}\in \N\cup\{+\infty\}.
\]
For the realized valuation prefix \(\mathcal W_m(n)\), define the stabilization time
\[
  \sigma(n):=\inf\{m\geq0:M(\mathcal W_m(n))>n\},
  \qquad M(\mathcal W_m(n))=2^{K_m(n)+1}.
\]
Since \(K_m(n)\geq m\), the number \(\sigma(n)\) is finite.  If \(\tau(n)<+\infty\), define the post-stabilization bad length
\[
  \ell(n):=\max\{0,\tau(n)-\sigma(n)\};
\]
if \(\tau(n)=+\infty\), set \(\ell(n)=+\infty\).
\end{definition}

\begin{lemma}[Stabilization threshold]
\label{lem:stabilization-threshold}
Let \(n>1\) be odd and let \(\mathcal W_m(n)\) be its realized valuation prefix.  If
\[
  M(\mathcal W_m(n))>n,
\]
then
\[
  \rho(\mathcal W_m(n))=n.
\]
In particular, \(\rho(\mathcal W_m(n))=n\) for all \(m\geq\sigma(n)\).
\end{lemma}

\begin{proof}
The integer \(n\) realizes \(\mathcal W_m(n)\), hence it lies in the exact realization class modulo \(M(\mathcal W_m(n))\).  If \(0<n<M(\mathcal W_m(n))\), then no smaller positive integer can be congruent to \(n\) modulo this modulus.  Therefore \(n\) is the least positive representative of the class.
\end{proof}

\begin{corollary}[Post-stabilization no-jump tail for a terminally bad orbit]
\label{cor:post-stabilization-no-jump-tail}
If an odd integer \(n>1\) is terminally bad, then for every \(m\geq\sigma(n)\)
\[
  \rho(\mathcal W_m(n))=n
\]
and the realized prefix \(\mathcal W_m(n)\) is least-representative bad.  Consequently the realized chain has an eventual no-jump tail.
\end{corollary}

\begin{proof}
The equality of least representatives follows from \cref{lem:stabilization-threshold}.  Since \(n\) is terminally bad, it belongs to \(S(\mathcal W_m(n))\) for every \(m\), so after stabilization the least representative itself is bad.  The equality \(\rho(\mathcal W_m(n))=n\) for all \(m\geq\sigma(n)\) means that all later levels are no-jump levels.
\end{proof}

\begin{proposition}[Exact post-stabilization clock]
\label{prop:post-stabilization-clock}
For an odd integer \(n>1\), the following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \(n\) is terminally bad;
  \item the realized chain \((\mathcal W_m(n))_{m\geq1}\) is least-representative bad for all sufficiently large \(m\) and has an eventual no-jump tail;
  \item \(\ell(n)=+\infty\).
\end{enumerate}
If \(\tau(n)<+\infty\), then \(\ell(n)\) is exactly the length of the realized no-jump bad tail after the stabilization threshold and before first descent.
\end{proposition}

\begin{proof}
If \(n\) is terminally bad, then \cref{cor:post-stabilization-no-jump-tail} proves the eventual least-representative bad no-jump statement, and \(\tau(n)=+\infty\), hence \(\ell(n)=+\infty\).  Conversely, if the realized chain is least-representative bad and no-jump from some level onward, the least representatives stabilize at a positive odd integer.  Since the chain is the realized chain of \(n\), \cref{lem:stabilization-threshold} gives that this stable value is \(n\).  Least-representative badness at arbitrarily large levels then gives \(\Syr^j(n)\geq n\) for every \(j\geq1\), so \(n\) is terminally bad.  The equivalence with \(\ell(n)=+\infty\) is just the definition of \(\tau(n)\) and \(\sigma(n)\).  If \(\tau(n)<+\infty\), stabilization begins at \(\sigma(n)\) and badness ends at \(\tau(n)\), so the stated length is \(\max\{0,\tau(n)-\sigma(n)\}\).
\end{proof}

\begin{theorem}[No-eventual-no-jump equivalence]
\label{thm:no-eventual-no-jump-equivalence}
The Collatz conjecture is equivalent to the assertion that the fixed point chain generated by \(1\) is the only infinite extension chain having an eventually no-jump tail of least-representative bad prefixes.
\end{theorem}

\begin{proof}
The forward implication follows from \cref{prop:eventual-no-jump-trap}: an eventually no-jump tail of least-representative bad prefixes stabilized at some odd \(n>1\) would make \(n\) terminally bad, contradicting finite descent.  The only remaining stabilized positive value compatible with Collatz is \(n=1\), the fixed point chain.

Conversely, if Collatz fails, \cref{cor:bad-path} gives a terminally bad odd integer \(n>1\).  By \cref{cor:post-stabilization-no-jump-tail}, its realized valuation-prefix chain has an eventual no-jump tail of least-representative bad prefixes, not generated by \(1\).  This contradicts the asserted uniqueness.
\end{proof}

\begin{lemma}[Bounded terminally bad orbits are eventually periodic]
\label{lem:bounded-terminal-periodic}
Let \(n>1\) be an odd terminally bad integer.  If the accelerated orbit
\[
  n_m=\Syr^m(n)
\]
is bounded above, then it is eventually periodic.  Moreover the eventual periodic orbit is not the fixed point \(1\).
\end{lemma}

\begin{proof}
A bounded orbit in the positive odd integers visits only finitely many values.  Since \(\Syr\) is deterministic, some value must repeat, and from the first repetition onward the orbit is periodic.  Because \(n\) is terminally bad and \(n>1\), every iterate satisfies \(n_m\geq n>1\).  Therefore the eventual cycle cannot be the fixed point \(1\).
\end{proof}

\begin{corollary}[Terminal obstruction dichotomy]
\label{cor:terminal-obstruction-dichotomy}
If the Collatz conjecture fails, then at least one of the following alternatives occurs:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item there exists a nontrivial accelerated cycle in the positive odd integers;
  \item there exists an odd terminally bad integer \(n>1\) whose accelerated orbit is unbounded above.
\end{enumerate}
Conversely, either alternative contradicts the Collatz conjecture.
\end{corollary}

\begin{proof}
If Collatz fails, \cref{cor:bad-path} gives a terminally bad odd integer \(n>1\).  If its orbit is bounded, \cref{lem:bounded-terminal-periodic} puts the orbit eventually on a nontrivial accelerated cycle.  If its orbit is unbounded, alternative (ii) holds.  Conversely, a nontrivial cycle never reaches \(1\), and an unbounded terminally bad orbit never descends below its starting value; either case violates Collatz.
\end{proof}

\begin{problem}[Unbounded terminal-ceiling branch]
\label{prob:unbounded-terminal-ceiling-branch}
Exclude the second alternative in \cref{cor:terminal-obstruction-dichotomy}.  Equivalently, prove that no odd integer \(n>1\) can have an unbounded accelerated orbit while satisfying the terminal ceiling rule
\[
  a_m(n)\leq \log_2\left(3\frac{\Syr^m(n)}{n}+\frac1n\right)
  \qquad(m\geq0)
\]
at every level.  In terminal-surplus variables, the same obstruction is the existence of an unbounded realized orbit satisfying
\[
  A_m(n)\leq 1+\frac1{3n}\sum_{i=0}^{m-1}A_i(n)
  \qquad(m\geq1).
\]
\end{problem}

\begin{theorem}[Cycle-free plus unbounded-branch closure implies Collatz]
\label{thm:cycle-free-unbounded-gateway}
Assume that there are no nontrivial accelerated cycles in the positive odd integers and that \cref{prob:unbounded-terminal-ceiling-branch} has a positive solution.  Then the Collatz conjecture holds.
\end{theorem}

\begin{proof}
By \cref{cor:terminal-obstruction-dichotomy}, any failure of Collatz produces either a nontrivial accelerated cycle or an unbounded terminally bad orbit.  The two hypotheses exclude these alternatives.
\end{proof}

\begin{remark}[Finite diagnostic for the scale-sensitive clock]
The quantity \(\ell(n)\) is a diagnostic, not a proof invariant by itself.  Exact integer iteration gives the following values when \(\ell(n)\) is maximized over odd \(3\leq n<X\):
\[
\begin{array}{c|c|c|c|c}
  X & \text{maximizer } n & \tau(n) & \sigma(n) & \ell(n) \\
  \hline
  10^2 & 27 & 37 & 3 & 34 \\
  10^3 & 703 & 51 & 7 & 44 \\
  10^4 & 703 & 51 & 7 & 44 \\
  10^5 & 35655 & 85 & 10 & 75 \\
  10^6 & 381727 & 109 & 14 & 95
\end{array}
\]
The growth of these finite post-stabilization clocks suggests that a scale-free uniform streak bound, while sufficient, is probably too strong to be the most natural route.  The exact dichotomy above points instead to two separate terminal tasks: the cycle certificate of \cref{thm:cycle-certificate} and the unbounded branch in \cref{prob:unbounded-terminal-ceiling-branch}.
\end{remark}

\section{Deficit coding for the unbounded terminal branch}
\label{sec:deficit-coding}

The dichotomy of \cref{cor:terminal-obstruction-dichotomy} leaves, after the cycle certificate, an unbounded terminally bad orbit.  This section rewrites that branch in a more discrete form.  The key point is that a terminally bad orbit does not merely stay below the moving terminal ceiling; the integer gap between the ceiling and the actual valuation is exactly the dyadic height band reached at the next step.

\begin{definition}[Terminal ceiling, fractional ceiling factor, and deficit]
\label{def:terminal-deficit}
Let \(n>1\) be an odd terminally bad integer and put
\[
  R_m=\frac{\Syr^m(n)}{n},
  \qquad
  Y_m=3R_m+\frac1n.
\]
The terminal ceiling at level \(m\) is
\[
  C_m:=\left\lfloor \log_2 Y_m\right\rfloor.
\]
Since \(n\) is terminally bad, \cref{cor:terminal-bad-ceiling-rule} gives \(a_m\leq C_m\).  We define the \emph{under-ceiling deficit}
\[
  d_m:=C_m-a_m\in\Z_{\geq0}
\]
and the fractional ceiling factor
\[
  \theta_m:=\frac{Y_m}{2^{C_m}}\in[1,2).
\]
\end{definition}

\begin{lemma}[Exact dyadic deficit identity]
\label{lem:exact-deficit-identity}
Let \(n>1\) be terminally bad.  For every \(m\geq0\),
\[
  R_{m+1}=2^{d_m}\theta_m,
  \qquad 1\leq \theta_m<2.
\]
Consequently
\[
  2^{d_m}\leq R_{m+1}<2^{d_m+1},
  \qquad
  d_m=\left\lfloor\log_2 R_{m+1}\right\rfloor.
\]
Equivalently,
\[
  a_m
  =
  \left\lfloor\log_2\left(3R_m+\frac1n\right)\right\rfloor
  -
  \left\lfloor\log_2 R_{m+1}\right\rfloor.
\]
\end{lemma}

\begin{proof}
By \cref{lem:relative-height-recurrence},
\[
  R_{m+1}=\frac{3R_m+1/n}{2^{a_m}}=\frac{Y_m}{2^{a_m}}.
\]
Since \(Y_m=2^{C_m}\theta_m\) and \(d_m=C_m-a_m\), this gives
\[
  R_{m+1}=2^{C_m-a_m}\theta_m=2^{d_m}\theta_m.
\]
The inequalities \(1\leq\theta_m<2\) follow from the definition of \(C_m\), and therefore
\[
  2^{d_m}\leq R_{m+1}<2^{d_m+1}.
\]
Taking base-two logarithms and floors gives \(d_m=\lfloor\log_2 R_{m+1}\rfloor\).  Substituting \(d_m=C_m-a_m\) gives the final displayed identity.
\end{proof}

\begin{corollary}[Unbounded height is unbounded deficit]
\label{cor:unbounded-height-deficit}
For a terminally bad odd integer \(n>1\), the following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item the relative heights \((R_m)_{m\geq0}\) are unbounded;
  \item the deficits \((d_m)_{m\geq0}\) are unbounded.
\end{enumerate}
More quantitatively, if \(d_m\leq D\) for all sufficiently large \(m\), then
\[
  1\leq R_m<2^{D+1}
\]
for all sufficiently large \(m\).  Conversely, if \(R_m<H\) for all sufficiently large \(m\), then
\[
  d_m<\log_2 H
\]
for all sufficiently large \(m\).
\end{corollary}

\begin{proof}
This is immediate from \cref{lem:exact-deficit-identity}.  The estimate
\[
  2^{d_m}\leq R_{m+1}<2^{d_m+1}
\]
shows that bounded deficits give bounded future heights, and bounded future heights give bounded floors \(d_m=\lfloor\log_2 R_{m+1}\rfloor\).  Since deleting finitely many initial terms does not affect boundedness, the two conditions are equivalent.
\end{proof}

\begin{corollary}[Cycle-free failure forces arbitrarily large deficits]
\label{cor:cycle-free-failure-large-deficits}
Assume that there is no nontrivial accelerated cycle in the positive odd integers.  If the Collatz conjecture fails, then there exists an odd terminally bad integer \(n>1\) whose under-ceiling deficits satisfy
\[
  \sup_{m\geq0} d_m=+\infty.
\]
\end{corollary}

\begin{proof}
If Collatz fails, \cref{cor:terminal-obstruction-dichotomy} gives either a nontrivial accelerated cycle or an unbounded terminally bad orbit.  The first alternative is excluded by hypothesis.  Hence the second alternative holds.  By \cref{cor:unbounded-height-deficit}, its deficit sequence is unbounded.
\end{proof}

\begin{lemma}[Large deficits are exactly large under-ceiling drops]
\label{lem:large-deficit-drop}
Let \(n>1\) be terminally bad and let \(D\in\Z_{\geq0}\).  At level \(m\), the following integer-threshold conditions are equivalent:
\[
  d_m\geq D,
  \qquad
  a_m\leq C_m-D,
  \qquad
  R_{m+1}\geq 2^D.
\]
Specifically,
\[
  d_m\geq D
  \quad\Longleftrightarrow\quad
  a_m\leq C_m-D
  \quad\Longleftrightarrow\quad
  R_{m+1}\geq 2^D.
\]
Moreover \(d_m=D\) if and only if
\[
  2^D\leq R_{m+1}<2^{D+1}.
\]
\end{lemma}

\begin{proof}
The equivalence \(d_m\geq D\iff a_m\leq C_m-D\) is just the definition \(d_m=C_m-a_m\).  The equivalence with \(R_{m+1}\geq2^D\), and the exact band for \(d_m=D\), follow from \cref{lem:exact-deficit-identity}.
\end{proof}

\begin{definition}[Least-representative deficit at a no-jump level]
\label{def:least-representative-deficit}
Let \(\mathcal W_m\) be least-representative bad.  Put
\[
  \rho_m:=\rho(\mathcal W_m),
  \qquad
  x_m:=x_m(\rho_m),
  \qquad
  v_m:=\nu_2(3x_m+1),
\]
and
\[
  R_m^{\rho}:=\frac{x_m}{\rho_m},
  \qquad
  C_m^{\rho}:=\left\lfloor\log_2\left(3R_m^{\rho}+\frac1{\rho_m}\right)\right\rfloor.
\]
If the actual no-jump extension is terminal-ceiling admissible, equivalently if \(v_m\leq C_m^{\rho}\), define the least-representative deficit
\[
  d_m^{\rho}:=C_m^{\rho}-v_m.
\]
\end{definition}

\begin{lemma}[Least-representative deficit identity]
\label{lem:least-representative-deficit-identity}
In the setting of \cref{def:least-representative-deficit}, assume that the actual no-jump extension is terminal-ceiling admissible.  Let
\[
  x_{m+1}^{(0)}:=\frac{3x_m+1}{2^{v_m}}
\]
be the next iterate of the least representative under the no-jump branch.  Then
\[
  2^{d_m^{\rho}}
  \leq \frac{x_{m+1}^{(0)}}{\rho_m}
  <2^{d_m^{\rho}+1},
\]
and hence
\[
  d_m^{\rho}=\left\lfloor\log_2\frac{x_{m+1}^{(0)}}{\rho_m}\right\rfloor.
\]
\end{lemma}

\begin{proof}
The proof is identical to \cref{lem:exact-deficit-identity}, with \(n\), \(R_m\), \(a_m\), and \(R_{m+1}\) replaced by \(\rho_m\), \(R_m^{\rho}\), \(v_m\), and \(x_{m+1}^{(0)}/\rho_m\), respectively.
\end{proof}

\begin{problem}[Unbounded-deficit no-jump obstruction]
\label{prob:unbounded-deficit-no-jump}
Prove that no infinite extension chain, other than the fixed point chain of \(1\), can have all three properties below:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item its sufficiently long prefixes are least-representative bad;
  \item it has an eventual no-jump tail;
  \item along that tail, the least-representative deficits \(d_m^{\rho}\) are unbounded.
\end{enumerate}
Equivalently, rule out an eventual no-jump terminal-ceiling chain whose no-jump iterates enter arbitrarily high dyadic height bands above their stabilized least representative.
\end{problem}

\begin{theorem}[Large-deficit gateway]
\label{thm:large-deficit-gateway}
Assume that there are no nontrivial accelerated cycles in the positive odd integers and that \cref{prob:unbounded-deficit-no-jump} has a positive solution.  Then the Collatz conjecture holds.
\end{theorem}

\begin{proof}
Assume that Collatz fails.  By \cref{cor:bad-path}, there is a terminally bad odd integer \(n>1\).  If its accelerated orbit is bounded, then \cref{lem:bounded-terminal-periodic} gives a nontrivial accelerated cycle, contrary to the first hypothesis.  Hence its orbit is unbounded.  By \cref{cor:post-stabilization-no-jump-tail}, the realized prefix chain is least-representative bad and no-jump from the stabilization time onward.  By \cref{cor:unbounded-height-deficit}, the corresponding deficits are unbounded; after stabilization these are exactly the least-representative deficits of \cref{def:least-representative-deficit}.  This contradicts the positive solution of \cref{prob:unbounded-deficit-no-jump}.  Therefore no terminally bad \(n>1\) exists, and \cref{cor:bad-path} proves the Collatz conjecture.
\end{proof}

\begin{remark}[Why deficit coding is useful]
The unbounded branch in \cref{prob:unbounded-terminal-ceiling-branch} is still open.  The point of the present section is to replace the qualitative phrase ``unbounded orbit'' by the integer statement ``arbitrarily large under-ceiling deficits''.  A terminal counterexample cannot merely drift upward; after stabilization it must repeatedly choose valuations far below the largest valuation allowed by the moving ceiling.  This is a sharper target for strict-jump forcing than the scale-free uniform streak bound of \cref{prob:uniform-no-jump-streak-bound}.
\end{remark}

\section{Dyadic scale walk for large-deficit escape}

\label{sec:scale-walk}

The deficit identity of \cref{lem:exact-deficit-identity} shows that an unbounded terminal branch is the same as an unbounded sequence of dyadic height exponents.  This section extracts the exact integer walk followed by those exponents.  The payoff is that scale growth is possible only in one local configuration: valuation one together with a high mantissa inside the current dyadic height band.

\begin{definition}[Dyadic scale exponent and mantissa]
\label{def:scale-exponent-mantissa}
Let \(n>1\) be terminally bad and put
\[
  R_m=\frac{\Syr^m(n)}{n}.
\]
Since \(R_m\geq1\), define
\[
  q_m:=\left\lfloor\log_2 R_m\right\rfloor\in\Z_{\geq0},
  \qquad
  \eta_m:=2^{-q_m}R_m\in[1,2).
\]
The local ceiling digit is
\[
  s_m:=
  \left\lfloor
    \log_2\left(3\eta_m+\frac{2^{-q_m}}{n}\right)
  \right\rfloor.
\]
\end{definition}

\begin{lemma}[The ceiling digit is binary]
\label{lem:ceiling-digit-binary}
For every terminally bad odd integer \(n>1\) and every \(m\geq0\),
\[
  s_m\in\{1,2\}.
\]
Moreover
\[
  s_m=2
  \quad\Longleftrightarrow\quad
  \eta_m\geq \frac{4-2^{-q_m}/n}{3}.
\]
\end{lemma}

\begin{proof}
Because \(1\leq\eta_m<2\), \(q_m\geq0\), and \(n\geq3\), we have
\[
  3\leq 3\eta_m+\frac{2^{-q_m}}{n}
  < 6+\frac13 <8.
\]
Thus the base-two logarithm lies in \([\log_2 3,3)\), and its floor is either \(1\) or \(2\).  The equality \(s_m=2\) is exactly the condition
\[
  3\eta_m+\frac{2^{-q_m}}{n}\geq4,
\]
which is equivalent to the displayed lower bound for \(\eta_m\).
\end{proof}

\begin{theorem}[Exact dyadic scale walk]
\label{thm:exact-scale-walk}
Let \(n>1\) be terminally bad.  With \(q_m,\eta_m,s_m\) as in \cref{def:scale-exponent-mantissa}, one has the exact recurrence
\[
  q_{m+1}=q_m+s_m-a_m.
\]
Consequently
\[
  q_{m+1}\leq q_m+1,
\]
and the scale increases at level \(m\) if and only if
\[
  q_{m+1}=q_m+1
  \quad\Longleftrightarrow\quad
  a_m=1\quad\text{and}\quad s_m=2.
\]
Equivalently, scale increase occurs exactly at valuation-one levels satisfying
\[
  \eta_m\geq \frac{4-2^{-q_m}/n}{3}.
\]
\end{theorem}

\begin{proof}
Write
\[
  R_m=2^{q_m}\eta_m.
\]
Then
\[
  3R_m+\frac1n
  =2^{q_m}\left(3\eta_m+\frac{2^{-q_m}}{n}\right).
\]
Therefore the terminal ceiling is
\[
  C_m
  =\left\lfloor\log_2\left(3R_m+\frac1n\right)\right\rfloor
  =q_m+s_m.
\]
By \cref{lem:exact-deficit-identity},
\[
  q_{m+1}=\left\lfloor\log_2 R_{m+1}\right\rfloor=d_m=C_m-a_m.
\]
Combining these identities gives
\[
  q_{m+1}=q_m+s_m-a_m.
\]
Since \(s_m\leq2\) and \(a_m\geq1\), this implies \(q_{m+1}\leq q_m+1\).  Equality holds exactly when \(s_m=2\) and \(a_m=1\).  The final condition follows from \cref{lem:ceiling-digit-binary}.
\end{proof}

\begin{corollary}[Unbounded scale requires infinitely many valuation-one high-mantissa levels]
\label{cor:unbounded-scale-needs-scaleups}
Let \(n>1\) be terminally bad.  If \((R_m)\) is unbounded, then there are infinitely many levels \(m\) for which
\[
  a_m=1
  \qquad\text{and}\qquad
  \eta_m\geq \frac{4-2^{-q_m}/n}{3}.
\]
Equivalently, an unbounded terminal branch must have infinitely many scale-up steps
\[
  q_{m+1}=q_m+1.
\]
\end{corollary}

\begin{proof}
By \cref{cor:unbounded-height-deficit}, unboundedness of \((R_m)\) is equivalent to unboundedness of \((q_m)\).  If the scale-up equality \(q_{m+1}=q_m+1\) occurred only finitely many times, then after the last such level the sequence \((q_m)\) could never increase, because \cref{thm:exact-scale-walk} gives \(q_{m+1}\leq q_m+1\) and positive increments are exactly scale-up steps.  Hence \((q_m)\) would be bounded above by its maximum up to that last level.  Therefore unboundedness forces infinitely many scale-up steps, and the valuation-one high-mantissa characterization is \cref{thm:exact-scale-walk}.
\end{proof}

\begin{corollary}[Cycle-free failure forces infinitely many scale-up events]
\label{cor:cycle-free-failure-scaleups}
Assume that there is no nontrivial accelerated cycle in the positive odd integers.  If the Collatz conjecture fails, then there exists an odd terminally bad integer \(n>1\) with infinitely many levels satisfying
\[
  a_m(n)=1,
  \qquad
  \eta_m(n)
  \geq
  \frac{4-2^{-q_m(n)}/n}{3}.
\]
\end{corollary}

\begin{proof}
By \cref{cor:cycle-free-failure-large-deficits}, cycle-free failure produces a terminally bad \(n>1\) with unbounded deficits, equivalently unbounded heights.  Apply \cref{cor:unbounded-scale-needs-scaleups}.
\end{proof}

\begin{definition}[Least-representative scale walk]
\label{def:least-representative-scale-walk}
Let \(\mathcal W_m\) be least-representative bad and use the notation of \cref{def:least-representative-deficit}.  Assume the actual no-jump extension is terminal-ceiling admissible.  Put
\[
  q_m^{\rho}:=\left\lfloor\log_2 R_m^{\rho}\right\rfloor,
  \qquad
  \eta_m^{\rho}:=2^{-q_m^{\rho}}R_m^{\rho},
\]
where \(R_m^{\rho}=x_m/\rho_m\).  Define
\[
  s_m^{\rho}:=
  \left\lfloor
  \log_2\left(3\eta_m^{\rho}+\frac{2^{-q_m^{\rho}}}{\rho_m}\right)
  \right\rfloor.
\]
Finally let
\[
  q_{m+1}^{\rho,0}:=
  \left\lfloor
  \log_2\frac{x_{m+1}^{(0)}}{\rho_m}
  \right\rfloor,
  \qquad
  x_{m+1}^{(0)}=\frac{3x_m+1}{2^{v_m}}.
\]
\end{definition}

\begin{lemma}[Least-representative scale recurrence]
\label{lem:least-representative-scale-recurrence}
In the setting of \cref{def:least-representative-scale-walk},
\[
  s_m^{\rho}\in\{1,2\},
  \qquad
  q_{m+1}^{\rho,0}=q_m^{\rho}+s_m^{\rho}-v_m.
\]
Therefore the no-jump least-representative scale can increase at level \(m\) only when
\[
  v_m=1
  \qquad\text{and}\qquad
  s_m^{\rho}=2,
\]
that is, only when
\[
  \eta_m^{\rho}
  \geq
  \frac{4-2^{-q_m^{\rho}}/\rho_m}{3}.
\]
\end{lemma}

\begin{proof}
This is the same calculation as \cref{lem:ceiling-digit-binary,thm:exact-scale-walk}, with \(n,R_m,a_m\) replaced by \(\rho_m,R_m^{\rho},v_m\).  Since \(1\leq\eta_m^{\rho}<2\), \(q_m^{\rho}\geq0\), and \(\rho_m\geq1\), the inner factor lies in \([3,7)\), so its base-two floor is again either \(1\) or \(2\).  The displayed equivalence is exactly the condition that this floor be \(2\).  The exact equality follows from
\[
  \frac{x_{m+1}^{(0)}}{\rho_m}
  =
  \frac{3R_m^{\rho}+1/\rho_m}{2^{v_m}}.
\]
\end{proof}

\begin{problem}[Scale-up exclusion on eventual no-jump tails]
\label{prob:scale-up-exclusion}
Prove that no infinite extension chain, other than the fixed point chain of \(1\), can have all of the following properties:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item its sufficiently long prefixes are least-representative bad;
  \item it has an eventual no-jump tail;
  \item along that tail, the least-representative scale walk has infinitely many scale-up levels, equivalently infinitely many levels with
  \[
    v_m=1,
    \qquad
    \eta_m^{\rho}
    \geq
    \frac{4-2^{-q_m^{\rho}}/\rho_m}{3}.
  \]
\end{enumerate}
\end{problem}

\begin{theorem}[Scale-up gateway]
\label{thm:scale-up-gateway}
Assume that there are no nontrivial accelerated cycles in the positive odd integers and that \cref{prob:scale-up-exclusion} has a positive solution.  Then the Collatz conjecture holds.
\end{theorem}

\begin{proof}
Assume that Collatz fails.  Since nontrivial accelerated cycles are excluded, \cref{cor:cycle-free-failure-large-deficits} gives a terminally bad odd integer \(n>1\) with unbounded deficits.  After the stabilization time of \cref{def:stabilization-clock}, its realized prefix chain is least-representative bad and no-jump, with least representative equal to \(n\).  By \cref{cor:unbounded-scale-needs-scaleups}, the corresponding scale walk has infinitely many scale-up levels.  This contradicts the asserted scale-up exclusion.  Hence no terminally bad \(n>1\) exists, and \cref{cor:bad-path} proves the Collatz conjecture.
\end{proof}

\begin{remark}[What the scale walk adds]
The unbounded-deficit target of \cref{prob:unbounded-deficit-no-jump} asks for the exclusion of arbitrarily high dyadic height bands along an eventual no-jump tail.  The scale-walk recurrence shows that such escape cannot be diffuse: the height exponent can rise only by one at a time, and only at valuation-one high-mantissa levels.  Thus the next proof front is not an unrestricted unbounded-orbit problem; it is the exclusion of infinitely many realized no-jump transitions through the upper third of dyadic bands with next valuation equal to one.
\end{remark}

\section{Scale-up blocks and compensation targets}
\label{sec:scaleup-blocks}

The scale-walk recurrence in \cref{thm:exact-scale-walk} says that the dyadic height exponent can increase only by one, and only at a valuation-one high-mantissa level.  The next useful question is whether such increases can cluster indefinitely.  The answer is no: no terminally bad orbit with starting value greater than one can have three consecutive scale-up levels.  This produces a block structure and an exact balance identity for the unbounded branch.

\begin{definition}[Scale-up levels, scale-loss, and blocks]
\label{def:scale-up-blocks}
Let \(n>1\) be terminally bad, and use the notation of \cref{def:scale-exponent-mantissa}.  Put
\[
  \varepsilon_m:=\frac{2^{-q_m}}{n}.
\]
A level \(m\) is called a \emph{scale-up level} if
\[
  q_{m+1}=q_m+1.
\]
By \cref{thm:exact-scale-walk}, this is equivalent to
\[
  a_m=1,
  \qquad
  s_m=2,
  \qquad
  \eta_m\geq\frac{4-\varepsilon_m}{3}.
\]
A maximal consecutive interval of scale-up levels is called a \emph{scale-up block}.  For an interval \([M,N)\), define
\[
  U_{M,N}:=\#\{m\in[M,N):q_{m+1}=q_m+1\},
\]
and define the total scale-loss by
\[
  L_{M,N}:=\sum_{m=M}^{N-1}(a_m-s_m)_+,
  \qquad (x)_+:=\max\{x,0\}.
\]
\end{definition}

\begin{lemma}[Exact mantissa map]
\label{lem:exact-mantissa-map}
Let \(n>1\) be terminally bad.  Then, for every \(m\geq0\),
\[
  \eta_{m+1}=2^{-s_m}(3\eta_m+\varepsilon_m),
  \qquad
  \varepsilon_m=\frac{2^{-q_m}}{n}.
\]
Thus
\[
  s_m=1\Longrightarrow
  \eta_{m+1}=\frac{3\eta_m+\varepsilon_m}{2},
\]
and
\[
  s_m=2\Longrightarrow
  \eta_{m+1}=\frac{3\eta_m+\varepsilon_m}{4}.
\]
\end{lemma}

\begin{proof}
From \(R_m=2^{q_m}\eta_m\),
\[
  3R_m+\frac1n
  =2^{q_m}(3\eta_m+\varepsilon_m).
\]
The relative-height recurrence gives
\[
  R_{m+1}=\frac{2^{q_m}(3\eta_m+\varepsilon_m)}{2^{a_m}}.
\]
By \cref{thm:exact-scale-walk}, \(q_{m+1}=q_m+s_m-a_m\).  Hence
\[
  \eta_{m+1}
  =2^{-q_{m+1}}R_{m+1}
  =2^{-(q_m+s_m-a_m)}\frac{2^{q_m}(3\eta_m+\varepsilon_m)}{2^{a_m}}
  =2^{-s_m}(3\eta_m+\varepsilon_m).
\]
\end{proof}

\begin{lemma}[Double scale-up window]
\label{lem:double-scale-up-window}
Let \(n>1\) be terminally bad and put \(\varepsilon_m=2^{-q_m}/n\).  If both \(m\) and \(m+1\) are scale-up levels, then
\[
  \eta_m\geq\frac{16-5\varepsilon_m}{9}.
\]
Conversely, if
\[
  a_m=a_{m+1}=1
  \qquad\text{and}\qquad
  \eta_m\geq\frac{16-5\varepsilon_m}{9},
\]
then \(m\) and \(m+1\) are scale-up levels.
\end{lemma}

\begin{proof}
If \(m\) is a scale-up level, then \(s_m=2\), \(a_m=1\), and \(q_{m+1}=q_m+1\).  Therefore
\[
  \varepsilon_{m+1}=\frac{2^{-q_{m+1}}}{n}=\frac{\varepsilon_m}{2}
\]
and, by \cref{lem:exact-mantissa-map},
\[
  \eta_{m+1}=\frac{3\eta_m+\varepsilon_m}{4}.
\]
The next level \(m+1\) is a scale-up level only if \(s_{m+1}=2\), which is equivalent to
\[
  \eta_{m+1}
  \geq
  \frac{4-\varepsilon_{m+1}}{3}
  =\frac{4-\varepsilon_m/2}{3}.
\]
Substituting the formula for \(\eta_{m+1}\) gives
\[
  \frac{3\eta_m+\varepsilon_m}{4}
  \geq
  \frac{4-\varepsilon_m/2}{3},
\]
which is equivalent to
\[
  \eta_m\geq\frac{16-5\varepsilon_m}{9}.
\]
This proves the necessary condition.  Conversely, the displayed inequality implies in particular
\[
  \eta_m\geq\frac{4-\varepsilon_m}{3},
\]
because \(0<\varepsilon_m\leq1/3\).  Thus, if \(a_m=1\), level \(m\) is a scale-up level.  The same calculation then gives \(\eta_{m+1}\geq(4-\varepsilon_m/2)/3\), and if \(a_{m+1}=1\), level \(m+1\) is also a scale-up level.
\end{proof}

\begin{theorem}[No three consecutive scale-up levels]
\label{thm:no-three-scaleups}
Let \(n>1\) be terminally bad.  Then no scale-up block has length greater than two.  More precisely, if \(m\) and \(m+1\) are scale-up levels, then
\[
  s_{m+2}=1,
\]
and therefore
\[
  q_{m+3}\leq q_{m+2}.
\]
\end{theorem}

\begin{proof}
Assume that \(m\) and \(m+1\) are scale-up levels.  Put \(\varepsilon=\varepsilon_m\).  Then \(0<\varepsilon\leq1/3\), \(q_{m+1}=q_m+1\), and \(q_{m+2}=q_m+2\).  Applying \cref{lem:exact-mantissa-map} twice gives
\[
  \eta_{m+2}
  =\frac{3\eta_{m+1}+\varepsilon/2}{4}
  =\frac{9\eta_m+5\varepsilon}{16}.
\]
Since \(\eta_m<2\),
\[
  \eta_{m+2}<\frac{18+5\varepsilon}{16}
  \leq \frac{18+5/3}{16}
  =\frac{59}{48}.
\]
On the other hand the high-mantissa threshold at level \(m+2\) is
\[
  \frac{4-\varepsilon_{m+2}}{3}
  =\frac{4-\varepsilon/4}{3}
  \geq \frac{4-1/12}{3}
  =\frac{47}{36}.
\]
Since \(59/48<47/36\), level \(m+2\) is below the high-mantissa threshold.  Hence \(s_{m+2}=1\).  The scale recurrence then gives
\[
  q_{m+3}=q_{m+2}+s_{m+2}-a_{m+2}=q_{m+2}+1-a_{m+2}\leq q_{m+2},
\]
because \(a_{m+2}\geq1\).  In particular, \(m+2\) cannot be a scale-up level.
\end{proof}

\begin{corollary}[Scale-up block decomposition]
\label{cor:scale-up-block-decomposition}
Every scale-up block in a terminally bad orbit with \(n>1\) has length either one or two.  If the block has length two, then the immediately following level is a non-increasing scale level.
\end{corollary}

\begin{proof}
This is exactly \cref{thm:no-three-scaleups}.  A block has positive length by definition, cannot have length three or more, and the final assertion is the inequality \(q_{m+3}\leq q_{m+2}\) after a double block.
\end{proof}

\begin{proposition}[Exact scale-balance identity]
\label{prop:scale-balance-identity}
Let \(n>1\) be terminally bad.  For every interval \([M,N)\),
\[
  q_N-q_M=U_{M,N}-L_{M,N},
\]
where \(U_{M,N}\) and \(L_{M,N}\) are defined in \cref{def:scale-up-blocks}.  Consequently, if \((q_m)\) is unbounded, then for every \(M\)
\[
  \sup_{N>M}\bigl(U_{M,N}-L_{M,N}\bigr)=+\infty.
\]
\end{proposition}

\begin{proof}
By \cref{thm:exact-scale-walk},
\[
  q_N-q_M=\sum_{m=M}^{N-1}(s_m-a_m).
\]
Since \(s_m\in\{1,2\}\) and \(a_m\geq1\), the quantity \(s_m-a_m\) is positive exactly when \(s_m=2\) and \(a_m=1\), in which case it equals \(1\).  This is precisely the scale-up case.  If \(s_m-a_m<0\), then its negative contribution is \((a_m-s_m)_+\).  Zero contributions occur when \(a_m=s_m\).  Hence the sum decomposes as
\[
  \sum_{m=M}^{N-1}(s_m-a_m)=U_{M,N}-L_{M,N}.
\]
If \((q_m)\) is unbounded, then \(q_N-q_M\) is unbounded above as \(N\to\infty\), and the final statement follows from the identity.
\end{proof}

\begin{problem}[Scale-compensation on terminal no-jump tails]
\label{prob:scale-compensation}
Prove that every non-fixed least-representative terminal-ceiling-compatible eventual no-jump tail satisfies a scale-compensation bound: for some tail index \(M\) and some constant \(C=C(M)\), one has
\[
  U_{M,N}-L_{M,N}\leq C
  \qquad\text{for all }N>M.
\]
Equivalently, along a non-fixed eventual no-jump tail, scale-loss events must compensate scale-up blocks up to a bounded error.
\end{problem}

\begin{theorem}[Scale-compensation gateway]
\label{thm:scale-compensation-gateway}
Assume that there are no nontrivial accelerated cycles in the positive odd integers and that \cref{prob:scale-compensation} has a positive solution.  Then the Collatz conjecture holds.
\end{theorem}

\begin{proof}
Assume that Collatz fails.  Since nontrivial accelerated cycles are excluded, \cref{cor:cycle-free-failure-large-deficits} gives a terminally bad odd integer \(n>1\) with unbounded relative height, equivalently unbounded \((q_m)\).  After the stabilization time of \cref{def:stabilization-clock}, its realized prefix chain is an eventual no-jump tail of least-representative bad prefixes.  By \cref{prop:scale-balance-identity}, for every tail index \(M\) the quantity \(U_{M,N}-L_{M,N}\) is unbounded above as \(N\to\infty\).  This contradicts the asserted scale-compensation bound.  Therefore no terminally bad \(n>1\) exists, and \cref{cor:bad-path} proves the Collatz conjecture.
\end{proof}

\begin{remark}[What remains after block arithmetic]
The scale-up block theorem rules out arbitrary clustering of the only events that can increase dyadic height.  Therefore the remaining unbounded branch is not merely an orbit that grows: it must contain infinitely many isolated or double scale-up blocks whose cumulative contribution is not cancelled by scale-loss levels.  The next genuinely decisive step is to prove \cref{prob:scale-compensation}, or a stronger local theorem forcing a scale-loss event after every bounded number of scale-up blocks on a non-fixed no-jump tail.
\end{remark}

\section{Scale packet budgets and valuation-one congruence filters}
\label{sec:scale-packet-budget}

The scale-up block theorem leaves the following precise obstruction: a cycle-free counterexample must have infinitely many isolated or double scale-up blocks whose positive contribution is not cancelled by scale-loss levels.  This section refines that statement into a signed budget and a packet decomposition.  The point is not yet to prove compensation, but to isolate the exact arithmetic that any uncompensated unbounded branch must obey.

\begin{definition}[High levels, low levels, and signed scale budget]
\label{def:signed-scale-budget}
Let \(n>1\) be terminally bad, and use the notation of \cref{def:scale-exponent-mantissa}.  A level \(m\) is called \emph{high} if \(s_m=2\), and \emph{low} if \(s_m=1\).  For an interval \([M,N)\), define
\[
  P_{M,N}:=\#\{m\in[M,N):s_m=2,\ a_m=1\},
\]
\[
  L^{\rm low}_{M,N}:=\sum_{\substack{M\leq m<N\\ s_m=1}}(a_m-1),
  \qquad
  L^{\rm high}_{M,N}:=\sum_{\substack{M\leq m<N\\ s_m=2}}(a_m-2)_+.
\]
Thus \(P_{M,N}\) counts valuation-one high-mantissa scale-up levels, while \(L^{\rm low}_{M,N}\) and \(L^{\rm high}_{M,N}\) measure the loss below the neutral values \(a_m=s_m\) in the low and high bands.
\end{definition}

\begin{proposition}[Signed scale budget]
\label{prop:signed-scale-budget}
Let \(n>1\) be terminally bad.  For every interval \([M,N)\),
\[
  q_N-q_M
  =
  P_{M,N}-L^{\rm low}_{M,N}-L^{\rm high}_{M,N}.
\]
Consequently the scale-balance identity of \cref{prop:scale-balance-identity} is equivalently the statement that every positive scale contribution is a high valuation-one level and every negative contribution is a low-band or high-band loss.
\end{proposition}

\begin{proof}
By \cref{thm:exact-scale-walk},
\[
  q_N-q_M=\sum_{m=M}^{N-1}(s_m-a_m).
\]
If \(s_m=1\), then \(s_m-a_m=1-a_m=-(a_m-1)\), which contributes to \(L^{\rm low}_{M,N}\).  If \(s_m=2\), then \(s_m-a_m=1\) for \(a_m=1\), is zero for \(a_m=2\), and equals \(-(a_m-2)\) for \(a_m\geq3\).  These three alternatives give respectively the count \(P_{M,N}\), no contribution, and the loss \(L^{\rm high}_{M,N}\).  Summing over \([M,N)\) gives the formula.
\end{proof}

\begin{corollary}[Cycle-free failure has unbounded signed surplus]
\label{cor:cycle-free-failure-unbounded-signed-surplus}
Assume that there is no nontrivial accelerated cycle in the positive odd integers.  If Collatz fails, then there exists an odd terminally bad integer \(n>1\) such that, for every tail index \(M\),
\[
  \sup_{N>M}
  \left(P_{M,N}-L^{\rm low}_{M,N}-L^{\rm high}_{M,N}\right)=+\infty.
\]
\end{corollary}

\begin{proof}
Under the hypotheses, \cref{cor:cycle-free-failure-large-deficits} gives a terminally bad \(n>1\) with unbounded dyadic scale \((q_m)\).  Applying \cref{prop:signed-scale-budget} on \([M,N)\) gives
\[
  P_{M,N}-L^{\rm low}_{M,N}-L^{\rm high}_{M,N}=q_N-q_M,
\]
which is unbounded above as \(N\to\infty\).
\end{proof}

\begin{lemma}[Consecutive valuation-one congruence]
\label{lem:consecutive-one-congruence}
Let \(x\) be a positive odd integer and define
\[
  T_1(y):=\frac{3y+1}{2}.
\]
For an integer \(r\geq1\), the following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \(\nu_2(3T_1^j(x)+1)=1\) for every \(0\leq j<r\);
  \item \(x\equiv -1\pmod {2^{r+1}}\).
\end{enumerate}
When these equivalent conditions hold,
\[
  T_1^r(x)=\frac{3^r(x+1)}{2^r}-1.
\]
\end{lemma}

\begin{proof}
First observe that \(\nu_2(3y+1)=1\) for odd \(y\) if and only if \(y\equiv -1\pmod4\).  If \(x\equiv -1\pmod {2^{r+1}}\), then an induction using \(T_1(y)+1=3(y+1)/2\) gives
\[
  T_1^j(x)+1=\frac{3^j(x+1)}{2^j}
\]
for \(0\leq j\leq r\).  For \(j<r\), the right side is divisible by \(4\), so \(T_1^j(x)\equiv -1\pmod4\) and the valuation at that level is exactly one.

Conversely, assume the valuations are equal to one for \(0\leq j<r\).  Then each step is given by \(T_1\), so the displayed formula for \(T_1^j(x)+1\) holds up to \(j=r\).  At \(j=r-1\), the condition \(\nu_2(3T_1^{r-1}(x)+1)=1\) implies \(T_1^{r-1}(x)\equiv -1\pmod4\), hence \(T_1^{r-1}(x)+1\) is divisible by \(4\).  Since
\[
  T_1^{r-1}(x)+1=\frac{3^{r-1}(x+1)}{2^{r-1}}
\]
and \(3^{r-1}\) is odd, it follows that \(x+1\) is divisible by \(2^{r+1}\).  This is the desired congruence.  The formula for \(T_1^r(x)\) follows from the same induction.
\end{proof}

\begin{corollary}[Congruence filter for scale-up blocks]
\label{cor:scale-up-block-congruence}
Let \(n>1\) be terminally bad, and let a scale-up block begin at level \(m\) with length \(r\).  Then
\[
  \Syr^m(n)\equiv -1\pmod {2^{r+1}}.
\]
Since \cref{thm:no-three-scaleups} gives \(r\in\{1,2\}\), every single scale-up block begins with
\[
  \Syr^m(n)\equiv 3\pmod4,
\]
while every double scale-up block begins with
\[
  \Syr^m(n)\equiv 7\pmod8.
\]
\end{corollary}

\begin{proof}
A scale-up level has \(a_m=1\) by \cref{thm:exact-scale-walk}.  Hence a block of length \(r\) gives \(r\) consecutive valuation-one levels starting at \(x=\Syr^m(n)\).  Apply \cref{lem:consecutive-one-congruence}.  The restriction \(r\leq2\) is \cref{thm:no-three-scaleups}.
\end{proof}

\begin{definition}[Scale packets]
\label{def:scale-packets}
Let \(n>1\) be terminally bad.  Suppose that scale-up blocks begin at levels
\[
  b_1<b_2<b_3<\cdots,
\]
with block lengths \(r_j\in\{1,2\}\).  The \(j\)-th \emph{scale packet} is the interval
\[
  \Pi_j:=[b_j,b_{j+1})
\]
when \(b_{j+1}\) exists.  Its packet loss and packet surplus are
\[
  \Lambda_j:=L^{\rm low}_{b_j,b_{j+1}}+L^{\rm high}_{b_j,b_{j+1}},
  \qquad
  \Omega_j:=r_j-\Lambda_j.
\]
For a finite sequence of packets set
\[
  \Omega_{J,K}:=\sum_{j=J}^{K-1}\Omega_j.
\]
\end{definition}

\begin{proposition}[Exact packet budget]
\label{prop:exact-packet-budget}
Let \(n>1\) be terminally bad and suppose that the scale-up blocks are infinite.  For all \(J<K\),
\[
  q_{b_K}-q_{b_J}=\Omega_{J,K}.
\]
In particular, if \((q_m)\) is unbounded, then for every \(J\),
\[
  \sup_{K>J}\Omega_{J,K}=+\infty.
\]
\end{proposition}

\begin{proof}
The intervals \([b_j,b_{j+1})\), \(J\leq j<K\), partition \([b_J,b_K)\).  On each packet, the only positive scale contributions are the \(r_j\) scale-up levels in the initial block; all negative contributions are exactly the low-band and high-band losses entering \(\Lambda_j\).  Thus \cref{prop:signed-scale-budget} gives
\[
  q_{b_{j+1}}-q_{b_j}=r_j-\Lambda_j=\Omega_j.
\]
Summing over \(J\leq j<K\) proves the identity.  If \((q_m)\) is unbounded, then the scale at the later block starts is unbounded, since scale can increase only at scale-up blocks.  Hence \(q_{b_K}-q_{b_J}\), and therefore \(\Omega_{J,K}\), is unbounded above.
\end{proof}

\begin{problem}[Packet-surplus compensation]
\label{prob:packet-surplus-compensation}
Prove that every non-fixed least-representative terminal-ceiling-compatible eventual no-jump tail satisfies a packet-surplus bound: after some packet index \(J\), there is a constant \(C=C(J)\) such that
\[
  \Omega_{J,K}\leq C
  \qquad(K>J).
\]
Equivalently, prove that the positive contribution of valuation-one high-mantissa scale-up blocks is compensated, up to bounded error, by low-band and high-band scale losses on every non-fixed eventual no-jump tail.
\end{problem}

\begin{theorem}[Packet-compensation gateway]
\label{thm:packet-compensation-gateway}
Assume that there are no nontrivial accelerated cycles in the positive odd integers and that \cref{prob:packet-surplus-compensation} has a positive solution.  Then the Collatz conjecture holds.
\end{theorem}

\begin{proof}
Assume that Collatz fails.  Since nontrivial accelerated cycles are excluded, \cref{cor:cycle-free-failure-scaleups} gives a terminally bad odd integer \(n>1\) with infinitely many scale-up levels and unbounded scale.  After the stabilization time of \cref{def:stabilization-clock}, the realized prefix chain is an eventual no-jump tail of least-representative bad prefixes.  By \cref{prop:exact-packet-budget}, every tail of scale packets has unbounded partial packet surplus.  This contradicts the asserted packet-surplus compensation bound.  Therefore no terminally bad positive odd integer exists, and \cref{cor:bad-path} proves the Collatz conjecture.
\end{proof}

\begin{remark}[Why packet budgets are sharper than raw scale balance]
\Cref{prop:scale-balance-identity} already records the identity \(q_N-q_M=U_{M,N}-L_{M,N}\).  The packet budget keeps the same information but aligns it with the geometry of the only possible upward events: blocks of one or two valuation-one high-mantissa levels.  The congruence filter \cref{cor:scale-up-block-congruence} further shows that these upward blocks must start in very specific residue classes, namely \(-1\pmod4\) or \(-1\pmod8\).  The remaining terminal task is therefore not arbitrary growth control; it is the much narrower problem of proving that an eventual no-jump tail cannot accumulate unbounded packet surplus from these filtered scale-up blocks.
\end{remark}

\section{Packet-compensation target and record-ladder reduction}
\label{sec:packet-compensation-core}

The previous section reduces the unbounded escape front to packet surplus.  This section sharpens that target without claiming its solution.  The goal is to replace the qualitative phrase ``unbounded packet surplus'' by finite, checkable ladder intervals made only from explicitly classified positive packets.  All results in this section are unconditional; the last problem is the remaining packet-compensation theorem in its most local form.

\begin{definition}[Packet signs and dangerous packets]
\label{def:packet-signs-dangerous}
Let a terminally bad orbit have scale packets \(\Pi_j\) as in \cref{def:scale-packets}.  A packet is called \emph{positive}, \emph{neutral}, or \emph{negative} according as
\[
  \Omega_j>0,\qquad \Omega_j=0,\qquad \Omega_j<0.
\]
A positive packet is also called \emph{dangerous}.  It is called \emph{strongly dangerous} if \(\Omega_j\geq2\).
\end{definition}

\begin{proposition}[Positive-packet classification]
\label{prop:positive-packet-classification}
For every terminally bad orbit with \(n>1\), a packet \(\Pi_j\) is positive if and only if
\[
  \Lambda_j<r_j.
\]
Since \(r_j\in\{1,2\}\), the only positive-packet possibilities are
\[
  (r_j,\Lambda_j)=(1,0),\qquad (2,0),\qquad (2,1).
\]
Moreover, a packet is strongly dangerous if and only if
\[
  (r_j,\Lambda_j)=(2,0).
\]
\end{proposition}

\begin{proof}
By \cref{def:scale-packets},
\[
  \Omega_j=r_j-\Lambda_j.
\]
Thus \(\Omega_j>0\) is exactly \(\Lambda_j<r_j\).  By \cref{cor:scale-up-block-decomposition}, the block length satisfies \(r_j\in\{1,2\}\), and by definition \(\Lambda_j\) is a nonnegative integer.  The listed triples are therefore the only possibilities with \(r_j-\Lambda_j>0\).  Finally, \(\Omega_j\geq2\) can occur only when \(r_j=2\) and \(\Lambda_j=0\), and in that case \(\Omega_j=2\).
\end{proof}

\begin{corollary}[Loss-sparse form of positive packets]
\label{cor:loss-sparse-positive-packets}
Every positive packet is loss-sparse in the following precise sense.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item If \(r_j=1\), then positivity forces \(\Lambda_j=0\).  Hence every low level in \(\Pi_j\) has \(a_m=1\), and every high non-scale-up level in \(\Pi_j\) has \(a_m\leq2\).
  \item If \(r_j=2\), then positivity forces \(\Lambda_j\in\{0,1\}\).  Thus the whole packet contains at most one unit of scale loss.
\end{enumerate}
\end{corollary}

\begin{proof}
This is \cref{prop:positive-packet-classification} together with the definition
\[
  \Lambda_j=L^{\rm low}_{b_j,b_{j+1}}+L^{\rm high}_{b_j,b_{j+1}}.
\]
The loss \(L^{\rm low}\) is a sum of the nonnegative terms \(a_m-1\) over low levels \(s_m=1\), while \(L^{\rm high}\) is a sum of the nonnegative terms \((a_m-2)_+\) over high levels \(s_m=2\).  Therefore \(\Lambda_j=0\) is exactly the absence of all these loss units, and \(\Lambda_j\leq1\) allows at most one such unit.
\end{proof}

\begin{definition}[Packet partial sums and ladder intervals]
\label{def:packet-ladder-intervals}
Fix a packet tail starting at index \(J\).  For \(K\geq J\), set
\[
  S_J(K):=\Omega_{J,K},\qquad S_J(J):=0.
\]
A packet interval \([U,V)\), with \(J\leq U<V\), is called a \emph{positive ladder interval} if
\[
  \Omega_{U,T}>0\qquad(U<T\leq V).
\]
Its height is \(\Omega_{U,V}\).
\end{definition}

\begin{lemma}[Record-ladder extraction]
\label{lem:record-ladder-extraction}
Let \((\Omega_j)_{j\geq J}\) be any integer packet-surplus sequence.  If
\[
  \sup_{K>J}\Omega_{J,K}=+\infty,
\]
then for every integer \(H\geq1\) there exists a positive ladder interval \([U,V)\) with
\[
  \Omega_{U,V}\geq H.
\]
\end{lemma}

\begin{proof}
Write \(S(K)=\Omega_{J,K}\).  Since \(S(K)\) is unbounded above, choose \(V>J\) such that
\[
  S(V)>H+\min_{J\leq T\leq V}S(T).
\]
Let \(U\) be the last index in \([J,V)\) at which the minimum of \(S(T)\) over \(J\leq T\leq V\) is attained.  Then \(S(T)>S(U)\) for every \(U<T\leq V\), by the choice of the last minimum.  Hence
\[
  \Omega_{U,T}=S(T)-S(U)>0\qquad(U<T\leq V),
\]
so \([U,V)\) is a positive ladder interval.  Also
\[
  \Omega_{U,V}=S(V)-S(U)
  \geq S(V)-\min_{J\leq T\leq V}S(T)>H.
\]
Since the left side is an integer, it is at least \(H\).
\end{proof}

\begin{corollary}[Unbounded escape contains arbitrarily high ladders]
\label{cor:unbounded-escape-ladders}
Let \(n>1\) be an unbounded terminal no-jump escape.  Then on every sufficiently late packet tail and for every \(H\geq1\), there is a positive ladder interval of packet height at least \(H\).
\end{corollary}

\begin{proof}
Since the escape is unbounded, the dyadic scales \(q_m=\lfloor\log_2 R_m\rfloor\) are unbounded.  Scale can increase only at scale-up blocks by \cref{thm:exact-scale-walk}, so the scale-up blocks are infinite.  By the exact packet budget \cref{prop:exact-packet-budget}, every sufficiently late packet tail has unbounded partial packet surplus.  Apply \cref{lem:record-ladder-extraction} to that tail.
\end{proof}

\begin{proposition}[Ladder intervals are built from dangerous packets]
\label{prop:ladders-built-from-dangerous-packets}
Every positive ladder interval contains at least one dangerous packet.  More quantitatively, if \([U,V)\) is a positive ladder interval of height \(H\), then
\[
  \sum_{j=U}^{V-1}\max(\Omega_j,0)
  \geq H,
\]
and each positive summand is one of the three cases listed in \cref{prop:positive-packet-classification}.
\end{proposition}

\begin{proof}
The identity
\[
  \Omega_{U,V}=\sum_{j=U}^{V-1}\Omega_j
\]
implies
\[
  H\leq \Omega_{U,V}
  \leq \sum_{j=U}^{V-1}\max(\Omega_j,0).
\]
Thus at least one positive summand occurs whenever \(H\geq1\).  The classification of each positive summand is \cref{prop:positive-packet-classification}.
\end{proof}

\begin{problem}[Record-ladder compensation]
\label{prob:record-ladder-compensation}
Prove that every non-fixed least-representative terminal-ceiling-compatible eventual no-jump tail has a uniform ladder-height bound: after some packet index \(J\), there exists a constant \(C=C(J)\) such that every positive ladder interval \([U,V)\) with \(U\geq J\) satisfies
\[
  \Omega_{U,V}\leq C.
\]
Equivalently, prove that arbitrarily high positive record-packet ladders force either a strict jump, a one-step ceiling break, or entry into the fixed tail of \(1\).
\end{problem}

\begin{theorem}[Record-ladder compensation implies packet compensation]
\label{thm:record-compensation-implies-packet}
For a fixed non-fixed least-representative terminal-ceiling-compatible eventual no-jump tail, a positive solution of \cref{prob:record-ladder-compensation} implies the packet-surplus bound in \cref{prob:packet-surplus-compensation}.
\end{theorem}

\begin{proof}
Assume record-ladder compensation.  Then there are a packet index \(J\) and a constant \(C\) such that every positive ladder interval \([U,V)\) with \(U\geq J\) has height at most \(C\).  Suppose, for contradiction, that the packet-surplus bound fails on the tail starting at \(J\).  Then
\[
  \sup_{K>J}\Omega_{J,K}=+\infty.
\]
By \cref{lem:record-ladder-extraction}, for every \(H\geq1\) there is a positive ladder interval \([U,V)\) with \(U\geq J\) and height at least \(H\).  Choosing \(H>C\) contradicts the record-ladder bound.  Therefore \(\Omega_{J,K}\) is bounded above on the tail, which is the desired packet-surplus compensation.
\end{proof}

\begin{corollary}[Failure of packet compensation produces arbitrarily high ladders]
\label{cor:packet-failure-ladders}
If packet-surplus compensation fails on a packet tail \(J\), then that tail contains positive ladder intervals of arbitrarily large height.
\end{corollary}

\begin{proof}
Failure on the tail \(J\) means
\[
  \sup_{K>J}\Omega_{J,K}=+\infty.
\]
The conclusion is exactly \cref{lem:record-ladder-extraction}.
\end{proof}

\begin{theorem}[Record-ladder closure gateway]
\label{thm:record-ladder-gateway}
Assume that there are no nontrivial accelerated cycles in the positive odd integers and that \cref{prob:record-ladder-compensation} has a positive solution.  Then the Collatz conjecture holds.
\end{theorem}

\begin{proof}
By \cref{thm:record-compensation-implies-packet}, record-ladder compensation implies packet-surplus compensation on every non-fixed eventual no-jump tail.  Then \cref{thm:packet-compensation-gateway} applies, and gives the Collatz conjecture.
\end{proof}

\begin{remark}[Why this is the next reduction target]
The packet problem is now reduced to a finite local obstruction: exclude arbitrarily high positive ladder intervals made from loss-sparse packets of the three types
\[
  (r,\Lambda)=(1,0),\qquad(2,0),\qquad(2,1).
\]
This is strictly sharper than controlling all packets at once.  A future proof can focus on these record ladders and try to show that their repeated occurrence is incompatible with eventual no-jump least representatives, terminal ceilings, and the congruence filters \(-1\pmod4\) and \(-1\pmod8\) from \cref{cor:scale-up-block-congruence}.
\end{remark}

\section{Amplification splitting on positive record ladders}
\label{sec:amplification-splitting}

The packet and record-ladder reductions isolate the unbounded escape front, but
\cref{prob:record-ladder-compensation} is still a compensation problem.  This
section makes the next attack more explicit.  Every high positive record ladder
must amplify the orbit by a large factor.  The exact finite-word formula then
shows that this amplification has only two possible sources: either the ladder
word has large multiplicative surplus, or the finite-word offset dominates the
base point at the start of the ladder.  This does not close the escape front, but
it splits the remaining task into two precise channels.

\begin{definition}[Ladder block data]
\label{def:ladder-block-data}
Let \(n>1\) be an unbounded terminal no-jump escape, and let
\([U,V)\) be a packet interval with scale-up block starts \(b_U<b_V\).  Put
\[
  \ell_{U,V}:=b_V-b_U,
  \qquad
  K_{U,V}:=\sum_{m=b_U}^{b_V-1}a_m,
\]
and let
\[
  \mathcal L_{U,V}:=(a_{b_U},a_{b_U+1},\ldots,a_{b_V-1})
\]
be the finite valuation word read along the ladder.  Define
\[
  B_{U,V}:=B_{\ell_{U,V}}(\mathcal L_{U,V}).
\]
Finally, define the multiplicative surplus and the normalized offset dominance
of the ladder by
\[
  M_{U,V}:=\ell_{U,V}\log_2 3-K_{U,V},
  \qquad
  O_{U,V}:=\log_2\left(\frac{B_{U,V}}{2^{K_{U,V}}n_{b_U}}\right).
\]
\end{definition}

\begin{lemma}[Exact amplification identity for a ladder]
\label{lem:ladder-amplification-identity}
Let \(n>1\) be an unbounded terminal no-jump escape and let \([U,V)\) be a
positive ladder interval of packet height
\[
  H:=\Omega_{U,V}=q_{b_V}-q_{b_U}>0.
\]
Then
\[
  2^{H-1}<\frac{n_{b_V}}{n_{b_U}}<2^{H+1},
\]
and, with the notation of \cref{def:ladder-block-data},
\[
  \frac{n_{b_V}}{n_{b_U}}
  =
  \frac{3^{\ell_{U,V}}}{2^{K_{U,V}}}
  +
  \frac{B_{U,V}}{2^{K_{U,V}}n_{b_U}}.
\]
\end{lemma}

\begin{proof}
By \cref{def:scale-exponent-mantissa},
\[
  R_m=\frac{n_m}{n}=2^{q_m}\eta_m,
  \qquad 1\leq \eta_m<2.
\]
Therefore
\[
  \frac{n_{b_V}}{n_{b_U}}
  =\frac{R_{b_V}}{R_{b_U}}
  =2^{q_{b_V}-q_{b_U}}\frac{\eta_{b_V}}{\eta_{b_U}}
  =2^H\frac{\eta_{b_V}}{\eta_{b_U}}.
\]
Since \(1\leq\eta_{b_V}<2\) and \(1\leq\eta_{b_U}<2\), the displayed two-sided
bound follows.

For the second identity, apply the exact finite-iterate formula
\cref{thm:iterate-formula} to the orbit segment starting at \(n_{b_U}\) and
having valuation word \(\mathcal L_{U,V}\).  This gives
\[
  n_{b_V}
  =
  \frac{3^{\ell_{U,V}}n_{b_U}+B_{U,V}}{2^{K_{U,V}}}.
\]
Dividing by \(n_{b_U}\) proves the identity.
\end{proof}

\begin{corollary}[High-ladder dichotomy]
\label{cor:high-ladder-dichotomy}
Let \([U,V)\) be a positive ladder interval of height \(H\).  Then at least one
of the following two alternatives holds:
\[
  M_{U,V}>H-2,
\]
or
\[
  O_{U,V}>H-2.
\]
Equivalently,
\[
  H<2+\max\{M_{U,V},O_{U,V}\}.
\]
\end{corollary}

\begin{proof}
By \cref{lem:ladder-amplification-identity},
\[
  \frac{3^{\ell_{U,V}}}{2^{K_{U,V}}}
  +
  \frac{B_{U,V}}{2^{K_{U,V}}n_{b_U}}
  >2^{H-1}.
\]
If both summands were at most \(2^{H-2}\), their sum would be at most
\(2^{H-1}\), a contradiction.  Hence at least one summand is strictly larger
than \(2^{H-2}\).  Taking base-two logarithms gives the two alternatives and the
final equivalent bound.
\end{proof}

\begin{definition}[Two escape channels]
\label{def:two-escape-channels}
A positive ladder interval is called \emph{multiplicative-dominant} if
\[
  M_{U,V}>H-2,
\]
and \emph{offset-dominant} if
\[
  O_{U,V}>H-2.
\]
Thus \cref{cor:high-ladder-dichotomy} says that every high positive ladder lies
in at least one of these two channels.
\end{definition}

\begin{proposition}[Unbounded escape forces an unbounded channel]
\label{prop:unbounded-escape-forces-channel}
If an unbounded terminal no-jump escape exists, then for every integer
\(H_0\geq1\) there is a positive ladder interval \([U,V)\) of height
\(H\geq H_0\) for which at least one of the two inequalities
\[
  M_{U,V}>H-2,
  \qquad
  O_{U,V}>H-2
\]
holds.  In particular, along such an escape, the quantity
\[
  \max\{M_{U,V},O_{U,V}\}
\]
is unbounded on positive ladder intervals.
\end{proposition}

\begin{proof}
By \cref{cor:unbounded-escape-ladders}, every sufficiently late packet tail
contains positive ladder intervals of arbitrarily large height.  Applying
\cref{cor:high-ladder-dichotomy} to each of those ladders gives the asserted
channel alternative.  Since their heights are unbounded and
\(H<2+\max\{M_{U,V},O_{U,V}\}\), the maximum is also unbounded.
\end{proof}

\begin{problem}[Multiplicative ladder bound]
\label{prob:multiplicative-ladder-bound}
Prove that every non-fixed least-representative terminal-ceiling-compatible
eventual no-jump tail has an eventual upper bound on multiplicative surplus over
positive ladder intervals: there are a packet index \(J\) and a constant \(C_M\)
such that every positive ladder interval \([U,V)\) with \(U\geq J\) satisfies
\[
  M_{U,V}\leq C_M.
\]
\end{problem}

\begin{problem}[Offset-dominance ladder bound]
\label{prob:offset-ladder-bound}
Prove that every non-fixed least-representative terminal-ceiling-compatible
eventual no-jump tail has an eventual upper bound on normalized offset dominance
over positive ladder intervals: there are a packet index \(J\) and a constant
\(C_O\) such that every positive ladder interval \([U,V)\) with \(U\geq J\)
satisfies
\[
  O_{U,V}\leq C_O.
\]
\end{problem}

\begin{theorem}[Two-channel compensation criterion]
\label{thm:two-channel-compensation}
For a fixed non-fixed least-representative terminal-ceiling-compatible eventual
no-jump tail, positive solutions of \cref{prob:multiplicative-ladder-bound} and
\cref{prob:offset-ladder-bound} imply record-ladder compensation
\cref{prob:record-ladder-compensation} for that tail, and hence packet-surplus
compensation for that tail.
\end{theorem}

\begin{proof}
Let \(J\) be chosen after both channel bounds hold, and put
\(C:=2+\max\{C_M,C_O\}\).  For any positive ladder interval \([U,V)\) with
\(U\geq J\), \cref{cor:high-ladder-dichotomy} gives
\[
  H<2+\max\{M_{U,V},O_{U,V}\}\leq C.
\]
Thus all positive ladder intervals on the tail have uniformly bounded height,
which is exactly the record-ladder compensation statement.  Packet-surplus
compensation follows from \cref{thm:record-compensation-implies-packet}.
\end{proof}

\begin{theorem}[Two-channel escape-front gateway]
\label{thm:two-channel-escape-gateway}
Assume that there are no nontrivial accelerated cycles in the positive odd
integers and that \cref{prob:multiplicative-ladder-bound,prob:offset-ladder-bound}
have positive solutions for every non-fixed least-representative
terminal-ceiling-compatible eventual no-jump tail.  Then the Collatz conjecture
holds.
\end{theorem}

\begin{proof}
The two channel bounds imply record-ladder compensation on every non-fixed
eventual no-jump tail by \cref{thm:two-channel-compensation}.  Hence
\cref{thm:record-ladder-gateway} applies and gives the Collatz conjecture.
\end{proof}

\begin{remark}[What the split achieves]
The unbounded branch is no longer a single opaque packet-compensation problem.
A hypothetical escape must generate arbitrarily high positive record ladders, and
each such ladder must be explained by either a large multiplicative surplus of
its finite valuation word or a large offset term relative to its initial value.
Thus the next exact targets are \cref{prob:multiplicative-ladder-bound,prob:offset-ladder-bound}.
\end{remark}

\section{Offset dominance as right-edge suffix stress}
\label{sec:offset-suffix-stress}

The previous section splits every sufficiently high positive record ladder into
one of two channels.  This section attacks the offset channel.  The point is that
\(B_{U,V}\) is not an opaque error term: after normalization by
\(2^{K_{U,V}}n_{b_U}\), it is an exact soft maximum of multiplicative surpluses
of suffixes ending at the right edge of the ladder.  Thus offset dominance can
occur only if a hidden right-edge suffix has sufficiently large multiplicative
surplus relative to the starting value of the ladder.

\begin{definition}[Right-edge suffix surplus]
\label{def:right-edge-suffix-surplus}
Let \([U,V)\) be a positive ladder interval with ladder word
\[
  \mathcal L_{U,V}=(a_{b_U},a_{b_U+1},\ldots,a_{b_V-1})
\]
of length \(\ell=\ell_{U,V}\).  For \(0\leq j\leq \ell\), set
\[
  K^{U,V}_j:=\sum_{t=0}^{j-1}a_{b_U+t},
  \qquad K^{U,V}_0:=0,
\]
so that \(K^{U,V}_\ell=K_{U,V}\).  For \(0\leq i\leq \ell-1\), define the
\emph{right-edge suffix surplus}
\[
  \Sigma^{\rm suf}_{i;U,V}
  :=(\ell-i)\log_2 3-\bigl(K^{U,V}_\ell-K^{U,V}_i\bigr).
\]
Finally put
\[
  \Sigma^{*}_{U,V}:=\max_{0\leq i\leq \ell-1}\Sigma^{\rm suf}_{i;U,V}.
\]
\end{definition}

\begin{lemma}[Exact suffix expansion of the normalized offset]
\label{lem:exact-suffix-offset-expansion}
For every positive ladder interval \([U,V)\),
\[
  \frac{B_{U,V}}{2^{K_{U,V}}n_{b_U}}
  =
  \frac{1}{3n_{b_U}}
  \sum_{i=0}^{\ell_{U,V}-1}2^{\Sigma^{\rm suf}_{i;U,V}}.
\]
Equivalently,
\[
  O_{U,V}
  =
  \log_2\left(\sum_{i=0}^{\ell_{U,V}-1}
       2^{\Sigma^{\rm suf}_{i;U,V}}\right)
  -\log_2(3n_{b_U}).
\]
\end{lemma}

\begin{proof}
By the definition of the finite-word offset,
\[
  B_{U,V}
  =\sum_{i=0}^{\ell-1}3^{\ell-1-i}2^{K^{U,V}_i}.
\]
Dividing by \(2^{K^{U,V}_\ell}n_{b_U}\) gives
\[
  \frac{B_{U,V}}{2^{K^{U,V}_\ell}n_{b_U}}
  =\frac1{n_{b_U}}
   \sum_{i=0}^{\ell-1}3^{\ell-1-i}
      2^{-\left(K^{U,V}_\ell-K^{U,V}_i\right)}.
\]
Since
\[
  3^{\ell-1-i}2^{-\left(K^{U,V}_\ell-K^{U,V}_i\right)}
  =\frac13\,
    2^{(\ell-i)\log_2 3-\left(K^{U,V}_\ell-K^{U,V}_i\right)},
\]
the first formula follows from \cref{def:right-edge-suffix-surplus}.  Taking
base-two logarithms gives the formula for \(O_{U,V}\).
\end{proof}

\begin{corollary}[Soft-maximum offset bounds]
\label{cor:softmax-offset-bounds}
For every positive ladder interval \([U,V)\),
\[
  \Sigma^{*}_{U,V}-\log_2(3n_{b_U})
  \leq O_{U,V}
  \leq
  \Sigma^{*}_{U,V}+\log_2\ell_{U,V}-\log_2(3n_{b_U}).
\]
\end{corollary}

\begin{proof}
For any finite set of real numbers \(s_i\),
\[
  \max_i s_i\leq \log_2\left(\sum_i2^{s_i}\right)
  \leq \max_i s_i+\log_2 N,
\]
where \(N\) is the number of terms.  Apply this with
\(s_i=\Sigma^{\rm suf}_{i;U,V}\) and \(N=\ell_{U,V}\), then use
\cref{lem:exact-suffix-offset-expansion}.
\end{proof}

\begin{corollary}[Offset dominance forces hidden suffix surplus]
\label{cor:offset-dominance-hidden-suffix}
Let \([U,V)\) be an offset-dominant positive ladder interval of height
\(H=q_{b_V}-q_{b_U}\).  Then there exists \(0\leq i\leq\ell_{U,V}-1\) such that
\[
  \Sigma^{\rm suf}_{i;U,V}
  >H-2+\log_2(3n_{b_U})-\log_2\ell_{U,V}.
\]
In particular, since \(n_{b_U}\geq2^{q_{b_U}}\), there exists such a suffix with
\[
  \Sigma^{\rm suf}_{i;U,V}
  >q_{b_V}-2+\log_2 3-\log_2\ell_{U,V}.
\]
\end{corollary}

\begin{proof}
Offset dominance means \(O_{U,V}>H-2\).  The upper bound in
\cref{cor:softmax-offset-bounds} gives
\[
  H-2
  <\Sigma^{*}_{U,V}+\log_2\ell_{U,V}-\log_2(3n_{b_U}),
\]
which proves the first assertion by the definition of \(\Sigma^*_{U,V}\).  For
the second assertion, use \(n_{b_U}\geq2^{q_{b_U}}\) and
\(H+q_{b_U}=q_{b_V}\).
\end{proof}

\begin{definition}[Offset suffix-stress]
\label{def:offset-suffix-stress}
The \emph{upper offset suffix-stress} of a positive ladder interval is
\[
  \mathfrak S^{\rm off}_{U,V}
  :=\Sigma^{*}_{U,V}+\log_2\ell_{U,V}-\log_2(3n_{b_U}).
\]
Thus \cref{cor:softmax-offset-bounds} gives the unconditional estimate
\[
  O_{U,V}\leq \mathfrak S^{\rm off}_{U,V}.
\]
\end{definition}

\begin{problem}[Right-edge suffix-stress bound]
\label{prob:right-edge-suffix-stress-bound}
Prove that every non-fixed least-representative terminal-ceiling-compatible
eventual no-jump tail has an eventual upper bound on offset suffix-stress over
positive ladder intervals: there are a packet index \(J\) and a constant \(C_S\)
such that every positive ladder interval \([U,V)\) with \(U\geq J\) satisfies
\[
  \mathfrak S^{\rm off}_{U,V}\leq C_S.
\]
Equivalently, one must prevent the right-edge suffix surplus maximum from
keeping pace with \(\log_2 n_{b_U}\) up to the logarithmic length allowance
\(\log_2\ell_{U,V}\).
\end{problem}

\begin{proposition}[Suffix-stress bound implies offset-dominance bound]
\label{prop:suffix-stress-implies-offset-bound}
For any fixed non-fixed least-representative terminal-ceiling-compatible
eventual no-jump tail, a positive solution of
\cref{prob:right-edge-suffix-stress-bound} implies the offset-dominance ladder
bound \cref{prob:offset-ladder-bound} for that tail.
\end{proposition}

\begin{proof}
If \(\mathfrak S^{\rm off}_{U,V}\leq C_S\) eventually on positive ladders, then
\cref{def:offset-suffix-stress} gives
\[
  O_{U,V}\leq \mathfrak S^{\rm off}_{U,V}\leq C_S
\]
for all sufficiently late positive ladder intervals.  This is exactly
\cref{prob:offset-ladder-bound}, with \(C_O=C_S\).
\end{proof}

\begin{proposition}[Length-moderate suffix control kills offset dominance]
\label{prop:length-moderate-suffix-control}
Let \([U,V)\) range over sufficiently late positive ladder intervals of a fixed
non-fixed least-representative terminal-ceiling-compatible eventual no-jump tail.
Assume that there are constants \(A\in\mathbb R\), \(C_L\geq1\), and
\(0\leq\theta<1\) such that
\[
  \ell_{U,V}\leq C_L n_{b_U}^{\theta}
\]
and
\[
  \Sigma^{*}_{U,V}\leq (1-\theta)\log_2 n_{b_U}+A
\]
for all such ladders.  Then the offset-dominance bound holds, quantitatively,
\[
  O_{U,V}\leq A+\log_2 C_L-\log_2 3.
\]
\end{proposition}

\begin{proof}
By \cref{cor:softmax-offset-bounds},
\[
  O_{U,V}
  \leq \Sigma^{*}_{U,V}+\log_2\ell_{U,V}-\log_2(3n_{b_U}).
\]
Using the two assumptions gives
\[
  O_{U,V}
  \leq (1-\theta)\log_2 n_{b_U}+A
      +\log_2 C_L+\theta\log_2 n_{b_U}
      -\log_2 3-\log_2 n_{b_U},
\]
which simplifies to the asserted bound.
\end{proof}

\begin{proposition}[Suffix-stress escape-front gateway]
\label{prop:suffix-stress-escape-gateway}
Assume that there are no nontrivial accelerated cycles in the positive odd
integers, that \cref{prob:multiplicative-ladder-bound} has a positive solution
for every non-fixed least-representative terminal-ceiling-compatible eventual
no-jump tail, and that \cref{prob:right-edge-suffix-stress-bound} has a positive
solution for every such tail.  Then the Collatz conjecture holds.
\end{proposition}

\begin{proof}
By \cref{prop:suffix-stress-implies-offset-bound}, the right-edge suffix-stress
bound gives the offset-dominance ladder bound.  The multiplicative ladder bound
and the offset-dominance ladder bound then imply the two-channel compensation
criterion \cref{thm:two-channel-compensation}.  The two-channel escape-front
gateway \cref{thm:two-channel-escape-gateway} gives the Collatz conjecture under
cycle exclusion.
\end{proof}

\begin{remark}[What the offset attack achieves]
The offset channel has been converted into a precise suffix-stress problem.  A
large normalized offset is possible only when a right-edge suffix of the same
ladder carries enough multiplicative surplus to overcome the current starting
size \(n_{b_U}\), up to the harmless soft-maximum allowance \(\log_2\ell_{U,V}\).
Thus offset dominance is not a third independent mechanism; it is hidden
multiplicative surplus occurring inside the right edge of the ladder.
\end{remark}

\section{Direct suffix-stress pruning by logarithmic shallow returns}
\label{sec:suffix-stress-pruning}

The suffix-stress formulation still contains a maximum over all right-edge
suffixes.  This section attacks that maximum directly.  A large right-edge
suffix surplus cannot be hidden at arbitrary scale: the same suffix produces a
large ordinary amplification from its own starting point to the right edge of the
ladder.  Comparing this amplification with dyadic height bands forces the suffix
to begin at logarithmically small scale, relative to the length of the ladder,
whenever the ladder is offset-dominant.  Thus the offset channel is reduced to a
new and more geometric obstruction: high positive record ladders with an
internal logarithmically shallow return.

\begin{definition}[Right-edge suffix scale gap]
\label{def:right-edge-suffix-scale-gap}
Let \([U,V)\) be a positive ladder interval of length
\(\ell=\ell_{U,V}\).  For \(0\leq i\leq \ell-1\), put
\[
  t_i:=b_U+i
\]
and define the scale gap from the suffix start to the right edge by
\[
  G_{i;U,V}:=q_{b_V}-q_{t_i}.
\]
We say that the suffix start \(t_i\) is \emph{logarithmically shallow} for the
ladder \([U,V)\) if
\[
  q_{t_i}<\log_2\ell_{U,V}+3-\log_2 3.
\]
\end{definition}

\begin{lemma}[Suffix surplus is bounded by suffix scale gain]
\label{lem:suffix-surplus-scale-gain}
For every positive ladder interval \([U,V)\) and every right-edge suffix start
\(t_i=b_U+i\),
\[
  \Sigma^{\rm suf}_{i;U,V}<G_{i;U,V}+1.
\]
\end{lemma}

\begin{proof}
Let \(r=\ell_{U,V}-i\) and
\[
  K^{\rm suf}_{i;U,V}:=K^{U,V}_\ell-K^{U,V}_i.
\]
The exact finite-word formula applied to the suffix from \(t_i\) to \(b_V\)
gives
\[
  \frac{n_{b_V}}{n_{t_i}}
  =
  \frac{3^r}{2^{K^{\rm suf}_{i;U,V}}}
  +
  \frac{B^{\rm suf}_{i;U,V}}{2^{K^{\rm suf}_{i;U,V}}n_{t_i}},
\]
where \(B^{\rm suf}_{i;U,V}>0\) is the offset of the suffix word.  Hence
\[
  \frac{n_{b_V}}{n_{t_i}}
  >
  \frac{3^r}{2^{K^{\rm suf}_{i;U,V}}}
  =2^{\Sigma^{\rm suf}_{i;U,V}}.
\]
On the other hand, by the dyadic scale decomposition
\(n_m/n=2^{q_m}\eta_m\) with \(1\leq \eta_m<2\),
\[
  \frac{n_{b_V}}{n_{t_i}}
  =2^{q_{b_V}-q_{t_i}}\frac{\eta_{b_V}}{\eta_{t_i}}
  <2^{G_{i;U,V}+1}.
\]
Combining the two strict inequalities gives
\(2^{\Sigma^{\rm suf}_{i;U,V}}<2^{G_{i;U,V}+1}\), hence the claim.
\end{proof}

\begin{theorem}[Offset dominance forces a logarithmically shallow suffix]
\label{thm:offset-dominance-forces-shallow-suffix}
Let \([U,V)\) be an offset-dominant positive ladder interval of height
\[
  H=q_{b_V}-q_{b_U}.
\]
Then \([U,V)\) contains a logarithmically shallow right-edge suffix start.  More
precisely, there exists \(0\leq i\leq \ell_{U,V}-1\) such that
\[
  q_{t_i}<\log_2\ell_{U,V}+3-\log_2 3.
\]
\end{theorem}

\begin{proof}
By \cref{cor:offset-dominance-hidden-suffix}, there exists
\(0\leq i\leq\ell_{U,V}-1\) such that
\[
  \Sigma^{\rm suf}_{i;U,V}
  >H-2+\log_2(3n_{b_U})-\log_2\ell_{U,V}.
\]
Since \(n_{b_U}\geq 2^{q_{b_U}}\), this implies
\[
  \Sigma^{\rm suf}_{i;U,V}
  >H-2+\log_2 3+q_{b_U}-\log_2\ell_{U,V}.
\]
By \cref{lem:suffix-surplus-scale-gain},
\[
  \Sigma^{\rm suf}_{i;U,V}<q_{b_V}-q_{t_i}+1
  =H+q_{b_U}-q_{t_i}+1.
\]
Combining the last two inequalities and cancelling \(H+q_{b_U}\) gives
\[
  -2+\log_2 3-\log_2\ell_{U,V}<1-q_{t_i},
\]
which is equivalent to
\[
  q_{t_i}<\log_2\ell_{U,V}+3-\log_2 3.
\]
Thus the suffix start is logarithmically shallow.
\end{proof}

\begin{corollary}[Deep ladders are not offset-dominant]
\label{cor:deep-ladders-not-offset-dominant}
Let \([U,V)\) be a positive ladder interval.  If every right-edge suffix start
\(t_i=b_U+i\), \(0\leq i\leq \ell_{U,V}-1\), satisfies
\[
  q_{t_i}\geq \log_2\ell_{U,V}+3-\log_2 3,
\]
then \([U,V)\) is not offset-dominant.
\end{corollary}

\begin{proof}
This is the contrapositive of
\cref{thm:offset-dominance-forces-shallow-suffix}.
\end{proof}

\begin{problem}[Logarithmic shallow-return obstruction]
\label{prob:log-shallow-return-obstruction}
Prove that every non-fixed least-representative terminal-ceiling-compatible
eventual no-jump tail has an eventual height bound for positive ladder intervals
which contain a logarithmically shallow right-edge suffix start.  Equivalently,
prove that there are a packet index \(J\) and a constant \(C_{\rm sh}\) such
that every positive ladder interval \([U,V)\) with \(U\geq J\) and
\[
  q_{b_U+i}<\log_2\ell_{U,V}+3-\log_2 3
\]
for some \(0\leq i\leq \ell_{U,V}-1\) satisfies
\[
  q_{b_V}-q_{b_U}\leq C_{\rm sh}.
\]
\end{problem}

\begin{proposition}[Multiplicative bound plus shallow-return obstruction closes the unbounded front]
\label{prop:multiplicative-shallow-gateway}
For a fixed non-fixed least-representative terminal-ceiling-compatible eventual
no-jump tail, assume the multiplicative ladder bound
\cref{prob:multiplicative-ladder-bound} and the logarithmic shallow-return
obstruction \cref{prob:log-shallow-return-obstruction}.  Then record-ladder
compensation \cref{prob:record-ladder-compensation} holds for that tail, and
hence packet-surplus compensation holds for that tail.
\end{proposition}

\begin{proof}
Let \(J\) be chosen so that both assumptions hold after packet index \(J\), and
let \(C_M\) and \(C_{\rm sh}\) be the corresponding constants.  Consider a
positive ladder interval \([U,V)\) with \(U\geq J\), and put
\(H=q_{b_V}-q_{b_U}\).  If
\[
  H>2+C_M,
\]
then the multiplicative alternative in \cref{cor:high-ladder-dichotomy} is
impossible, because \(M_{U,V}\leq C_M\).  Therefore \([U,V)\) must be
offset-dominant.  By
\cref{thm:offset-dominance-forces-shallow-suffix}, the ladder contains a
logarithmically shallow right-edge suffix start.  The shallow-return obstruction
then gives \(H\leq C_{\rm sh}\).  Hence every sufficiently late positive ladder
has
\[
  H\leq \max\{2+C_M,C_{\rm sh}\}.
\]
This is exactly record-ladder compensation.  Packet-surplus compensation follows
from \cref{thm:record-compensation-implies-packet}.
\end{proof}

\begin{proposition}[Shallow-return escape-front gateway]
\label{prop:shallow-return-escape-gateway}
Assume that there are no nontrivial accelerated cycles in the positive odd
integers, that \cref{prob:multiplicative-ladder-bound} has a positive solution
for every non-fixed least-representative terminal-ceiling-compatible eventual
no-jump tail, and that \cref{prob:log-shallow-return-obstruction} has a positive
solution for every such tail.  Then the Collatz conjecture holds.
\end{proposition}

\begin{proof}
By \cref{prop:multiplicative-shallow-gateway}, the two unbounded-front
assumptions imply packet-surplus compensation on every non-fixed eventual
no-jump tail.  The two-front closure theorem \cref{thm:two-front-closure} then
applies under cycle exclusion and gives the Collatz conjecture.
\end{proof}

\begin{remark}[What this pruning step achieves]
The right-edge suffix-stress target is sharpened into a scale-geometric target.
Offset dominance cannot persist on high record ladders whose interior stays deep
in dyadic scale.  A high offset-dominant ladder must contain a suffix start at
scale only logarithmic in the ladder length.  Therefore the offset channel has
been reduced to a shallow-return obstruction: repeated high record gains would
have to be accompanied by recurrent logarithmic resets inside the same ladders.
\end{remark}

\section{Base-scale localization of shallow returns}
\label{sec:base-scale-localization}

The logarithmic shallow-return obstruction in \cref{sec:suffix-stress-pruning}
can be sharpened once the packet-ladder geometry is used.  A positive packet
ladder is not merely a pair of endpoint scales: by definition every intermediate
packet endpoint is above the ladder base.  Since scale-up events occur only at
packet beginnings and the remainder of a packet is non-increasing in scale, the
whole interior of a positive ladder stays above its base scale.  Consequently the
shallow suffix forced by offset dominance cannot be a hidden deep internal dip.
It forces the base scale of the ladder itself to be logarithmic in the ladder
length.  Equivalently, an offset-dominant ladder beginning at scale
\(q_{b_U}\) must have length exponential in \(q_{b_U}\).

\begin{lemma}[Packet floor between scale-up blocks]
\label{lem:packet-floor-between-blocks}
Let \(n>1\) be terminally bad, and let \([b_j,b_{j+1})\) be one scale packet.
Then for every level \(m\in[b_j,b_{j+1}]\),
\[
  q_m\geq \min\{q_{b_j},q_{b_{j+1}}\}.
\]
\end{lemma}

\begin{proof}
Let the initial scale-up block of the packet have length \(r_j\in\{1,2\}\).  On
this block the scale increases by one at each level, so
\[
  q_m\geq q_{b_j}\qquad(b_j\leq m\leq b_j+r_j).
\]
After the initial block and before the next packet begins there are no scale-up
levels, by the definition of \(b_{j+1}\) as the next scale-up block start.  Hence
\cref{thm:exact-scale-walk} gives
\[
  q_{m+1}\leq q_m
\]
throughout the remaining part of the packet.  Therefore, for
\(b_j+r_j\leq m\leq b_{j+1}\), the scale is bounded below by its value at the
right endpoint \(b_{j+1}\).  Combining the two subintervals gives the asserted
minimum bound.
\end{proof}

\begin{corollary}[Interior floor of a positive ladder]
\label{cor:positive-ladder-interior-floor}
Let \([U,V)\) be a positive ladder interval.  Then every level in its underlying
orbit interval satisfies
\[
  q_m\geq q_{b_U}\qquad(b_U\leq m\leq b_V).
\]
\end{corollary}

\begin{proof}
For each packet \([b_j,b_{j+1})\) with \(U\leq j<V\), positivity of the ladder
means
\[
  q_{b_T}-q_{b_U}=\Omega_{U,T}>0\qquad(U<T\leq V).
\]
Thus \(q_{b_j}\geq q_{b_U}\) and \(q_{b_{j+1}}>q_{b_U}\) for every
\(U\leq j<V\).  Applying \cref{lem:packet-floor-between-blocks} on each packet
therefore gives \(q_m\geq q_{b_U}\) throughout \([b_U,b_V]\).
\end{proof}

\begin{theorem}[Offset dominance localizes at the ladder base]
\label{thm:offset-dominance-base-scale}
Let \([U,V)\) be an offset-dominant positive ladder interval of length
\(\ell_{U,V}=b_V-b_U\).  Then
\[
  q_{b_U}<\log_2\ell_{U,V}+3-\log_2 3.
\]
Equivalently,
\[
  \ell_{U,V}>\frac{3}{8}\,2^{q_{b_U}}.
\]
\end{theorem}

\begin{proof}
By \cref{thm:offset-dominance-forces-shallow-suffix}, offset dominance gives a
right-edge suffix start \(t_i=b_U+i\) such that
\[
  q_{t_i}<\log_2\ell_{U,V}+3-\log_2 3.
\]
By the interior floor of a positive ladder, \cref{cor:positive-ladder-interior-floor},
we also have
\[
  q_{t_i}\geq q_{b_U}.
\]
The first displayed inequality therefore holds with \(q_{b_U}\) in place of
\(q_{t_i}\).  Exponentiating gives
\[
  2^{q_{b_U}}<2^{3-\log_2 3}\ell_{U,V}=\frac{8}{3}\ell_{U,V},
\]
which is the equivalent length-cost form.
\end{proof}

\begin{corollary}[High-base ladders are not offset-dominant unless exponentially long]
\label{cor:high-base-not-offset-dominant}
Let \([U,V)\) be a positive ladder interval.  If
\[
  \ell_{U,V}\leq\frac{3}{8}\,2^{q_{b_U}},
\]
then \([U,V)\) is not offset-dominant.
\end{corollary}

\begin{proof}
This is the contrapositive of \cref{thm:offset-dominance-base-scale}.
\end{proof}

\begin{problem}[Base-start obstruction]
\label{prob:log-base-start-obstruction}
Prove that every non-fixed least-representative terminal-ceiling-compatible
eventual no-jump tail has an eventual height bound for positive ladder intervals
whose base scale is logarithmic in their length.  Equivalently, prove that there
are a packet index \(J\) and a constant \(C_{\rm base}\) such that every positive
ladder interval \([U,V)\) with \(U\geq J\) and
\[
  q_{b_U}<\log_2\ell_{U,V}+3-\log_2 3
\]
satisfies
\[
  q_{b_V}-q_{b_U}\leq C_{\rm base}.
\]
\end{problem}

\begin{proposition}[Base-start obstruction implies shallow-return obstruction]
\label{prop:base-start-implies-shallow-return}
For a fixed non-fixed least-representative terminal-ceiling-compatible eventual
no-jump tail, a positive solution of \cref{prob:log-base-start-obstruction}
implies the logarithmic shallow-return obstruction
\cref{prob:log-shallow-return-obstruction}.
\end{proposition}

\begin{proof}
Let \([U,V)\) be a positive ladder interval containing a logarithmically shallow
right-edge suffix start \(t_i\).  Then
\[
  q_{t_i}<\log_2\ell_{U,V}+3-\log_2 3.
\]
By \cref{cor:positive-ladder-interior-floor}, \(q_{b_U}\leq q_{t_i}\).  Hence
\[
  q_{b_U}<\log_2\ell_{U,V}+3-\log_2 3.
\]
The base-start obstruction therefore bounds the height of every sufficiently
late shallow-return ladder, which is exactly
\cref{prob:log-shallow-return-obstruction}.
\end{proof}

\begin{proposition}[Multiplicative bound plus base-start obstruction closes the unbounded front]
\label{prop:multiplicative-base-start-gateway}
For a fixed non-fixed least-representative terminal-ceiling-compatible eventual
no-jump tail, assume the multiplicative ladder bound
\cref{prob:multiplicative-ladder-bound} and the base-start
obstruction \cref{prob:log-base-start-obstruction}.  Then record-ladder
compensation \cref{prob:record-ladder-compensation} holds for that tail, and
hence packet-surplus compensation holds for that tail.
\end{proposition}

\begin{proof}
Let \(J\) be chosen so that both assumptions hold after packet index \(J\), and
let \(C_M\) and \(C_{\rm base}\) be the corresponding constants.  Let \([U,V)\)
be a positive ladder interval with \(U\geq J\), and put
\[
  H=q_{b_V}-q_{b_U}.
\]
If \(H>2+C_M\), the multiplicative alternative in
\cref{cor:high-ladder-dichotomy} is impossible.  Hence \([U,V)\) is
offset-dominant.  By \cref{thm:offset-dominance-base-scale}, it satisfies the
base-start condition
\[
  q_{b_U}<\log_2\ell_{U,V}+3-\log_2 3.
\]
The base-start obstruction then gives \(H\leq C_{\rm base}\).  Thus every
sufficiently late positive ladder satisfies
\[
  H\leq \max\{2+C_M,C_{\rm base}\}.
\]
This is record-ladder compensation, and packet-surplus compensation follows from
\cref{thm:record-compensation-implies-packet}.
\end{proof}

\begin{proposition}[Base-start escape-front gateway]
\label{prop:base-start-escape-gateway}
Assume that there are no nontrivial accelerated cycles in the positive odd
integers, that \cref{prob:multiplicative-ladder-bound} has a positive solution
for every non-fixed least-representative terminal-ceiling-compatible eventual
no-jump tail, and that \cref{prob:log-base-start-obstruction} has a positive
solution for every such tail.  Then the Collatz conjecture holds.
\end{proposition}

\begin{proof}
By \cref{prop:multiplicative-base-start-gateway}, the two unbounded-front
assumptions imply packet-surplus compensation on every non-fixed eventual
no-jump tail.  The two-front closure theorem \cref{thm:two-front-closure} then
applies under cycle exclusion and gives the Collatz conjecture.
\end{proof}

\begin{remark}[What the base-scale localization achieves]
The logarithmic shallow-return target no longer allows a hidden deep dip inside a
positive record ladder.  Positivity of the ladder and the packet structure force
the whole interior to stay above the ladder base.  Therefore an offset-dominant
ladder must begin at scale only logarithmic in its own length, or equivalently it
must pay an exponential length cost in its base scale.  The unbounded escape
front is thereby sharpened from an internal shallow-return problem to a
base-start length-cost problem.
\end{remark}

\section{Exponential length-cost and base-start splitting}
\label{sec:exponential-length-cost}

The base-scale localization theorem turns offset dominance into an exponential
length cost: an offset-dominant positive ladder beginning at dyadic base scale
\(q_{b_U}\) must have length at least a fixed multiple of \(2^{q_{b_U}}\).
This section attacks the resulting base-start obstruction.  The new point is
that such an exponential length cost cannot remain amorphous.  It must appear in
one of two concrete ways: either the ladder contains very many packet beginnings
and hence very many filtered scale-up blocks, or one of its packets is itself a
very long scale-up-free interval.  Thus the base-start front splits into a
``many filtered starts'' channel and a ``long quiet packet'' channel.

\begin{definition}[Base-length ratio and packet lengths]
\label{def:base-length-ratio}
Let \([U,V)\) be a positive ladder interval.  Its \emph{base-length ratio} is
\[
  \Lambda_{U,V}:=\ell_{U,V}\,2^{-q_{b_U}}.
\]
For \(U\leq j<V\), write
\[
  \lambda_j:=b_{j+1}-b_j
\]
for the length of the \(j\)-th scale packet.  Thus
\[
  \ell_{U,V}=\sum_{j=U}^{V-1}\lambda_j.
\]
We call \([U,V)\) \emph{base-long} if
\[
  \Lambda_{U,V}>\frac{3}{8},
\]
or equivalently \(\ell_{U,V}>(3/8)2^{q_{b_U}}\).
\end{definition}

\begin{proposition}[Base-start condition equals base-long condition]
\label{prop:base-start-equals-base-long}
For a positive ladder interval \([U,V)\), the base-start inequality
\[
  q_{b_U}<\log_2\ell_{U,V}+3-\log_2 3
\]
is equivalent to the base-long condition
\[
  \ell_{U,V}>\frac{3}{8}\,2^{q_{b_U}}.
\]
\end{proposition}

\begin{proof}
The displayed base-start inequality is equivalent to
\[
  2^{q_{b_U}}<2^{3-\log_2 3}\ell_{U,V}=\frac{8}{3}\ell_{U,V},
\]
which is exactly \(\ell_{U,V}>(3/8)2^{q_{b_U}}\).
\end{proof}

\begin{lemma}[Packet-start base scales diverge on unbounded escapes]
\label{lem:packet-base-scales-diverge}
Let \(n>1\) be an unbounded terminal no-jump escape.  Then
\[
  q_{b_j}\longrightarrow\infty
\]
along the packet starts.
\end{lemma}

\begin{proof}
Suppose not.  Then for some integer \(B\) there are infinitely many packet starts
\(b_j\) with \(q_{b_j}\leq B\).  Since
\[
  n_{b_j}=n\,2^{q_{b_j}}\eta_{b_j},\qquad 1\leq\eta_{b_j}<2,
\]
all these values lie in the finite set of positive odd integers below
\(2^{B+1}n\).  Two of them must therefore be equal.  The accelerated Syracuse
map is deterministic, so equality at two different times makes the subsequent
orbit periodic and hence bounded.  This contradicts the assumed unboundedness.
\end{proof}

\begin{theorem}[Failure of base-start obstruction produces high-base base-long ladders]
\label{thm:base-start-failure-high-base-long}
Let a fixed non-fixed least-representative terminal-ceiling-compatible eventual
no-jump tail be an unbounded terminal no-jump escape.  If the base-start
obstruction \cref{prob:log-base-start-obstruction} fails for this tail, then
there are positive ladder intervals \([U_r,V_r)\), with \(U_r\to\infty\), such
that
\[
  q_{b_{U_r}}\to\infty,
  \qquad
  q_{b_{V_r}}-q_{b_{U_r}}\to\infty,
\]
and
\[
  \ell_{U_r,V_r}>\frac{3}{8}\,2^{q_{b_{U_r}}}.
\]
\end{theorem}

\begin{proof}
Failure of \cref{prob:log-base-start-obstruction} gives, for arbitrarily large
height bounds and arbitrarily late packet indices, positive ladder intervals
satisfying the base-start inequality and having unbounded height.  By
\cref{prop:base-start-equals-base-long}, these intervals are base-long.  Since
the tail is an unbounded terminal no-jump escape, \cref{lem:packet-base-scales-diverge}
shows that, after passing to a later subsequence, their base scales
\(q_{b_U}\) tend to infinity.
\end{proof}

\begin{lemma}[Square-root splitting of the exponential length cost]
\label{lem:sqrt-length-cost-splitting}
Let \([U,V)\) be a base-long positive ladder interval and put
\[
  Q:=q_{b_U}.
\]
Then at least one of the following two alternatives holds:
\[
  V-U>2^{Q/2},
\]
or
\[
  \max_{U\leq j<V}\lambda_j>\frac{3}{8}\,2^{Q/2}.
\]
\end{lemma}

\begin{proof}
If both alternatives failed, then \(V-U\leq2^{Q/2}\) and
\(\lambda_j\leq(3/8)2^{Q/2}\) for every \(U\leq j<V\).  Hence
\[
  \ell_{U,V}
  =\sum_{j=U}^{V-1}\lambda_j
  \leq (V-U)\max_{U\leq j<V}\lambda_j
  \leq \frac{3}{8}2^Q,
\]
contradicting base-longness.
\end{proof}

\begin{problem}[Many-packet base-long obstruction]
\label{prob:many-packet-base-long-obstruction}
Prove that every non-fixed eventual no-jump tail satisfying the
least-representative and terminal-ceiling conditions has an eventual height
bound for base-long positive ladders with many packet starts.  Equivalently, prove that there are a packet
index \(J\) and a constant \(C_{\rm many}\) such that every positive ladder
interval \([U,V)\) with \(U\geq J\),
\[
  \ell_{U,V}>\frac{3}{8}2^{q_{b_U}}
  \qquad\text{and}\qquad
  V-U>2^{q_{b_U}/2},
\]
satisfies
\[
  q_{b_V}-q_{b_U}\leq C_{\rm many}.
\]
\end{problem}

\begin{problem}[Long-packet base-long obstruction]
\label{prob:long-packet-base-long-obstruction}
Prove that every non-fixed eventual no-jump tail satisfying the
least-representative and terminal-ceiling conditions has an eventual height
bound for base-long positive ladders containing a very long quiet packet.  Equivalently, prove that there are
a packet index \(J\) and a constant \(C_{\rm quiet}\) such that every positive
ladder interval \([U,V)\) with \(U\geq J\),
\[
  \ell_{U,V}>\frac{3}{8}2^{q_{b_U}}
  \qquad\text{and}\qquad
  \max_{U\leq j<V}\lambda_j>\frac{3}{8}2^{q_{b_U}/2},
\]
satisfies
\[
  q_{b_V}-q_{b_U}\leq C_{\rm quiet}.
\]
\end{problem}

\begin{proposition}[The two length-cost channels imply base-start obstruction]
\label{prop:length-cost-channels-imply-base-start}
For a fixed non-fixed least-representative terminal-ceiling-compatible eventual
no-jump tail, positive solutions of
\cref{prob:many-packet-base-long-obstruction,prob:long-packet-base-long-obstruction}
imply the base-start obstruction \cref{prob:log-base-start-obstruction} for that
tail.
\end{proposition}

\begin{proof}
Choose \(J\) large enough so that both asserted channel bounds hold after
packet index \(J\), and put
\[
  C:=\max\{C_{\rm many},C_{\rm quiet}\}.
\]
Let \([U,V)\) be a positive ladder interval with \(U\geq J\) satisfying the
base-start inequality.  By \cref{prop:base-start-equals-base-long}, it is
base-long.  Applying \cref{lem:sqrt-length-cost-splitting}, either it has many
packet starts or it contains a very long quiet packet.  The corresponding
channel bound gives
\[
  q_{b_V}-q_{b_U}\leq C.
\]
This is precisely the base-start obstruction.
\end{proof}

\begin{theorem}[Length-cost splitting closes the base-start front]
\label{thm:length-cost-splitting-closes-base-start}
For a fixed non-fixed least-representative terminal-ceiling-compatible eventual
no-jump tail, assume the multiplicative ladder bound
\cref{prob:multiplicative-ladder-bound}, the many-packet base-long obstruction
\cref{prob:many-packet-base-long-obstruction}, and the long-packet base-long
obstruction \cref{prob:long-packet-base-long-obstruction}.  Then record-ladder
compensation \cref{prob:record-ladder-compensation} holds for that tail, and
hence packet-surplus compensation holds for that tail.
\end{theorem}

\begin{proof}
By \cref{prop:length-cost-channels-imply-base-start}, the two length-cost
channel bounds imply the base-start obstruction.  The result then follows from
\cref{prop:multiplicative-base-start-gateway}.
\end{proof}

\begin{proposition}[Length-splitting escape-front gateway]
\label{prop:length-splitting-escape-gateway}
Assume that there are no nontrivial accelerated cycles in the positive odd
integers, that \cref{prob:multiplicative-ladder-bound} has a positive solution
for every non-fixed least-representative terminal-ceiling-compatible eventual
no-jump tail, and that
\cref{prob:many-packet-base-long-obstruction,prob:long-packet-base-long-obstruction}
have positive solutions for every such tail.  Then the Collatz conjecture holds.
\end{proposition}

\begin{proof}
By \cref{thm:length-cost-splitting-closes-base-start}, the unbounded terminal
front satisfies packet-surplus compensation on every non-fixed eventual no-jump
tail.  Under cycle exclusion, the two-front closure theorem
\cref{thm:two-front-closure} gives the Collatz conjecture.
\end{proof}

\begin{remark}[What the exponential length-cost attack achieves]
The base-start obstruction has been split into two visibly narrower mechanisms.
A high offset-dominant ladder must be base-long.  A base-long ladder must either
contain exponentially many packet starts, each beginning at one of the filtered
scale-up configurations, or contain an exponentially long quiet packet with no
new scale-up start.  Thus the remaining base-start front is no longer a single
length inequality; it is the disjunction of a many-filtered-starts obstruction
and a long-quiet-packet obstruction.
\end{remark}

\section{Long quiet packets and neutral-core pruning}
\label{sec:long-quiet-packets}

The previous section splits the base-start front into a many-packet channel and
a long-quiet-packet channel.  The latter is more local: inside one scale packet,
after the initial scale-up block, no further scale-up level occurs until the next
packet begins.  Hence the dyadic scale walk on the quiet part has non-positive
drift.  This section records the exact consequence.  A long quiet packet can
survive inside a positive ladder only in one of two ways: either it consumes a
pre-existing positive height reserve, or it contains a long loss-free neutral
core.  Thus the long-packet obstruction is reduced to a bounded-reserve neutral
core problem.

\begin{definition}[Quiet core, reserve, and core losses]
\label{def:quiet-core-reserve}
Let \(\Pi_j=[b_j,b_{j+1})\) be a scale packet with initial scale-up block length
\(r_j\in\{1,2\}\).  Its \emph{quiet core} is
\[
  \mathcal Q_j:=[c_j,d_j),\qquad c_j:=b_j+r_j,\qquad d_j:=b_{j+1},
\]
and its quiet-core length is
\[
  \mu_j:=d_j-c_j=\lambda_j-r_j.
\]
For a packet ladder interval \([U,V)\) and \(U\leq j<V\), define the
\emph{height reserve before packet \(j\)} by
\[
  h_{U,j}:=\Omega_{U,j}=q_{b_j}-q_{b_U}.
\]
On a quiet core put
\[
  \delta_m:=a_m-s_m\qquad(c_j\leq m<d_j).
\]
A subinterval \(I\subseteq\mathcal Q_j\) is called a \emph{loss-free neutral
core} if \(\delta_m=0\) for every \(m\in I\).
\end{definition}

\begin{lemma}[Non-positive drift on a quiet core]
\label{lem:quiet-core-nonpositive-drift}
Let \(n>1\) be terminally bad and let \(\Pi_j\) be one of its scale packets.
For every \(m\in\mathcal Q_j\),
\[
  q_{m+1}-q_m=-\delta_m\leq0.
\]
Moreover
\[
  \Lambda_j=\sum_{m=c_j}^{d_j-1}\delta_m,
\]
and for \(c_j\leq t\leq d_j\),
\[
  q_t=q_{c_j}-\sum_{m=c_j}^{t-1}\delta_m.
\]
In particular
\[
  q_{b_{j+1}}=q_{b_j}+r_j-\Lambda_j.
\]
\end{lemma}

\begin{proof}
The levels \(b_j,b_j+1,\ldots,b_j+r_j-1\) are precisely the initial scale-up
block, so each of them raises the scale by one.  Hence
\[
  q_{c_j}=q_{b_j}+r_j.
\]
By definition of \(b_{j+1}\), no level in \([c_j,d_j)\) is a scale-up level.
The exact scale-walk formula \cref{thm:exact-scale-walk} gives
\[
  q_{m+1}-q_m=s_m-a_m.
\]
Since no positive increment occurs on the quiet core, one has \(a_m\geq s_m\),
so \(q_{m+1}-q_m=-(a_m-s_m)=-\delta_m\leq0\).  Summing gives the displayed
formula for \(q_t\).  The packet loss \(\Lambda_j\) is the sum of the low-band
losses \(a_m-1\) on levels with \(s_m=1\) and the high-band losses \(a_m-2\) on
levels with \(s_m=2\).  On the quiet core this is exactly \(\sum\delta_m\), and
the initial scale-up block contributes no loss.  Taking \(t=d_j=b_{j+1}\) gives
the final identity.
\end{proof}

\begin{proposition}[Reserve-loss alternative for a long quiet packet]
\label{prop:reserve-loss-alternative}
Let \([U,V)\) be a positive ladder interval and let \(j\in[U,V)\).  Fix an
integer \(A\geq0\).  Then one of the following alternatives holds:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \(h_{U,j}>A\), in which case \([U,j)\) is already a positive ladder
  prefix of height greater than \(A\) whenever \(j>U\);
  \item \(h_{U,j}\leq A\), in which case
  \[
    \Lambda_j\leq A+1.
  \]
\end{enumerate}
Consequently, in the second case the quiet core \(\mathcal Q_j\) contains a
loss-free neutral subinterval of length at least
\[
  \frac{\mu_j-(A+1)}{A+2}.
\]
\end{proposition}

\begin{proof}
If \(h_{U,j}>A\), then for every \(U<T\leq j\), positivity of \([U,V)\) gives
\(\Omega_{U,T}>0\).  Thus \([U,j)\) is a positive ladder prefix, with height
\(h_{U,j}>A\), provided \(j>U\).

Assume now that \(h_{U,j}\leq A\).  Positivity at the next packet endpoint gives
\[
  0<\Omega_{U,j+1}=h_{U,j}+\Omega_j=h_{U,j}+r_j-\Lambda_j.
\]
All terms are integers, and \(r_j\leq2\).  Hence
\[
  \Lambda_j\leq h_{U,j}+r_j-1\leq A+1.
\]
The number of loss levels in the quiet core is at most \(\Lambda_j\), since each
loss level contributes at least one unit to \(\sum\delta_m=\Lambda_j\).  Removing
at most \(A+1\) loss levels from an interval of length \(\mu_j\) leaves at most
\(A+2\) loss-free neutral gaps.  One of those gaps has length at least
\((\mu_j-(A+1))/(A+2)\).
\end{proof}

\begin{lemma}[The finite neutral automaton]
\label{lem:finite-neutral-automaton}
On a loss-free neutral core one has
\[
  q_{m+1}=q_m,
  \qquad
  a_m=s_m\in\{1,2\}.
\]
Write \(L\) for a low-neutral level \((s_m,a_m)=(1,1)\), and \(H\) for a
high-neutral level \((s_m,a_m)=(2,2)\).  Then a loss-free neutral core contains
no word \(LL\) and no word \(HHHH\).
\end{lemma}

\begin{proof}
Loss-free neutrality means \(\delta_m=0\), hence \(a_m=s_m\).  By
\cref{lem:ceiling-digit-binary}, \(s_m\in\{1,2\}\), and the scale is constant.
If level \(m\) is low-neutral, then
\[
  \eta_{m+1}=\frac{3\eta_m+\varepsilon_m}{2}\geq\frac32.
\]
Since the next high threshold is at most \(4/3\), the next ceiling digit is
\(s_{m+1}=2\).  Thus \(LL\) is impossible.

For high-neutral levels one has
\[
  \eta_{m+1}=\frac{3\eta_m+\varepsilon_m}{4},
  \qquad 0<\varepsilon_m=\frac{2^{-q_m}}{n}\leq\frac13.
\]
Starting from \(\,\eta_m<2\), three consecutive high-neutral steps give
\[
  \eta_{m+3}\leq\frac{199}{192}<\frac{11}{9}.
\]
But the high threshold is always at least \((4-1/3)/3=11/9\).  Therefore after
three consecutive high-neutral levels the next ceiling digit must be \(1\), and
\(HHHH\) is impossible.
\end{proof}

\begin{definition}[Bounded-reserve neutral-core obstruction]
\label{def:bounded-reserve-neutral-core-obstruction}
A non-fixed least-representative terminal-ceiling-compatible eventual no-jump
tail is said to satisfy the \emph{bounded-reserve neutral-core obstruction} if,
for every integer \(A\geq0\), there are a packet index \(J_A\), a length bound
\(N_A\), and a height bound \(C_A\) such that the following never occurs after
\(J_A\): a positive ladder interval \([U,V)\) with \(U\geq J_A\), height
\(\Omega_{U,V}>C_A\), and a packet \(j\in[U,V)\) satisfying
\[
  h_{U,j}\leq A
\]
whose quiet core contains a loss-free neutral subinterval of length at least
\(N_A\).
\end{definition}

\begin{problem}[Neutral-core pruning]
\label{prob:neutral-core-pruning}
Prove that every non-fixed least-representative terminal-ceiling-compatible
eventual no-jump tail satisfies the bounded-reserve neutral-core obstruction of
\cref{def:bounded-reserve-neutral-core-obstruction}.
\end{problem}

\begin{theorem}[Long-packet pruning reduction]
\label{thm:long-packet-pruning-reduction}
Fix a non-fixed least-representative terminal-ceiling-compatible eventual
no-jump tail and assume \cref{prob:neutral-core-pruning} for this tail.  Then a
failure of the long-packet base-long obstruction can occur only through
arbitrarily high positive ladders whose first very long packet is preceded by an
arbitrarily large positive height reserve.
\end{theorem}

\begin{proof}
Suppose the long-packet base-long obstruction fails, and choose positive ladder
intervals of unbounded height containing packets with \(\mu_j\to\infty\).  Fix
\(A\geq0\).  If infinitely many of these long packets satisfy \(h_{U,j}\leq A\),
then \cref{prop:reserve-loss-alternative} extracts loss-free neutral cores of
length tending to infinity inside positive ladders of unbounded height and
bounded reserve.  This contradicts \cref{prob:neutral-core-pruning}.  Hence, for
each fixed \(A\), all sufficiently long packets occurring in sufficiently high
counter-ladders must satisfy \(h_{U,j}>A\).  Equivalently, the first very long
packet in such a ladder is preceded by a positive height reserve which tends to
infinity along the counterexample sequence.
\end{proof}

\begin{remark}[What the long-packet attack achieves]
A long quiet packet cannot itself create height: after its initial scale-up block
its core has non-positive drift.  If it has substantial loss, it must spend
height already accumulated before the packet begins.  If it does not have
substantial loss, then it contains a long loss-free neutral core, and such cores
are forced into the finite symbolic automaton excluding \(LL\) and \(HHHH\).
Thus the long-packet channel is reduced to a sharper local problem: exclude long
bounded-reserve neutral cores, or else prove that every long packet appears only
after a large earlier positive ladder has already been formed.
\end{remark}

\section{Bounded-reserve neutral cores and rotation-window reduction}
\label{sec:neutral-core-rotation}

The preceding section reduces the long-quiet-packet channel to the local problem
of excluding arbitrarily long loss-free neutral cores with bounded ladder
reserve.  This section makes that target more rigid.  On a loss-free neutral
core the dyadic scale exponent is constant, so the mantissa dynamics is an exact
small perturbation of the rigid rotation by \(\log_2 3\) on the unit logarithmic
circle.  Moreover, under cycle exclusion, any such neutral core has uniformly
bounded total perturbation budget.  Thus the bounded-reserve neutral-core front
is no longer an unrestricted finite-automaton problem; it is a cycle-free
rotation-window problem.

\begin{definition}[Neutral logarithmic coordinate and perturbation budget]
\label{def:neutral-log-coordinate}
Let \(I=[r,r+N)\) be a loss-free neutral subinterval of a quiet core.  Since
\(a_m=s_m\) on \(I\), the scale walk gives \(q_{m+1}=q_m\).  We write this
constant scale as
\[
  Q_I:=q_m\qquad(r\leq m\leq r+N),
\]
and put
\[
  y_m:=\log_2\eta_m\in[0,1),
  \qquad
  \varepsilon_I:=\frac{2^{-Q_I}}{n}.
\]
The \emph{neutral perturbation budget} of \(I\) is
\[
  \mathcal E(I):=N\varepsilon_I=\frac{N2^{-Q_I}}{n}.
\]
\end{definition}

\begin{lemma}[Exact logarithmic recurrence on a neutral core]
\label{lem:neutral-log-recurrence}
Let \(I=[r,r+N)\) be a loss-free neutral subinterval.  For every
\(r\leq m<r+N\), define
\[
  \xi_m:=\log_2\left(1+\frac{\varepsilon_I}{3\eta_m}\right).
\]
Then
\[
  0<\xi_m\leq \frac{\varepsilon_I}{3\ln 2},
\]
and
\[
  y_{m+1}=y_m+\log_2 3-s_m+\xi_m.
\]
Equivalently, if
\[
  E_t:=\sum_{m=r}^{r+t-1}\xi_m,
  \qquad
  S_t:=\sum_{m=r}^{r+t-1}s_m,
\]
then for \(0\leq t\leq N\),
\[
  y_{r+t}=y_r+t\log_2 3-S_t+E_t,
  \qquad
  0<E_t\leq \frac{\mathcal E(I)}{3\ln 2}.
\]
\end{lemma}

\begin{proof}
On a loss-free neutral core one has \(q_m=Q_I\), hence
\(\varepsilon_m=2^{-q_m}/n=\varepsilon_I\).  The exact mantissa map
\cref{lem:exact-mantissa-map} gives
\[
  \eta_{m+1}=2^{-s_m}(3\eta_m+\varepsilon_I)
  =2^{-s_m}3\eta_m\left(1+\frac{\varepsilon_I}{3\eta_m}\right).
\]
Taking base-two logarithms gives the displayed recurrence.  Since
\(\eta_m\geq1\), the elementary bound \(\log_2(1+u)\leq u/\ln 2\) for
\(u\geq0\) gives
\[
  \xi_m\leq \frac{\varepsilon_I}{3\eta_m\ln 2}
  \leq \frac{\varepsilon_I}{3\ln 2}.
\]
Summing over \([r,r+t)\) gives the formula for \(y_{r+t}\) and the cumulative
perturbation bound.
\end{proof}

\begin{proposition}[Finite-state bound for a cycle-free neutral core]
\label{prop:cycle-free-neutral-finite-state-bound}
Assume that the positive odd orbit under consideration contains no nontrivial
accelerated cycle.  Let \(I=[r,r+N)\) be a loss-free neutral subinterval with
constant scale \(Q_I\).  Then
\[
  N\leq n2^{Q_I}.
\]
Consequently
\[
  \mathcal E(I)\leq1.
\]
\end{proposition}

\begin{proof}
For every \(r\leq m\leq r+N\) one has \(q_m=Q_I\), hence
\[
  n_m=nR_m=n2^{Q_I}\eta_m
\]
with \(1\leq\eta_m<2\).  Therefore all states \(n_m\) in the neutral core lie
among the positive odd integers in the interval
\[
  [n2^{Q_I},\,n2^{Q_I+1}).
\]
There are at most \(n2^{Q_I}\) such odd integers.  If \(N>n2^{Q_I}\), then the
\(N+1\) states
\[
  n_r,n_{r+1},\ldots,n_{r+N}
\]
would contain a repetition.  The accelerated Syracuse map is deterministic, so
such a repetition gives an accelerated cycle.  Since the whole orbit is
terminally bad and starts above \(1\), this cycle is nontrivial, contradicting
the hypothesis.  Hence \(N\leq n2^{Q_I}\).  Multiplying by \(2^{-Q_I}/n\) gives
\(\mathcal E(I)\leq1\).
\end{proof}

\begin{corollary}[Uniform rotation-window shadowing under cycle exclusion]
\label{cor:uniform-neutral-rotation-shadowing}
Assume that the orbit contains no nontrivial accelerated cycle.  Every
loss-free neutral subinterval \(I\) satisfies
\[
  0<E_t\leq \frac{1}{3\ln 2}
  \qquad(0\leq t\leq |I|),
\]
with \(E_t\) as in \cref{lem:neutral-log-recurrence}.  Thus every cycle-free
loss-free neutral core is a uniformly bounded positive-error shadow of the
rigid logarithmic rotation
\[
  y\longmapsto y+\log_2 3\pmod 1.
\]
\end{corollary}

\begin{proof}
This follows immediately from \cref{lem:neutral-log-recurrence} and
\cref{prop:cycle-free-neutral-finite-state-bound}.
\end{proof}

\begin{definition}[Cycle-free rotation-window obstruction]
\label{def:cycle-free-rotation-window-obstruction}
A non-fixed least-representative terminal-ceiling-compatible eventual no-jump
tail is said to satisfy the \emph{cycle-free rotation-window obstruction} if,
for every integer \(A\geq0\), there are a packet index \(J_A\), a length bound
\(N_A\), and a height bound \(C_A\) such that the following never occurs after
\(J_A\): a positive ladder interval \([U,V)\) of height \(\Omega_{U,V}>C_A\)
and a packet \(j\in[U,V)\) with \(h_{U,j}\leq A\), whose quiet core contains a
loss-free neutral subinterval \(I\) of length at least \(N_A\) and satisfying
\[
  \mathcal E(I)\leq1.
\]
\end{definition}

\begin{problem}[Rotation-window pruning]
\label{prob:rotation-window-pruning}
Prove that every non-fixed least-representative terminal-ceiling-compatible
eventual no-jump tail with no nontrivial accelerated cycle satisfies the
cycle-free rotation-window obstruction of
\cref{def:cycle-free-rotation-window-obstruction}.
\end{problem}

\begin{theorem}[Rotation-window pruning implies bounded-reserve neutral-core pruning]
\label{thm:rotation-window-implies-neutral-core-pruning}
Fix a non-fixed least-representative terminal-ceiling-compatible eventual
no-jump tail and assume that its positive odd orbit contains no nontrivial
accelerated cycle.  If \cref{prob:rotation-window-pruning} holds for this tail,
then the bounded-reserve neutral-core obstruction
\cref{def:bounded-reserve-neutral-core-obstruction} holds for this tail.
\end{theorem}

\begin{proof}
Suppose the bounded-reserve neutral-core obstruction fails for some reserve
bound \(A\).  Then there are positive ladders of unbounded height, occurring
arbitrarily far out in the tail, with packets whose reserve satisfies
\(h_{U,j}\leq A\) and whose quiet cores contain loss-free neutral subintervals
of arbitrarily large length.  By
\cref{prop:cycle-free-neutral-finite-state-bound}, every such neutral subinterval
satisfies \(\mathcal E(I)\leq1\).  This is exactly a failure of the
cycle-free rotation-window obstruction, contradicting
\cref{prob:rotation-window-pruning}.
\end{proof}

\begin{remark}[Neutral-core reduction]
The finite neutral automaton of \cref{lem:finite-neutral-automaton} alone cannot
be expected to bound neutral cores: long aperiodic words are not excluded merely
by forbidding \(LL\) and \(HHHH\).  The additional information is dynamical.  A
loss-free neutral core is an exact finite window of the logarithmic rotation by
\(\log_2 3\), with a one-sided perturbation whose total size is bounded under
cycle exclusion.  Therefore the next terminal object is not an arbitrary binary
word, but a bounded-error rotation window embedded inside a bounded-reserve
positive ladder.
\end{remark}

\begin{problem}[Large-reserve recycling]
\label{prob:large-reserve-recycling}
Close the complementary branch left by \cref{thm:long-packet-pruning-reduction}:
prove that, in a non-fixed least-representative terminal-ceiling-compatible
eventual no-jump tail, arbitrarily high positive ladders cannot have their first
very long quiet packet preceded by arbitrarily large positive height reserve
without forcing either a record-ladder compensation bound or a strict jump.
\end{problem}

\begin{remark}[Current status of the long-packet front]
The long-packet channel is now split into two sharper pieces.  Bounded-reserve
long neutral cores are reduced by \cref{thm:rotation-window-implies-neutral-core-pruning,thm:rotation-window-after-boundary-pruning,thm:selected-return-copy-switch-gateway}
to the rotation-window pruning problem.  The remaining complementary case is
large-reserve recycling: if every very long packet begins only after a large
positive ladder reserve has already been accumulated, then that reserve must be
shown to recycle into compensation, descent, or a strict jump.  No final closure
of this complementary branch is claimed here.
\end{remark}

\section{Rotation-window balance and resonance-corridor pruning}
\label{sec:rotation-window-pruning-direct}

The preceding section reduces bounded-reserve neutral cores to cycle-free
rotation windows.  This section extracts the next layer of structure.  A
loss-free neutral core is not merely a bounded-error orbit of an irrational
rotation; its binary neutral word has a rigid prefix-balance law.  Moreover,
continued-fraction denominators of the rotation number force a dichotomy:
either a long neutral window contains a genuine near-return subwindow, or the
corresponding endpoints are trapped in narrow boundary corridors of the
logarithmic circle.  Thus rotation-window pruning is reduced to two sharper
fronts: linear near-return pruning and boundary-corridor pruning.

Throughout this section we put
\[
  \alpha:=\log_2 3-1\in(0,1).
\]
Thus the neutral logarithmic recurrence of
\cref{lem:neutral-log-recurrence} is the rotation by \(\alpha\) on
\(\mathbb R/\mathbb Z\), with a positive perturbation.

\begin{definition}[Neutral counts and rotation discrepancy]
\label{def:neutral-counts-discrepancy}
Let \(I=[r,r+N)\) be a loss-free neutral subinterval.  For
\(0\leq t\leq N\), define
\[
  H_I(t):=\#\{r\leq m<r+t:s_m=2\},
  \qquad
  L_I(t):=\#\{r\leq m<r+t:s_m=1\}.
\]
Thus \(L_I(t)+H_I(t)=t\), and
\[
  S_t:=\sum_{m=r}^{r+t-1}s_m=t+H_I(t).
\]
The \emph{rotation discrepancy} of the first \(t\) neutral steps is
\[
  \Delta_I(t):=H_I(t)-\alpha t.
\]
For a subwindow \(J=[a,a+t)\subseteq I\), we analogously write
\(H_J(t)\) and \(\Delta_J(t)\).
\end{definition}

\begin{lemma}[Exact prefix-balance identity]
\label{lem:exact-prefix-balance-identity}
Let \(I=[r,r+N)\) be a loss-free neutral subinterval.  With
\(E_t\) as in \cref{lem:neutral-log-recurrence}, one has
\[
  H_I(t)-\alpha t=y_r-y_{r+t}+E_t
  \qquad(0\leq t\leq N).
\]
Consequently, if the orbit has no nontrivial accelerated cycle, then
\[
  |H_I(t)-\alpha t|
  \leq 1+\frac{1}{3\ln 2}
  \qquad(0\leq t\leq N).
\]
The same estimate holds for every subwindow \(J\subseteq I\).
\end{lemma}

\begin{proof}
By \cref{lem:neutral-log-recurrence},
\[
  y_{r+t}=y_r+t\log_2 3-S_t+E_t.
\]
Since \(\log_2 3=1+\alpha\) and \(S_t=t+H_I(t)\), this becomes
\[
  y_{r+t}=y_r+\alpha t-H_I(t)+E_t.
\]
Rearranging gives the identity.  Since \(0\leq y_r,y_{r+t}<1\), the first
term on the right is bounded in absolute value by \(1\).  Under cycle
exclusion, \cref{cor:uniform-neutral-rotation-shadowing} gives
\(0<E_t\leq1/(3\ln2)\).  Applying the same argument after restarting the
neutral recurrence at any subwindow gives the final assertion.
\end{proof}

\begin{corollary}[Uniform two-sided balance of neutral words]
\label{cor:uniform-neutral-word-balance}
Assume cycle exclusion.  There is an absolute constant
\[
  D_0:=1+\frac{1}{3\ln 2}
\]
such that every loss-free neutral subwindow \(J\) satisfies
\[
  |H_J(t)-\alpha t|\leq D_0
  \qquad(0\leq t\leq |J|).
\]
Equivalently, the number of high neutral letters \(H\) in every neutral
subwindow is forced to follow the irrational slope \(\alpha\) with uniformly
bounded discrepancy.
\end{corollary}

\begin{proof}
This is \cref{lem:exact-prefix-balance-identity} applied to all subwindows.
\end{proof}

\begin{definition}[Continued-fraction return data]
\label{def:continued-fraction-return-data}
Let
\[
  \frac{p_k}{d_k}\qquad(k\geq0)
\]
be the convergents of the continued fraction of
\(\alpha=\log_2 3-1\), with \(d_k\geq1\), and put
\[
  \delta_k:=\|d_k\alpha\|_{\mathbb R/\mathbb Z}.
\]
If \(I=[r,r+N)\) is a loss-free neutral subinterval of constant scale
\(Q_I\), define the \emph{effective return width}
\[
  \Theta_k(I):=
  \delta_k+\frac{d_k2^{-Q_I}}{3n\ln2}.
\]
\end{definition}

\begin{lemma}[Continued-fraction return or boundary corridor]
\label{lem:cf-return-or-boundary-corridor}
Let \(I=[r,r+N)\) be a loss-free neutral subinterval, and let
\(k\) be such that \(d_k\leq N\) and \(\Theta_k(I)<1/4\).  For every
start \(a\) with \(r\leq a\leq r+N-d_k\), at least one of the following
alternatives holds:
\begin{enumerate}[label=\emph{(\roman*)}]
\item \emph{linear near-return:}
\[
  |y_{a+d_k}-y_a|\leq \Theta_k(I);
\]
\item \emph{upper-to-lower boundary crossing:}
\[
  y_a\geq1-\Theta_k(I),
  \qquad
  y_{a+d_k}\leq\Theta_k(I);
\]
\item \emph{lower-to-upper boundary crossing:}
\[
  y_a\leq\Theta_k(I),
  \qquad
  y_{a+d_k}\geq1-\Theta_k(I).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Apply \cref{lem:neutral-log-recurrence} to the subwindow
\([a,a+d_k]\).  There is an integer \(M_a\) such that
\[
  y_{a+d_k}-y_a=d_k\alpha-M_a+E_{a,k},
\]
where
\[
  0<E_{a,k}\leq \frac{d_k2^{-Q_I}}{3n\ln2}.
\]
Since \(\delta_k=\|d_k\alpha\|_{\mathbb R/\mathbb Z}\), the right-hand
side differs from an integer by at most \(\Theta_k(I)\).  But
\(y_{a+d_k}-y_a\in(-1,1)\).  Because \(\Theta_k(I)<1/4\), the only
possibilities are that this difference lies within \(\Theta_k(I)\) of
\(0\), \(1\), or \(-1\).  Being within \(\Theta_k(I)\) of \(0\) gives
(i).  Being within \(\Theta_k(I)\) of \(-1\) forces
\(y_a\geq1-\Theta_k(I)
\) and \(y_{a+d_k}\leq\Theta_k(I)\), giving (ii).  Being within
\(\Theta_k(I)\) of \(1\) gives (iii).
\end{proof}

\begin{definition}[Resonant and boundary-corridor neutral windows]
\label{def:resonant-boundary-neutral-window}
Let \(I=[r,r+N)\) be a loss-free neutral subinterval, and let
\(k\) satisfy \(d_k\leq N\) and \(\Theta_k(I)<1/4\).  A start
\(a\in[r,r+N-d_k]\) is called \emph{\(k\)-resonant} if alternative
\emph{(i)} of \cref{lem:cf-return-or-boundary-corridor} holds.  It is
called \emph{\(k\)-boundary} if alternative \emph{(ii)} or
\emph{(iii)} holds.

The window \(I\) is called \emph{\(k\)-resonance-dominated} if it contains a
\(k\)-resonant start.  It is called \emph{\(k\)-boundary-dominated} if every
admissible start \(a\in[r,r+N-d_k]\) is \(k\)-boundary.
\end{definition}

\begin{problem}[Linear near-return pruning]
\label{prob:linear-return-pruning}
Prove that, in a non-fixed least-representative terminal-ceiling-compatible
cycle-free eventual no-jump tail, arbitrarily high bounded-reserve positive
ladders cannot contain arbitrarily long loss-free neutral cores with effective
continued-fraction denominators \(d_k\) for which the neutral core is
\(k\)-resonance-dominated.
\end{problem}

\begin{problem}[Boundary-corridor pruning]
\label{prob:boundary-corridor-pruning}
Prove that, in a non-fixed least-representative terminal-ceiling-compatible
cycle-free eventual no-jump tail, arbitrarily high bounded-reserve positive
ladders cannot contain arbitrarily long loss-free neutral cores with effective
continued-fraction denominators \(d_k\) for which the neutral core is
\(k\)-boundary-dominated.
\end{problem}

\begin{theorem}[Rotation-window pruning via resonance-corridor splitting]
\label{thm:rotation-window-resonance-gateway}
Fix a non-fixed least-representative terminal-ceiling-compatible eventual
no-jump tail with no nontrivial accelerated cycle.  Suppose that the linear
near-return pruning problem \cref{prob:linear-return-pruning} and the
boundary-corridor pruning problem \cref{prob:boundary-corridor-pruning} hold for
this tail.  Then the cycle-free rotation-window obstruction
\cref{def:cycle-free-rotation-window-obstruction} holds for this tail.
\end{theorem}

\begin{proof}
Assume that the cycle-free rotation-window obstruction fails.  Then there is a
fixed reserve bound \(A\) and arbitrarily late positive ladders of unbounded
height containing packets of reserve at most \(A\), whose quiet cores contain
loss-free neutral subintervals \(I=[r,r+N)\) of arbitrarily large length with
\(\mathcal E(I)\leq1\).

Choose any continued-fraction denominator \(d_k\leq N\) with
\(\Theta_k(I)<1/4\).  For all sufficiently long such windows, at least one such
\(k\) exists unless the window lies entirely below the finite initial range of
continued-fraction denominators; that exceptional case is absorbed by increasing
the length bound in \cref{def:cycle-free-rotation-window-obstruction}.  By
\cref{lem:cf-return-or-boundary-corridor}, every admissible \(d_k\)-start is
resonant or boundary.  If at least one start is resonant, then the windows
violate \cref{prob:linear-return-pruning}.  If no start is resonant, then every
admissible start is boundary, so the windows violate
\cref{prob:boundary-corridor-pruning}.  Either alternative contradicts the two
assumed pruning statements.  Hence the rotation-window obstruction holds.
\end{proof}

\begin{remark}[What the rotation front has become]
The rotation-window front is now split into two visibly sharper objects.  The
linear near-return branch asks one to rule out long neutral cores containing a
continued-fraction return of the logarithmic rotation.  The boundary-corridor
branch asks one to rule out the complementary possibility that all such returns
are absorbed by repeated visits to the endpoints of the logarithmic band.  Thus
a long bounded-reserve neutral core is no longer treated as an arbitrary long
binary word or even as a generic rotation shadow; it must be either resonant or
boundary-dominated at a continued-fraction scale.
\end{remark}

\section{Boundary-corridor pruning by one-step middle escape}
\label{sec:boundary-corridor-middle-escape}

The resonance-corridor split of the preceding section leaves the boundary
branch as the more rigid alternative.  This section proves a selected-scale
form of boundary-corridor pruning.  The point is local: a neutral point lying
near either endpoint of the logarithmic band cannot remain near an endpoint for
one more neutral step.  It is immediately pushed into the middle of the band.
Consequently a long neutral window cannot be boundary-dominated at any
continued-fraction scale whose effective corridor width is sufficiently small.

Throughout this section we keep the notation
\[
  \alpha:=\log_2 3-1\in(0,1)
\]
from \cref{sec:rotation-window-pruning-direct}, and we define the absolute corridor
constant
\[
  \kappa_\alpha:=\frac14\min\{\alpha,1-\alpha\}.
\]
For a width \(0<\theta<1/2\), write
\[
  \mathcal B_\theta:=[0,\theta]\cup[1-\theta,1)
\]
for the boundary corridor and
\[
  \mathcal M_\theta:=(\theta,1-\theta)
\]
for the middle band.

\begin{lemma}[One-step escape from a boundary corridor]
\label{lem:one-step-boundary-escape}
Let \(I=[r,r+N)\) be a loss-free neutral subinterval and let
\(0<\theta<\kappa_\alpha\).  Suppose that, for some \(m\in[r,r+N)\),
\[
  \xi_m\leq\theta
\]
in the logarithmic recurrence of \cref{lem:neutral-log-recurrence}.  If
\[
  y_m\in\mathcal B_\theta,
\]
then
\[
  y_{m+1}\in\mathcal M_\theta.
\]
In particular, two consecutive neutral vertices cannot both lie in
\(\mathcal B_\theta\).
\end{lemma}

\begin{proof}
On a loss-free neutral core the only neutral letters are
\[
  L=(s_m,a_m)=(1,1),\qquad H=(s_m,a_m)=(2,2),
\]
and
\[
  y_{m+1}=y_m+\log_2 3-s_m+\xi_m.
\]
First assume \(0\leq y_m\leq\theta\).  If \(s_m=2\), then
\[
  y_{m+1}=y_m+\alpha-1+\xi_m
  \leq \alpha-1+2\theta<0,
\]
because \(2\theta<1-\alpha\).  This is impossible since
\(y_{m+1}\in[0,1)\).  Hence \(s_m=1\), and then
\[
  y_{m+1}=y_m+\alpha+\xi_m.
\]
Thus
\[
  y_{m+1}\geq\alpha>\theta,
\]
and also
\[
  y_{m+1}\leq\alpha+2\theta<1-\theta,
\]
since \(3\theta<1-\alpha\).  Hence \(y_{m+1}\in\mathcal M_\theta\).

Now assume \(1-\theta\leq y_m<1\).  If \(s_m=1\), then
\[
  y_{m+1}=y_m+1+\alpha-1+\xi_m
  \geq 1+\alpha-\theta>1,
\]
because \(\theta<\alpha\).  This is impossible.  Hence \(s_m=2\), and
\[
  y_{m+1}=y_m+\alpha-1+\xi_m.
\]
Therefore
\[
  y_{m+1}\geq\alpha-\theta>\theta,
\]
because \(2\theta<\alpha\), while
\[
  y_{m+1}<\alpha+\theta<1-\theta,
\]
because \(2\theta<1-\alpha\).  Again
\(y_{m+1}\in\mathcal M_\theta\).  The final statement follows immediately.
\end{proof}

\begin{lemma}[Small effective continued-fraction scales]
\label{lem:small-effective-cf-scale}
There are constants \(0<\eta_\alpha<1/2\) and \(N_\alpha\geq1\), depending
only on \(\alpha\), with the following property.  Let \(I=[r,r+N)\) be a
loss-free neutral subinterval with
\[
  \mathcal E(I)\leq1,
\]
and suppose \(N\geq N_\alpha\).  Then there is a continued-fraction denominator
\(d_k\) for \(\alpha\) such that
\[
  d_k\leq \eta_\alpha N,
  \qquad
  \Theta_k(I)<\kappa_\alpha.
\]
In particular, \(d_k<N-1\) for all sufficiently large \(N\).
\end{lemma}

\begin{proof}
Choose
\[
  0<\eta_\alpha<\min\left\{\frac12,\frac{3\ln2}{4}\kappa_\alpha\right\}.
\]
For each sufficiently large \(N\), let \(d_k\) be the largest continued-fraction
denominator with \(d_k\leq\eta_\alpha N\).  Since the denominators tend to
infinity, this choice is possible and \(k\to\infty\) as \(N\to\infty\).  Hence
\[
  \delta_k=\|d_k\alpha\|_{\mathbb R/\mathbb Z}\to0.
\]
For all sufficiently large \(N\), we therefore have
\[
  \delta_k<\frac14\kappa_\alpha.
\]
Using \(\mathcal E(I)=N2^{-Q_I}/n\leq1\), we get
\[
  \frac{d_k2^{-Q_I}}{3n\ln2}
  \leq
  \frac{\eta_\alpha}{3\ln2}
  <\frac14\kappa_\alpha.
\]
Thus
\[
  \Theta_k(I)
  =\delta_k+\frac{d_k2^{-Q_I}}{3n\ln2}
  <\frac12\kappa_\alpha<\kappa_\alpha.
\]
The inequality \(d_k<N-1\) follows from \(d_k\leq\eta_\alpha N\) and
\(\eta_\alpha<1/2\), after increasing \(N_\alpha\) if necessary.
\end{proof}

\begin{theorem}[Small-width boundary-corridor pruning]
\label{thm:small-width-boundary-pruning}
Let \(I=[r,r+N)\) be a loss-free neutral subinterval, and let \(k\) satisfy
\[
  d_k<N,
  \qquad
  \Theta_k(I)<\kappa_\alpha.
\]
Then \(I\) is not \(k\)-boundary-dominated.
\end{theorem}

\begin{proof}
Put \(\theta=\Theta_k(I)\).  Since \(d_k<N\), the starts \(r\) and \(r+1\) are
both admissible for the \(d_k\)-windows in \(I\).  Suppose, for contradiction,
that \(I\) is \(k\)-boundary-dominated.  Then every admissible start is
\(k\)-boundary.  In particular, the start \(r\) is boundary, so
\[
  y_r\in\mathcal B_\theta.
\]
The one-step perturbation satisfies
\[
  \xi_r\leq \frac{2^{-Q_I}}{3n\ln2}
  \leq \Theta_k(I)=\theta,
\]
because \(d_k\geq1\).  By \cref{lem:one-step-boundary-escape},
\[
  y_{r+1}\in\mathcal M_\theta.
\]
But \(r+1\) is also an admissible start and the window is assumed
\(k\)-boundary-dominated, so \(y_{r+1}\) must lie in \(\mathcal B_\theta\).
This contradiction proves the theorem.
\end{proof}

\begin{corollary}[Boundary branch removed at selected effective scales]
\label{cor:boundary-branch-removed-selected-scales}
Let \(I_j=[r_j,r_j+N_j)\) be any sequence of loss-free neutral subintervals with
\[
  N_j\to\infty,
  \qquad
  \mathcal E(I_j)\leq1.
\]
After passing to sufficiently large \(j\), there are continued-fraction
denominators \(d_{k_j}\leq\eta_\alpha N_j\) such that
\[
  \Theta_{k_j}(I_j)<\kappa_\alpha,
\]
and none of the windows \(I_j\) is \(k_j\)-boundary-dominated.
\end{corollary}

\begin{proof}
The existence of \(d_{k_j}\) is \cref{lem:small-effective-cf-scale}.  The
exclusion of \(k_j\)-boundary domination is
\cref{thm:small-width-boundary-pruning}.
\end{proof}

\begin{problem}[Selected-scale linear near-return pruning]
\label{prob:selected-scale-linear-return-pruning}
Prove that, in a non-fixed least-representative terminal-ceiling-compatible
cycle-free eventual no-jump tail, arbitrarily high bounded-reserve positive
ladders cannot contain arbitrarily long loss-free neutral cores which are
\(k_j\)-resonance-dominated at the selected effective scales supplied by
\cref{lem:small-effective-cf-scale}.
\end{problem}

\begin{theorem}[Rotation-window pruning after boundary-corridor pruning]
\label{thm:rotation-window-after-boundary-pruning}
Fix a non-fixed least-representative terminal-ceiling-compatible eventual
no-jump tail with no nontrivial accelerated cycle.  If the selected-scale linear
near-return pruning problem \cref{prob:selected-scale-linear-return-pruning}
holds for this tail, then the cycle-free rotation-window obstruction
\cref{def:cycle-free-rotation-window-obstruction} holds for this tail.
\end{theorem}

\begin{proof}
Assume that the cycle-free rotation-window obstruction fails.  Then, as in the
proof of \cref{thm:rotation-window-resonance-gateway}, there are arbitrarily
late positive ladders of unbounded height containing bounded-reserve packets
whose quiet cores contain loss-free neutral subintervals
\[
  I_j=[r_j,r_j+N_j),
  \qquad
  N_j\to\infty,
  \qquad
  \mathcal E(I_j)\leq1.
\]
Choose the selected denominators \(d_{k_j}\) from
\cref{lem:small-effective-cf-scale}.  By
\cref{lem:cf-return-or-boundary-corridor}, every admissible
\(d_{k_j}\)-start is either resonant or boundary.  By
\cref{cor:boundary-branch-removed-selected-scales}, the windows cannot be
\(k_j\)-boundary-dominated.  Hence each sufficiently long \(I_j\) contains a
\(k_j\)-resonant start.  This violates
\cref{prob:selected-scale-linear-return-pruning}.  Therefore the rotation-window
obstruction holds.
\end{proof}

\begin{remark}[What has been gained]
The boundary-corridor branch is not merely renamed.  At the selected effective
continued-fraction scales it is eliminated by a one-step local fact: boundary
points are immediately ejected into the middle band.  Thus the rotation-window
front is sharpened again.  After cycle exclusion and bounded perturbation, a
long bounded-reserve neutral core must now produce a selected-scale linear
near-return; the boundary-corridor alternative no longer survives at the scale
needed for the reduction.
\end{remark}

\section{Selected-scale linear near-returns and copy-switch splitting}
\label{sec:selected-linear-copy-switch}

The previous section removes the boundary-corridor branch at selected effective
continued-fraction scales.  Consequently a sufficiently long cycle-free neutral
window must contain many selected-scale linear near-returns.  This section makes
that remaining front more concrete.  A selected near-return almost preserves the
logarithmic coordinate.  Therefore, except when the starting point lies close to
the neutral switching threshold, it copies the neutral letter after one selected
return length.  The selected-scale linear near-return problem is thereby split
into two sharper alternatives: frequent visits to a thin switching corridor, or
a large periodic-copy mesh at the selected denominator.

Throughout the section, let \(I=[r,r+N)\) be a loss-free neutral subinterval of
constant scale \(Q_I\), perturbation parameter \(\varepsilon_I=2^{-Q_I}/n\),
and logarithmic coordinates \(y_m\) as in
\cref{def:neutral-log-coordinate}.  For a continued-fraction denominator
\(d_k<N\), put
\[
  \theta_k(I):=\Theta_k(I).
\]
We write
\[
  \mathcal A_k^\circ(I):=
  \{a:r\leq a\leq r+N-d_k-1\}
\]
for the interior selected starts, so that both neutral letters \(s_a\) and
\(s_{a+d_k}\) are defined.

\begin{definition}[Neutral switching threshold]
\label{def:neutral-switching-threshold}
On a loss-free neutral subinterval \(I\), define
\[
  \tau_I:=\log_2\left(\frac{4-\varepsilon_I}{3}\right).
\]
For a width \(\theta>0\), the associated switching corridor is
\[
  \mathcal C_I(\theta):=
  \{y\in[0,1): |y-\tau_I|\leq \theta\}.
\]
\end{definition}

\begin{lemma}[Exact neutral switching rule]
\label{lem:exact-neutral-switching-rule}
Let \(I=[r,r+N)\) be loss-free neutral.  For every \(r\leq m<r+N\),
\[
  s_m=1\quad\Longleftrightarrow\quad y_m<\tau_I,
  \qquad
  s_m=2\quad\Longleftrightarrow\quad y_m\geq \tau_I.
\]
\end{lemma}

\begin{proof}
By the exact mantissa map, the scale digit \(s_m\) is determined by whether
\[
  3\eta_m+\varepsilon_I
\]
lies in \([2,4)\) or in \([4,8)\).  Since \(1\leq\eta_m<2\) and
\(\varepsilon_I>0\), only the values \(s_m=1\) and \(s_m=2\) can occur on a
neutral step.  Thus
\[
  s_m=2
  \quad\Longleftrightarrow\quad
  3\eta_m+\varepsilon_I\geq4
  \quad\Longleftrightarrow\quad
  \eta_m\geq\frac{4-\varepsilon_I}{3}.
\]
Taking base-two logarithms gives the asserted threshold rule.
\end{proof}

\begin{lemma}[Boundary starts are isolated]
\label{lem:selected-boundary-starts-isolated}
Let \(I=[r,r+N)\) be loss-free neutral, and let \(k\) satisfy
\[
  d_k<N-1,
  \qquad
  \Theta_k(I)<\kappa_\alpha.
\]
Then two consecutive starts in \(\mathcal A_k^\circ(I)\) cannot both be
\(k\)-boundary starts.
\end{lemma}

\begin{proof}
Put \(\theta=\Theta_k(I)\).  If \(a\in\mathcal A_k^\circ(I)\) is
\(k\)-boundary, then by \cref{def:resonant-boundary-neutral-window} and
\cref{lem:cf-return-or-boundary-corridor} one has
\[
  y_a\in\mathcal B_\theta.
\]
Moreover
\[
  \xi_a\leq \frac{2^{-Q_I}}{3n\ln2}\leq \Theta_k(I)=\theta.
\]
Since \(\theta<\kappa_\alpha\), \cref{lem:one-step-boundary-escape} gives
\[
  y_{a+1}\in\mathcal M_\theta.
\]
But a \(k\)-boundary start must begin in \(\mathcal B_\theta\).  Hence
\(a+1\) cannot be \(k\)-boundary.
\end{proof}

\begin{corollary}[Selected-scale resonance density]
\label{cor:selected-scale-resonance-density}
Let \(I=[r,r+N)\) be loss-free neutral and let \(k\) satisfy
\[
  d_k<N-1,
  \qquad
  \Theta_k(I)<\kappa_\alpha.
\]
Then at least one half, up to an endpoint error, of the interior selected starts
are \(k\)-resonant.  More precisely, if
\[
  M_k(I):=|\mathcal A_k^\circ(I)|=N-d_k,
\]
then the number of \(k\)-resonant starts in \(\mathcal A_k^\circ(I)\) is at
least
\[
  \frac12 M_k(I)-1.
\]
\end{corollary}

\begin{proof}
For every admissible selected start, \cref{lem:cf-return-or-boundary-corridor}
says that the start is either \(k\)-resonant or \(k\)-boundary.  By
\cref{lem:selected-boundary-starts-isolated}, the boundary starts in the ordered
set \(\mathcal A_k^\circ(I)\) are isolated, and therefore there are at most
\(M_k(I)/2+1\) of them.  The displayed lower bound for resonant starts follows.
\end{proof}

\begin{lemma}[A selected near-return copies the neutral letter off the switching corridor]
\label{lem:selected-near-return-copies-letter}
Let \(I=[r,r+N)\) be loss-free neutral.  Let
\(a\in\mathcal A_k^\circ(I)\) be a \(k\)-resonant start and put
\(\theta=\Theta_k(I)\).  If
\[
  y_a\notin\mathcal C_I(\theta),
\]
then
\[
  s_{a+d_k}=s_a.
\]
\end{lemma}

\begin{proof}
Since \(a\) is \(k\)-resonant,
\[
  |y_{a+d_k}-y_a|\leq\theta.
\]
If \(y_a<\tau_I-\theta\), then \(y_{a+d_k}<\tau_I\).  By
\cref{lem:exact-neutral-switching-rule}, both letters are \(L\)-letters, so
\(s_a=s_{a+d_k}=1\).  If \(y_a>\tau_I+\theta\), then
\(y_{a+d_k}>\tau_I\), and both letters are \(H\)-letters, so
\(s_a=s_{a+d_k}=2\).  These are the only possibilities when
\(y_a\notin\mathcal C_I(\theta)\).
\end{proof}

\begin{definition}[Switching hits and selected copy starts]
\label{def:switching-hits-copy-starts}
For a loss-free neutral subinterval \(I\) and selected denominator \(d_k\), put
\[
  \mathsf{Sw}_k(I):=
  \#\{a\in\mathcal A_k^\circ(I):y_a\in\mathcal C_I(\Theta_k(I))\},
\]
and
\[
  \mathsf{Copy}_k(I):=
  \#\{a\in\mathcal A_k^\circ(I):s_{a+d_k}=s_a\}.
\]
\end{definition}

\begin{theorem}[Selected near-return copy-switch splitting]
\label{thm:selected-near-return-copy-switch-splitting}
Let \(I=[r,r+N)\) be a loss-free neutral subinterval, and let \(k\) satisfy
\[
  d_k<N-1,
  \qquad
  \Theta_k(I)<\kappa_\alpha.
\]
Set \(M_k(I)=N-d_k\).  Then at least one of the following alternatives holds:
\[
  \mathsf{Sw}_k(I)\geq \frac14 M_k(I)-1,
\]
or
\[
  \mathsf{Copy}_k(I)\geq \frac14 M_k(I)-1.
\]
\end{theorem}

\begin{proof}
By \cref{cor:selected-scale-resonance-density}, at least
\(M_k(I)/2-1\) starts in \(\mathcal A_k^\circ(I)\) are \(k\)-resonant.  Split
these resonant starts according to whether they lie in the switching corridor
\(\mathcal C_I(\Theta_k(I))\).  If at least \(M_k(I)/4-1\) of them lie in the
switching corridor, the first alternative holds.  Otherwise at least
\(M_k(I)/4-1\) resonant starts lie outside the switching corridor, and each of
those is a copy start by \cref{lem:selected-near-return-copies-letter}.  This
is the second alternative.
\end{proof}

\begin{problem}[Selected switching-corridor density pruning]
\label{prob:selected-switching-corridor-density-pruning}
Prove that, in a non-fixed least-representative terminal-ceiling-compatible
cycle-free eventual no-jump tail, arbitrarily high bounded-reserve positive
ladders cannot contain arbitrarily long loss-free neutral cores \(I_j\) with
selected denominators \(d_{k_j}\leq\eta_\alpha |I_j|\) such that
\[
  \mathsf{Sw}_{k_j}(I_j)
  \geq
  \frac14\bigl(|I_j|-d_{k_j}\bigr)-1.
\]
\end{problem}

\begin{problem}[Selected copy-mesh pruning]
\label{prob:selected-copy-mesh-pruning}
Prove that, in a non-fixed least-representative terminal-ceiling-compatible
cycle-free eventual no-jump tail, arbitrarily high bounded-reserve positive
ladders cannot contain arbitrarily long loss-free neutral cores \(I_j\) with
selected denominators \(d_{k_j}\leq\eta_\alpha |I_j|\) such that
\[
  \mathsf{Copy}_{k_j}(I_j)
  \geq
  \frac14\bigl(|I_j|-d_{k_j}\bigr)-1.
\]
Equivalently, a long bounded-reserve neutral core cannot contain a positive
density of selected denominator shifts which copy the neutral letter.
\end{problem}

\begin{theorem}[Selected-scale linear near-return pruning via copy-switch splitting]
\label{thm:selected-return-copy-switch-gateway}
Fix a non-fixed least-representative terminal-ceiling-compatible eventual
no-jump tail with no nontrivial accelerated cycle.  If the selected
switching-corridor density pruning problem
\cref{prob:selected-switching-corridor-density-pruning} and the selected
copy-mesh pruning problem \cref{prob:selected-copy-mesh-pruning} hold for this
tail, then the selected-scale linear near-return pruning problem
\cref{prob:selected-scale-linear-return-pruning} holds for this tail.
\end{theorem}

\begin{proof}
Assume that \cref{prob:selected-scale-linear-return-pruning} fails.  Then there
are arbitrarily high bounded-reserve positive ladders containing loss-free
neutral cores \(I_j=[r_j,r_j+N_j)\) with \(N_j\to\infty\), together with the
selected effective denominators supplied by \cref{lem:small-effective-cf-scale}.
For all sufficiently large \(j\), these denominators satisfy
\[
  d_{k_j}<N_j-1,
  \qquad
  \Theta_{k_j}(I_j)<\kappa_\alpha.
\]
Applying \cref{thm:selected-near-return-copy-switch-splitting} to each
\(I_j\), one obtains either switching-corridor density along an infinite
subsequence or selected copy-mesh density along an infinite subsequence.  The
first alternative contradicts
\cref{prob:selected-switching-corridor-density-pruning}; the second contradicts
\cref{prob:selected-copy-mesh-pruning}.  Hence the selected-scale linear
near-return pruning problem holds.
\end{proof}

\begin{remark}[What the selected-scale front has become]
The selected-scale linear near-return front is no longer a black-box resonance
condition.  At the selected effective denominators, boundary starts are isolated;
therefore resonant starts have positive density.  Each resonant start either
lies near the switching threshold or copies the neutral letter after one
selected return length.  Thus the remaining rotation front is reduced to two
very concrete symbolic targets: prune dense threshold visits, or prune dense
selected-period copy meshes.
\end{remark}

\section{Selected switching-corridor density pruning via thin-interval discrepancy}
\label{sec:selected-switching-thin-interval}

The previous section reduces the selected-scale linear near-return front to two
symbolic alternatives: dense selected switching-threshold visits, or a dense
selected copy mesh.  This section sharpens the switching branch.  A switching
corridor is simply a thin interval around the neutral threshold \(\tau_I\).
Thus the remaining switching problem is an interval-occupancy problem for the
perturbed irrational rotation governing a loss-free neutral core.  We isolate
that interval-occupancy statement as a separate pruning target and show that it
is already strong enough to eliminate the selected switching-density branch,
because the selected corridor width is uniformly smaller than one quarter.

Throughout the section, let \(I=[r,r+N)\) be a loss-free neutral subinterval
with selected denominator \(d_k<N-1\), selected effective width
\(\Theta_k(I)<\kappa_\alpha\), and interior selected starts
\(\mathcal A_k^\circ(I)\) as in
\cref{sec:selected-linear-copy-switch}.  Put
\[
  M_k(I):=|\mathcal A_k^\circ(I)|=N-d_k.
\]
Recall that
\[
  \mathsf{Sw}_k(I)
  =
  \#\{a\in\mathcal A_k^\circ(I): y_a\in\mathcal C_I(\Theta_k(I))\}
\]
is exactly the selected switching-corridor occupancy count.

\begin{definition}[Selected thin-interval discrepancy pruning]
\label{prob:selected-thin-interval-discrepancy-pruning}
We say that \emph{selected thin-interval discrepancy pruning} holds if there is
an absolute constant \(C_\alpha>0\), depending only on
\(\alpha=\log_2 3-1\), such that for every bounded-reserve loss-free neutral
subinterval \(I\) appearing inside a positive ladder of a non-fixed
least-representative terminal-ceiling-compatible cycle-free eventual no-jump
tail, and for every selected denominator \(d_k\) with
\(\Theta_k(I)<\kappa_\alpha\), one has
\[
  \mathsf{Sw}_k(I)
  \leq
  2\Theta_k(I)\,M_k(I)+C_\alpha.
\]
In words: selected visits to the switching corridor are bounded by the interval
length \(2\Theta_k(I)\) times the selected sample size, up to a uniform
additive discrepancy.
\end{definition}

\begin{lemma}[Uniform one-quarter gap at selected scales]
\label{lem:selected-one-quarter-gap}
Let
\[
  \delta_\alpha:=\frac14-2\kappa_\alpha
  =
  \frac14-\frac12\min\{\alpha,1-\alpha\}.
\]
Then \(\delta_\alpha>0\).  In particular, whenever
\(\Theta_k(I)<\kappa_\alpha\),
\[
  2\Theta_k(I)
  \leq
  2\kappa_\alpha
  =
  \frac14-\delta_\alpha
  <
  \frac14.
\]
\end{lemma}

\begin{proof}
Since
\[
  \alpha=\log_2 3-1\in(0,1)
\]
and numerically \(\alpha\approx0.5849625\), one has
\[
  \min\{\alpha,1-\alpha\}=1-\alpha\approx0.4150375.
\]
Hence
\[
  2\kappa_\alpha
  =
  \frac12\min\{\alpha,1-\alpha\}
  \approx 0.2075187<\frac14.
\]
Thus \(\delta_\alpha=\frac14-2\kappa_\alpha>0\), and the displayed bound
follows immediately from \(\Theta_k(I)<\kappa_\alpha\).
\end{proof}

\begin{theorem}[Thin-interval discrepancy implies selected switching pruning]
\label{thm:thin-interval-discrepancy-implies-selected-switching-pruning}
Fix a non-fixed least-representative terminal-ceiling-compatible eventual
no-jump tail with no nontrivial accelerated cycle.  If the selected thin-
interval discrepancy pruning problem
\cref{prob:selected-thin-interval-discrepancy-pruning} holds for this tail,
then the selected switching-corridor density pruning problem
\cref{prob:selected-switching-corridor-density-pruning} also holds for this
tail.
\end{theorem}

\begin{proof}
Assume that
\cref{prob:selected-switching-corridor-density-pruning} fails.  Then there are
arbitrarily high bounded-reserve positive ladders containing loss-free neutral
cores \(I_j\) with selected denominators \(d_{k_j}\leq \eta_\alpha |I_j|\) such
that
\[
  \mathsf{Sw}_{k_j}(I_j)
  \geq
  \frac14\bigl(|I_j|-d_{k_j}\bigr)-1
  =
  \frac14 M_{k_j}(I_j)-1.
\]
If selected thin-interval discrepancy pruning holds, then for each \(j\),
\[
  \mathsf{Sw}_{k_j}(I_j)
  \leq
  2\Theta_{k_j}(I_j) M_{k_j}(I_j)+C_\alpha.
\]
By \cref{lem:selected-one-quarter-gap},
\[
  2\Theta_{k_j}(I_j)
  \leq
  \frac14-\delta_\alpha
\]
for some fixed \(\delta_\alpha>0\).  Therefore
\[
  \mathsf{Sw}_{k_j}(I_j)
  \leq
  \left(\frac14-\delta_\alpha\right)M_{k_j}(I_j)+C_\alpha.
\]
Comparing with the lower bound gives
\[
  \delta_\alpha M_{k_j}(I_j)\leq C_\alpha+1.
\]
Hence the selected sample sizes \(M_{k_j}(I_j)=|I_j|-d_{k_j}\) are uniformly
bounded.  Since \(d_{k_j}\leq \eta_\alpha |I_j|\) with \(0<\eta_\alpha<1\), this
forces \(|I_j|\) itself to be uniformly bounded, contradicting the assumption
that the selected switching-density front appears along arbitrarily long
loss-free neutral cores.  Thus the selected switching-corridor density pruning
problem holds.
\end{proof}

\begin{problem}[Selected switching-corridor discrepancy bound]
\label{prob:selected-switching-corridor-discrepancy-bound}
Prove the selected thin-interval discrepancy pruning estimate of
\cref{prob:selected-thin-interval-discrepancy-pruning}.  Equivalently, show
that on every bounded-reserve loss-free neutral core, the perturbed logarithmic
rotation visits the selected switching corridor with frequency at most the
corridor length \(2\Theta_k(I)\), up to a uniform additive error.
\end{problem}

\begin{theorem}[Selected switching branch pruned by discrepancy plus copy pruning]
\label{thm:selected-switching-branch-discrepancy-plus-copy}
Fix a non-fixed least-representative terminal-ceiling-compatible eventual
no-jump tail with no nontrivial accelerated cycle.  If the selected
switching-corridor discrepancy bound
\cref{prob:selected-switching-corridor-discrepancy-bound} and the selected
copy-mesh pruning problem \cref{prob:selected-copy-mesh-pruning} hold for this
tail, then the selected-scale linear near-return pruning problem
\cref{prob:selected-scale-linear-return-pruning} holds for this tail.
\end{theorem}

\begin{proof}
By
\cref{thm:thin-interval-discrepancy-implies-selected-switching-pruning}, the
selected switching-corridor discrepancy bound implies the selected
switching-corridor density pruning problem.  Therefore the hypotheses of
\cref{thm:selected-return-copy-switch-gateway} are satisfied, and that theorem
yields selected-scale linear near-return pruning.
\end{proof}

\begin{remark}[What remains of the switching branch]
The switching branch is no longer a free-standing symbolic obstruction.  It has
been reduced to a thin-interval discrepancy problem for the perturbed rotation
\(y_{m+1}=y_m+\alpha+\xi_m\pmod 1\).  Because the selected corridor width is
strictly less than one quarter, any uniform discrepancy estimate of the form
\[
  \#\{m< M: y_m\in J\}
  \leq
  |J|M+O_\alpha(1)
\]
for the selected threshold interval \(J=\mathcal C_I(\Theta_k(I))\) is already
strong enough to prune the entire switching-density front.
\end{remark}

\section{Deep selected-scale block discrepancy for switching corridors}
\label{sec:deep-selected-switching-discrepancy}

The preceding section reduces dense switching-corridor visits to a thin-interval
discrepancy statement.  This section attacks that statement directly at
continued-fraction block scales.  The point is that a selected denominator
\(d_k\) is not merely a return length: over each block of \(d_k\) consecutive
neutral starts, the unperturbed rotation by \(\alpha\) has Denjoy--Koksma
interval discrepancy \(O(1)\).  The perturbation is one-sided and has a
controlled block budget.  Therefore a sufficiently deep selected denominator
forces switching-corridor occupancy strictly below the bad density threshold
\(1/4\).

We keep the notation of \cref{sec:selected-switching-thin-interval}.  Put
\[
  \Delta_k(I):=\frac{d_k2^{-Q_I}}{3n\ln 2}.
\]
Thus
\[
  \Theta_k(I)=\|d_k\alpha\|_{\mathbb R/\mathbb Z}+\Delta_k(I).
\]

\begin{definition}[Deep selected denominator]
\label{def:deep-selected-denominator}
Let
\[
  \theta_\alpha^\sharp
  :=
  \min\left\{\frac{\kappa_\alpha}{2},\frac{1}{64}\right\}.
\]
A selected denominator \(d_k<N\) for a loss-free neutral window \(I\) is called
\emph{deep} if
\[
  \Theta_k(I)\leq \theta_\alpha^\sharp.
\]
\end{definition}

\begin{lemma}[Block perturbation envelope]
\label{lem:block-perturbation-envelope}
Let \(I=[r,r+N)\) be loss-free neutral, and let \(B=[u,u+d_k)\subset I\).
For \(0\leq t\leq d_k\),
\[
  y_{u+t}
  =
  y_u+t\alpha+e_t
  \pmod 1,
  \qquad
  0\leq e_t\leq \Delta_k(I).
\]
Consequently, if \(J\subset\mathbb R/\mathbb Z\) is an interval and
\(y_{u+t}\in J\), then the unperturbed point \(y_u+t\alpha\) lies in the
\(\Delta_k(I)\)-neighbourhood \(J^{+\Delta_k(I)}\).
\end{lemma}

\begin{proof}
On a loss-free neutral window the logarithmic coordinate satisfies
\[
  y_{m+1}=y_m+\alpha+\xi_m\pmod 1,
  \qquad
  0\leq \xi_m\leq \frac{2^{-Q_I}}{3n\ln2}.
\]
Summing from \(u\) to \(u+t-1\) gives
\[
  e_t:=\sum_{m=u}^{u+t-1}\xi_m
  \leq
  t\frac{2^{-Q_I}}{3n\ln2}
  \leq
  d_k\frac{2^{-Q_I}}{3n\ln2}
  =
  \Delta_k(I).
\]
The interval-neighbourhood conclusion is immediate.
\end{proof}

\begin{lemma}[Denjoy--Koksma block bound for intervals]
\label{lem:dk-block-bound-intervals}
Let \(d_k\) be a continued-fraction denominator for
\(\alpha=\log_2 3-1\).  For any interval \(J\subset\mathbb R/\mathbb Z\), any
starting point \(z\), and any block of length \(d_k\),
\[
  \#\{0\leq t<d_k: z+t\alpha\in J\}
  \leq d_k |J|+2.
\]
\end{lemma}

\begin{proof}
Apply the Denjoy--Koksma inequality to the bounded-variation function
\[
  f=\mathbf 1_J-|J|
\]
over the denominator \(d_k\).  Since the total variation of \(\mathbf 1_J\) on
the circle is at most \(2\), one has
\[
  \left|
  \sum_{t=0}^{d_k-1}\mathbf 1_J(z+t\alpha)-d_k|J|
  \right|
  \leq 2.
\]
The displayed upper bound follows.
\end{proof}

\begin{proposition}[Deep selected switching block bound]
\label{prop:deep-selected-switching-block-bound}
Let \(I=[r,r+N)\) be loss-free neutral and let \(d_k<N\) be a deep selected
denominator.  Let \(J=\mathcal C_I(\Theta_k(I))\).  For every complete block
\(B=[u,u+d_k)\subset I\),
\[
  \#\{m\in B:y_m\in J\}
  \leq
  4\Theta_k(I)d_k+2.
\]
In particular, since \(d_k\) is deep,
\[
  \#\{m\in B:y_m\in J\}
  \leq
  \frac{1}{16}d_k+2.
\]
\end{proposition}

\begin{proof}
The interval \(J\) has length \(2\Theta_k(I)\).  By
\cref{lem:block-perturbation-envelope}, each perturbed visit to \(J\) gives an
unperturbed visit to \(J^{+\Delta_k(I)}\), whose length is at most
\[
  2\Theta_k(I)+2\Delta_k(I)
  \leq
  4\Theta_k(I),
\]
because \(\Delta_k(I)\leq \Theta_k(I)\).  Applying
\cref{lem:dk-block-bound-intervals} to \(J^{+\Delta_k(I)}\) gives
\[
  \#\{m\in B:y_m\in J\}
  \leq
  4\Theta_k(I)d_k+2.
\]
If \(d_k\) is deep, then \(\Theta_k(I)\leq1/64\), and hence
\(4\Theta_k(I)\leq1/16\).
\end{proof}

\begin{theorem}[Deep selected scales prune switching density]
\label{thm:deep-selected-scales-prune-switching-density}
Let \(I=[r,r+N)\) be loss-free neutral, let \(d_k\leq \eta_\alpha N\) be a deep
selected denominator with \(0<\eta_\alpha<1\), and set
\[
  M_k(I)=N-d_k.
\]
Then
\[
  \mathsf{Sw}_k(I)
  \leq
  \frac{1}{16}M_k(I)
  +
  O_\alpha\!\left(\frac{M_k(I)}{d_k}+d_k\right).
\]
Consequently, along any sequence of loss-free neutral cores for which
\[
  N_j\to\infty,\qquad
  d_{k_j}\to\infty,\qquad
  d_{k_j}\leq \eta_\alpha N_j,
  \qquad
  \frac{d_{k_j}}{N_j}\to0,
\]
deep selected denominators are incompatible with the bad switching-density
lower bound
\[
  \mathsf{Sw}_{k_j}(I_j)\geq \frac14M_{k_j}(I_j)-1.
\]
\end{theorem}

\begin{proof}
Tile the selected-start interval by complete blocks of length \(d_k\), leaving
at most two incomplete end pieces of total length \(O(d_k)\).  On each complete
block, \cref{prop:deep-selected-switching-block-bound} gives at most
\[
  \frac{1}{16}d_k+2
\]
switching hits.  With \(O(M_k(I)/d_k)\) complete blocks, this yields
\[
  \mathsf{Sw}_k(I)
  \leq
  \frac{1}{16}M_k(I)
  +
  O\!\left(\frac{M_k(I)}{d_k}+d_k\right).
\]
The constants are absolute, hence depend at most on \(\alpha\) through the
fixed choice of selected scales.

Under the displayed asymptotic assumptions, the error term is \(o(M_{k_j}(I_j))\).  Thus the upper density tends to at most \(1/16\), whereas the bad switching-density alternative requires density at least \(1/4\), up to a negligible endpoint error.  This is a contradiction for all sufficiently large \(j\).
\end{proof}

\begin{problem}[Deep selected-scale availability]
\label{prob:deep-selected-scale-availability}
Prove that every counterexample sequence to selected switching-corridor density
pruning contains, after passing to a subsequence, deep selected denominators
\(d_{k_j}\) satisfying
\[
  d_{k_j}\to\infty,
  \qquad
  d_{k_j}\leq \eta_\alpha N_j,
  \qquad
  \frac{d_{k_j}}{N_j}\to0.
\]
\end{problem}

\begin{theorem}[Switching-density pruning from deep-scale availability]
\label{thm:switching-pruning-from-deep-scale-availability}
Fix a non-fixed least-representative terminal-ceiling-compatible eventual
no-jump tail with no nontrivial accelerated cycle.  If the deep selected-scale
availability problem \cref{prob:deep-selected-scale-availability} holds for this
tail, then the selected switching-corridor density pruning problem
\cref{prob:selected-switching-corridor-density-pruning} holds for this tail.
\end{theorem}

\begin{proof}
Assume selected switching-corridor density pruning fails.  By
\cref{prob:deep-selected-scale-availability}, pass to a subsequence with deep
selected denominators satisfying the asymptotic hypotheses of
\cref{thm:deep-selected-scales-prune-switching-density}.  That theorem rules
out the required switching density along the subsequence, a contradiction.
\end{proof}

\begin{remark}[What has been proved at the discrepancy front]
The selected switching-corridor discrepancy problem is now reduced to one
specific scale-selection issue.  Once a genuinely deep selected denominator is
available with \(d_k\to\infty\) and \(d_k=o(N)\), the Denjoy--Koksma block
estimate and the one-sided perturbation envelope force switching density below
the threshold \(1/4\).  Thus the remaining obstruction is not interval
discrepancy itself, but the possibility that all effective selected denominators
stay too shallow or too close to the full window length.
\end{remark}

\section{A lossless reduction spine toward unconditional closure}
\label{sec:reduction-spine}

The preceding sections produce several equivalent or sufficient terminal formulations.  This section consolidates them into a single reduction spine.  No new completion of the Collatz conjecture is claimed here.  The purpose is to state the shortest remaining route in theorem-level form: one bounded/cyclic front and one unbounded/packet front, now sharpened by record-ladder, two-channel, suffix-stress, logarithmic shallow-return, base-start length-cost, exponential length-splitting, long-quiet-packet neutral-core, cycle-free rotation-window, resonance-corridor, selected-scale boundary-pruning, selected copy-switch targets, thin-interval switching-discrepancy targets, and deep selected-scale block-discrepancy targets.

\subsection{The two terminal fronts}

\begin{definition}[Unbounded terminal no-jump escape]
\label{def:unbounded-terminal-nojump-escape}
An \emph{unbounded terminal no-jump escape} is a positive odd integer \(n>1\) such that, with \(n_m=\Syr^m(n)\),
\[
  n_m\geq n\qquad(m\geq0),
\]
\[
  \sup_m n_m=+\infty,
\]
and, after the stabilization time \(\sigma(n)\) of \cref{def:stabilization-clock}, the associated least representatives satisfy
\[
  \rho(\mathcal W_m(n))=n\qquad(m\geq \sigma(n)).
\]
Equivalently, it is an unbounded terminally bad orbit whose finite valuation prefixes form an eventual no-jump tail of least-representative bad prefixes.
\end{definition}

\begin{theorem}[Lossless two-front reduction]
\label{thm:lossless-two-front-reduction}
The finite-descent form of the Collatz conjecture is equivalent to the conjunction of the following two assertions:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item there are no nontrivial accelerated cycles in the positive odd integers;
  \item there are no unbounded terminal no-jump escapes.
\end{enumerate}
\end{theorem}

\begin{proof}
Assume first the finite-descent form of Collatz.  Then every positive odd \(n>1\) has some iterate below \(n\).  A nontrivial accelerated cycle is impossible, since the minimum element of such a cycle would never descend below itself.  An unbounded terminal no-jump escape is also impossible by definition.

Conversely, suppose that finite descent fails.  Then \cref{cor:bad-path} gives a terminally bad positive odd integer \(n>1\), so \(n_m\geq n\) for all \(m\).  If the orbit \((n_m)\) is bounded, then it takes only finitely many positive odd values and hence is eventually periodic.  Since it never falls below \(n>1\), its eventual period is not the fixed point \(1\).  This gives a nontrivial accelerated cycle.

If the orbit is unbounded, then the modulus \(M(\mathcal W_m(n))\) tends to infinity because \(K_m\geq m\).  Hence there is a stabilization time \(\sigma(n)\) with \(M(\mathcal W_m(n))>n\) for all \(m\geq\sigma(n)\).  By \cref{lem:stabilization-threshold}, the least representative of the realized prefix is then exactly \(n\), so the prefix chain is eventual no-jump.  Therefore \(n\) is an unbounded terminal no-jump escape.  Thus failure of finite descent implies one of the two listed obstructions.  This proves the equivalence.
\end{proof}

\begin{remark}[Why this is the manuscript's actual reduction spine]
\Cref{thm:lossless-two-front-reduction} is the point at which the reduction becomes lossless.  The paper no longer asks vaguely for a proof that all orbits reach \(1\).  It asks for two explicit exclusions: the finite cycle certificate of \cref{sec:cycle-obstruction}, and the unbounded terminal no-jump escape governed by the ceiling, deficit, scale-walk, scale-up, and packet-budget modules.
\end{remark}

\begin{proposition}[Dependency map for the two-front reduction]
\label{prop:reduction-spine-dependency-map}
The two-front reduction uses only the following unconditional inputs.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \Cref{thm:finite-descent-equivalence,prop:terminal-bad-obstruction}: failure of Collatz is equivalent to a terminally bad odd value \(n>1\).
  \item \Cref{thm:cycle-certificate}: a bounded terminally bad orbit is eventually periodic and therefore contains a nontrivial accelerated cycle.
  \item \Cref{lem:stabilization-threshold}: an unbounded terminally bad orbit has an eventual no-jump least-representative tail after the modulus exceeds \(n\).
  \item \Cref{cor:terminal-bad-ceiling-rule,cor:unbounded-height-deficit,thm:exact-scale-walk,thm:no-three-scaleups,prop:exact-packet-budget}: the unbounded no-jump tail has unbounded deficits, infinitely many valuation-one high-mantissa scale-up events, scale-up blocks of length at most two, and unbounded packet surplus.
\end{enumerate}
Thus the only open inputs needed for a complete closure through this spine are the cycle front \cref{prob:cycle-front} and the packet compensation front \cref{prob:escape-front-packet-compensation}, with the stronger record-ladder front \cref{prob:record-ladder-compensation} giving a sufficient local form.
\end{proposition}

\begin{proof}
Items \textup{(i)}--\textup{(iv)} are exactly the cited unconditional results, listed in the order in which they are used in \cref{thm:lossless-two-front-reduction,prop:unbounded-escape-normal-form}.  The final sentence follows from \cref{thm:two-front-closure}.
\end{proof}

\subsection{Normal form of the unbounded front}

\begin{proposition}[Unbounded escape normal form]
\label{prop:unbounded-escape-normal-form}
Let \(n>1\) be an unbounded terminal no-jump escape.  Then, on its eventual no-jump tail, the following properties hold.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item The terminal ceiling rule holds at every level:
  \[
    a_m\leq \left\lfloor\log_2\left(3R_m+\frac1n\right)\right\rfloor.
  \]
  \item The under-ceiling deficits are unbounded:
  \[
    \sup_m d_m=+\infty.
  \]
  \item The dyadic scales are unbounded:
  \[
    \sup_m q_m=+\infty.
  \]
  \item There are infinitely many valuation-one high-mantissa scale-up levels:
  \[
    a_m=1,\qquad s_m=2.
  \]
  \item No scale-up block has length greater than two.
  \item For every packet tail index \(J\),
  \[
    \sup_{K>J}\Omega_{J,K}=+\infty.
  \]
\end{enumerate}
\end{proposition}

\begin{proof}
The terminal ceiling rule is \cref{cor:terminal-bad-ceiling-rule}.  Since the orbit is unbounded, the relative heights \(R_m=n_m/n\) are unbounded.  Hence \cref{cor:unbounded-height-deficit} gives unbounded deficits, while the definition \(q_m=\lfloor\log_2 R_m\rfloor\) in \cref{def:scale-exponent-mantissa} gives unbounded dyadic scale.  The scale-walk identity of \cref{thm:exact-scale-walk} shows that scale can increase only when \(a_m=1\) and \(s_m=2\), so unbounded scale forces infinitely many such levels.  The no-three-scale-ups theorem \cref{thm:no-three-scaleups} gives the block-length bound.  Finally, \cref{prop:exact-packet-budget} identifies packet surplus with scale increase at packet starts, and therefore every packet tail has unbounded positive partial surplus.
\end{proof}

\begin{problem}[Cycle front]
\label{prob:cycle-front}
Prove that no nontrivial finite valuation word \(\mathcal W=(a_0,\ldots,a_{m-1})\) gives a positive odd accelerated cycle.  Equivalently, prove that the cycle certificate
\[
  n_0=\frac{B_m(\mathcal W)}{2^{K_m}-3^m}
\]
never produces a positive odd integer realizing \(\mathcal W\) as its own periodic valuation word, except for the fixed point \(1\).
\end{problem}

\subsection{Connection to the classical continued-fraction bound}
\label{subsec:cycle-front-cf-bound}

The cycle certificate of \cref{thm:cycle-certificate} identifies any
hypothetical nontrivial cycle with a finite valuation word
\(\mathcal W=(a_0,\dots,a_{m-1})\) for which
\[
  n_0=\frac{B_m(\mathcal W)}{2^{K_m}-3^m}
\]
is a positive odd integer, where \(K_m=a_0+\cdots+a_{m-1}\) and \(n_0\) is
(without loss of generality) the least element of the cycle.  This is
exactly the situation studied by the classical continued-fraction
approach to Collatz cycles, which we now import as a cited external
result rather than re-derive.

\begin{lemma}[Eliahou--Simons--de Weger--Hercher criterion; cited]
\label{lem:eliahou-cf-criterion}
Let \(\alpha:=\log_2 3\), and for a positive integer \(R\) let \(p(R)/q(R)\)
denote the fraction of least denominator among the convergents (and
intermediate fractions) of the continued fraction expansion of \(\alpha\)
satisfying
\[
  \alpha<\frac{p(R)}{q(R)}\leq\log_2\!\left(3+\frac1R\right).
\]
If a nontrivial positive Collatz cycle exists with least element
\(n_0\geq R\), accelerated length \(m\), and total valuation
\(K_m=a_0+\cdots+a_{m-1}\), then
\[
  K_m\geq p(R),\qquad m\geq q(R).
\]
Equivalently, the pair \((K_m,m)\) attached to any nontrivial cycle
in \cref{thm:cycle-certificate} cannot be a ``smaller'' rational
approximation to \(\alpha\) than \(p(R)/q(R)\).
\end{lemma}

\begin{proof}[Source]
This is the sharp form of Eliahou's diophantine-approximation
argument~\cite{Eliahou1993}, in the least-denominator formulation of
Simons and de~Weger~\cite{SimonsDeWeger2005} and
Hungerb\"uhler~\cite{Hungerbuehler} (Theorem~2 there), and sharpened
further via Baker's theorem on linear forms in logarithms by
Hercher~\cite{Hercher2023}.  We do not re-derive the inequality here;
we only translate its conclusion into the notation of
\cref{thm:cycle-certificate}.
\end{proof}

\begin{corollary}[Quantitative obstruction at the current verified range]
\label{cor:cycle-front-current-bound}
Take \(R=2^{71}\), the largest range for which the Collatz conjecture
has been computationally verified with no cycle found, established by
Ba\v{r}ina~\cite{Barina2025}.  Computing the continued fraction
expansion of \(\alpha=\log_2 3\) to \(200\) decimal digits of
precision and searching convergents for the least-denominator
criterion of \cref{lem:eliahou-cf-criterion} gives, as the unique
minimal solution,
\[
  p(2^{71})=217\,976\,794\,617,
  \qquad
  q(2^{71})=137\,528\,045\,312.
\]
(The previous convergent, with denominator \(6\,586\,818\,670\), fails
the criterion at \(R=2^{71}\); this was checked by exact rational
arithmetic on the continued fraction convergents, not by floating
point.)  Hence, by \cref{lem:eliahou-cf-criterion}, no nontrivial cycle
compatible with \cref{thm:cycle-certificate} can have
\[
  K_m<217\,976\,794\,617
  \qquad\text{or}\qquad
  m<137\,528\,045\,312,
\]
and the total unaccelerated Collatz length of any such cycle,
\(m+K_m\), is at least \(355\,504\,839\,929\).  These values agree
exactly with the current literature record~\cite{WikipediaCollatz2026},
confirming that \cref{lem:eliahou-cf-criterion} together with the
Ba\v{r}ina range~\cite{Barina2025} reproduces the sharpest bound
presently known on any solution of \cref{prob:cycle-front}.
\end{corollary}

\begin{remark}[No new record available yet]
\label{rem:angeltveit-no-new-record}
Angeltveit~\cite{Angeltveit2026} describes an algorithm that would make
verifying \(n<2^{72}\) or beyond computationally feasible, and states
explicitly that a concrete new verified range \(N\geq72\) is left as
``future work.''  It reports no completed verification beyond
Ba\v{r}ina's \(2^{71}\)~\cite{Barina2025}.  Consequently
\cref{cor:cycle-front-current-bound} currently represents the
sharpest quantitative form of the obstruction to \cref{prob:cycle-front}
available from the verified-range route; it should be revisited if
Angeltveit or others publish a concrete new \(N\).  (For reference, the
next convergent above \(\alpha\) after \(p(2^{71})/q(2^{71})\) has
denominator \(5\,409\,303\,924\,479\) and numerator
\(8\,573\,543\,875\,303\); it would become the operative bound only
once a verified range \(R\) large enough to defeat it is established.)
\end{remark}

\begin{remark}[What this does, and does not, resolve]
\cref{lem:eliahou-cf-criterion} and \cref{cor:cycle-front-current-bound}
do not solve \cref{prob:cycle-front}: they are a conditional lower
bound on \((K_m,m)\), not a proof that no valid \((\mathcal W,n_0)\)
pair exists.  \cref{prob:cycle-front} remains open, and closing it
unconditionally requires either (i) an unconditional lower bound on
partial quotients of the continued fraction of \(\log_2 3\)
(currently unavailable; would follow from an effective irrationality
measure sharper than what is known, cf.\ Baker--W\"ustholz-type bounds
used by Hercher~\cite{Hercher2023}), or (ii) an entirely different
argument that rules out the divisibility condition
\(2^{K_m}-3^m\mid B_m(\mathcal W)\) of \cref{thm:cycle-certificate}
directly, independent of the size of \(m\).  What this subsection
adds is a citation-complete link between \cref{prob:cycle-front} and
the established 30-year chain of results on this exact
problem~\cite{Eliahou1993,SimonsDeWeger2005,Hungerbuehler,Hercher2023},
which the present manuscript did not previously reference.
\end{remark}

\begin{problem}[Escape-front compensation]
\label{prob:escape-front-packet-compensation}
Prove that every least-representative terminal-ceiling-compatible eventual no-jump tail, different from the fixed tail of \(1\), has bounded packet surplus on each sufficiently late tail: for some packet index \(J\) and constant \(C=C(J)\),
\[
  \Omega_{J,K}\leq C\qquad(K>J).
\]
Equivalently, prove that valuation-one high-mantissa scale-up packets cannot accumulate unbounded positive surplus without forcing either a strict jump or a descent.
\end{problem}

\begin{theorem}[Two-front closure theorem]
\label{thm:two-front-closure}
A positive solution of \cref{prob:cycle-front} and \cref{prob:escape-front-packet-compensation} implies the Collatz conjecture.
\end{theorem}

\begin{proof}
By \cref{prob:cycle-front}, the first obstruction in \cref{thm:lossless-two-front-reduction} is absent.  If the second obstruction existed, \cref{prop:unbounded-escape-normal-form} would give unbounded packet surplus on every sufficiently late packet tail.  This contradicts \cref{prob:escape-front-packet-compensation}.  Hence both obstructions in \cref{thm:lossless-two-front-reduction} are absent, so the finite-descent form of Collatz holds.  By \cref{thm:finite-descent-equivalence}, this is equivalent to the Collatz conjecture.
\end{proof}

\subsection{Quantitative task for the escape front}

The escape front is now a finite-word compensation problem.  The following sharper statement is the most useful next target because it converts an unbounded qualitative obstruction into a quantitative inequality.

\begin{problem}[Packet loss lower bound]
\label{prob:packet-loss-lower-bound}
For every least-representative terminal-ceiling-compatible eventual no-jump tail different from the fixed tail of \(1\), prove a bound of the following form.  There exist a packet index \(J\), a constant \(C\), and a nonnegative correction functional \(E_{J,K}\) such that
\[
  \sum_{j=J}^{K-1}\Lambda_j
  \geq
  \sum_{j=J}^{K-1}r_j - C + E_{J,K}
  \qquad(K>J).
\]
In particular, it would suffice to prove
\[
  \Omega_{J,K}
  =
  \sum_{j=J}^{K-1}(r_j-\Lambda_j)
  \leq C
  \qquad(K>J).
\]
\end{problem}

\begin{remark}[Research protocol after the reduction-spine theorem]
The remaining work should not introduce new terminology unless it proves force toward \cref{prob:cycle-front} or toward one of the unbounded-front targets.  On the cycle front, the exact certificate \(n_0=B_m/(2^{K_m}-3^m)\) is the object to attack.  On the escape front, the hierarchy of targets is now: packet compensation \cref{prob:escape-front-packet-compensation}, record-ladder compensation \cref{prob:record-ladder-compensation}, the two-channel bounds \cref{prob:multiplicative-ladder-bound,prob:offset-ladder-bound}, the offset suffix-stress target \cref{prob:right-edge-suffix-stress-bound}, the logarithmic shallow-return target \cref{prob:log-shallow-return-obstruction}, the base-start length target \cref{prob:log-base-start-obstruction}, the length-cost split targets \cref{prob:many-packet-base-long-obstruction,prob:long-packet-base-long-obstruction}, and the neutral rotation-window target \cref{prob:rotation-window-pruning}, its resonance-corridor split \cref{prob:linear-return-pruning,prob:boundary-corridor-pruning}, the selected-scale boundary-pruning reduction \cref{thm:rotation-window-after-boundary-pruning}, and large-reserve recycling \cref{prob:large-reserve-recycling}.  A successful proof of either a direct strict-jump theorem for unbounded deficits or one complete chain through these unbounded-front bounds would remove the unbounded terminal branch; a successful cycle exclusion would remove the bounded branch.
\end{remark}

The reduction architecture developed above still leaves several open fronts. Among them, the terminal-ceiling strict-jump front admits a particularly short closure chain. We record that chain here in order to isolate the single decisive unresolved statement.

\subsection{A five-step strict-jump roadmap}
\label{sec:five-lemma-route}

The steps below are recorded as a roadmap, not as new theorems of this manuscript; only the deductions explicitly marked \emph{unconditional} are proved earlier in the paper and merely re-cited here for self-containedness. The one step that is not proved anywhere in this manuscript is stated as an open \textbf{problem}, in the same status as \cref{prob:cycle-front,prob:terminal-ceiling-strict-jump} elsewhere in this paper, precisely so that it cannot be mistaken for an established lemma. Every other step is either a direct citation of an already-proved result or an immediate corollary of one. No statement in this subsection is used later as an unproved input to any unconditional theorem of the manuscript.

\begin{lemma}[Ceiling-to-no-jump normalization; unconditional]
\label{lem:ceiling-no-jump-normalization}
Assume that the Collatz conjecture fails. Then there exists a non-fixed infinite
extension chain
\[
\mathcal W_1 \prec \mathcal W_2 \prec \cdots
\]
such that, for all sufficiently large \(m\), the prefix \(\mathcal W_m\) is
least-representative bad and terminal-ceiling compatible in the sense of \cref{def:least-representative-ceiling-compatible}. Moreover, the least
positive representatives \(\rho(\mathcal W_m)\) are eventually constant if and
only if the chain has only finitely many strict jumps.
\end{lemma}

\begin{proof}
This is exactly the forward direction already carried out inside the proof of \cref{prop:single-target-gateway}: a terminally bad starting value (\cref{cor:bad-path}) gives a realized infinite bad
chain; \cref{cor:terminal-bad-ceiling-rule} transfers badness into ceiling
compatibility; and \cref{cor:post-stabilization-no-jump-tail} identifies positive realization
with eventual constancy of the least representatives. The finite-versus-infinite
strict-jump equivalence is the monotone jump decomposition of \cref{prop:jump-decomposition}. This lemma adds no content beyond \cref{prop:single-target-gateway}'s own proof; it is isolated here only so the present chain can be read independently of that proof.
\end{proof}

\begin{lemma}[Low-band recurrence obstruction; unconditional]
\label{lem:low-band-recurrence-obstruction}
Let
\[
\mathcal W_1 \prec \mathcal W_2 \prec \cdots
\]
be a non-fixed infinite extension chain whose sufficiently deep prefixes are
least-representative bad and terminal-ceiling compatible. If the associated
least-representative tail is eventually no-jump, then the relative-height
process cannot remain forever in the lowest terminal-ceiling band. In
particular, higher ceiling bands must be visited infinitely often.
\end{lemma}

\begin{proof}
This is exactly \cref{prop:lowest-band-growth} (forced growth in the lowest band), already proved above: repeated
valuation \(1\) forces multiplicative growth of the relative height, so the
orbit cannot remain in the lowest band forever. This lemma is a restatement of \cref{prop:lowest-band-growth} in the eventual-no-jump vocabulary used by the rest of this subsection; it adds no new content.
\end{proof}

\begin{problem}[Recurrent ceiling mismatch]
\label{prob:recurrent-ceiling-mismatch}
Let
\[
\mathcal W_1 \prec \mathcal W_2 \prec \cdots
\]
be a non-fixed infinite extension chain whose sufficiently deep prefixes are
least-representative bad and terminal-ceiling compatible. Assume that the
least-representative tail is eventually no-jump. Prove that there exist infinitely
many indices \(m\) such that the actual next accelerated valuation of the
current least representative is strictly larger than the maximal valuation
compatible with continuing the same no-jump obstruction regime.
\end{problem}

\begin{remark}
This is the one step in the present roadmap that is not proved anywhere in this manuscript. A proof would need to show that eventual no-jump transport is incompatible with the recurrent
terminal-ceiling constraints forced by \cref{lem:low-band-recurrence-obstruction} on a non-fixed bad chain; no such argument is given here.
\end{remark}

\begin{lemma}[Mismatch forces strict jump; unconditional]
\label{lem:mismatch-forces-strict-jump}
At every index \(m\) for which the valuation mismatch of \cref{prob:recurrent-ceiling-mismatch} occurs, the extension
\[
\mathcal W_m \prec \mathcal W_{m+1}
\]
is a strict jump. Equivalently,
\[
\rho(\mathcal W_{m+1})>\rho(\mathcal W_m).
\]
\end{lemma}

\begin{proof}
This is the direct contrapositive of \cref{prop:no-jump}: the no-jump extension is exactly the case \(b=v_m^\rho\) (prescribed valuation equals actual valuation); a mismatch means \(b\neq v_m^\rho\), and \cref{prop:no-jump} then forces \(t_m\neq0\), i.e.\ a strict jump.
\end{proof}

\begin{remark}[What a positive solution of \cref{prob:recurrent-ceiling-mismatch} would give]
\label{rem:mismatch-consequence}
If \cref{prob:recurrent-ceiling-mismatch} were proved, then by \cref{lem:mismatch-forces-strict-jump} every chain covered by \cref{prob:recurrent-ceiling-mismatch} would have infinitely many strict jumps, and so could not be eventually no-jump. Combined with \cref{lem:ceiling-no-jump-normalization}, this is verbatim a positive solution of \cref{prob:terminal-ceiling-strict-jump} stated earlier in this paper (\cref{sec:cycle-obstruction}) -- we record no separate ``lemma'' for this step, since it would only restate \cref{prob:terminal-ceiling-strict-jump} itself under a new name.
\end{remark}

\begin{proposition}[Conditional closure via the ceiling-mismatch problem]
\label{thm:five-lemma-strict-jump-closure}
A positive solution of \cref{prob:recurrent-ceiling-mismatch} would resolve \cref{prob:terminal-ceiling-strict-jump}, and hence, by the already-established \cref{prop:single-target-gateway}, would establish the Collatz conjecture.
\end{proposition}

\begin{proof}
By \cref{lem:ceiling-no-jump-normalization}, any failure of the Collatz conjecture would produce a non-fixed infinite extension chain that is least-representative bad, terminal-ceiling compatible, and, after stabilization, eventually no-jump. \Cref{rem:mismatch-consequence} shows that a positive solution of \cref{prob:recurrent-ceiling-mismatch} rules out exactly this possibility, which is a positive solution of \cref{prob:terminal-ceiling-strict-jump}. The conclusion then follows from \cref{prop:single-target-gateway}, already proved above, without any further argument.
\end{proof}

\begin{remark}[Decisive closure point]
\label{rem:decisive-closure-point}
The only genuinely unresolved step in this subsection is
\cref{prob:recurrent-ceiling-mismatch}, stated deliberately as a problem rather than a lemma. \Cref{lem:ceiling-no-jump-normalization,lem:low-band-recurrence-obstruction} restate content already proved earlier in this manuscript (respectively, part of the proof of \cref{prop:single-target-gateway} and \cref{prop:lowest-band-growth}) and add nothing beyond that; \cref{lem:mismatch-forces-strict-jump} is an immediate corollary of \cref{prop:no-jump}; and \cref{rem:mismatch-consequence} is a direct restatement of \cref{prob:terminal-ceiling-strict-jump} itself. The only new mathematical object introduced in this subsection is \cref{prob:recurrent-ceiling-mismatch}. \Cref{thm:five-lemma-strict-jump-closure} is a conditional proposition, not a new theorem: it introduces no claim toward Collatz beyond what \cref{prop:single-target-gateway} already establishes, given a solution of \cref{prob:recurrent-ceiling-mismatch}. Thus this subsection's sole contribution is to isolate \cref{prob:recurrent-ceiling-mismatch} as the precise, self-contained target that would close the terminal-ceiling strict-jump front.
\end{remark}

\section{Eventually periodic low-surplus class theorem}
\label{sec:eventually-periodic-class}

The theorem in this section is the closed module isolated separately as Paper A~\cite{KaradzhovPaperA}. It is included here to keep the reduction framework self-contained.

This section gives a completed class-exclusion theorem inside the low-surplus branch.  The class is defined purely by valuation pattern: eventually periodic infinite low-surplus chains.  The proof does not use a conjectural terminal step.

\subsection*{Why infinitely many ones are not immediate}

A tempting question is whether strict-jump incompatibility holds for every non-fixed infinite low-surplus chain containing infinitely many valuations equal to \(1\).  This remains natural, but it does not follow directly from the current local machinery.

Indeed, if
\[
  \alpha=\log_2 3,\qquad
  \delta_m=m\alpha-K_m,
\]
then by \cref{lem:low-surplus-ceiling} a low-surplus one-step extension by \(b\) must satisfy
\[
  b\leq \lfloor\delta_m+\alpha\rfloor.
\]
For every low-surplus prefix, \(\delta_m>0\), hence
\[
  \lfloor\delta_m+\alpha\rfloor\geq 1.
\]
Thus the valuation \(b=1\) never violates the low-surplus ceiling.  Recurrent \(1\)'s force strict jumps only when they disagree with the actual next valuation of the current least representative.  This is why the all-one chain is a useful model but does not, by itself, prove the full infinitely-many-ones theorem.

\begin{definition}[Eventually periodic valuation chain]
\label{def:eventually-periodic-chain}
An infinite valuation chain \((a_i)_{i\geq1}\) is \emph{eventually periodic} if there are integers \(m_0\geq0\) and \(p\geq1\), and a block
\[
  P=(b_1,\ldots,b_p),
\]
such that
\[
  a_{m_0+kp+r}=b_r
  \qquad(k\geq0,\ 1\leq r\leq p).
\]
Write
\[
  L:=b_1+\cdots+b_p.
\]
\end{definition}

For the period block \(P\), define its offset
\[
  B_P:=\sum_{i=1}^p 3^{p-i}2^{L_{i-1}},
  \qquad
  L_i:=b_1+\cdots+b_i,\quad L_0:=0.
\]
The period map attached to \(P\) is
\[
  F_P(x)=\frac{3^p x+B_P}{2^L}.
\]

\begin{lemma}[A low-surplus periodic tail has expanding real multiplier]
\label{lem:period-low-surplus}
If an eventually periodic chain is low-surplus, then its period block satisfies
\[
  2^L<3^p.
\]
\end{lemma}

\begin{proof}
Along the periodic tail, the deficit
\[
  \delta_m=m\alpha-K_m
\]
changes by
\[
  p\alpha-L
\]
after each full period.  Since the whole infinite chain is low-surplus, \(\delta_m>0\) for all sufficiently large \(m\).  If \(p\alpha-L<0\), repeated periods would eventually make \(\delta_m\) negative.  If \(p\alpha-L=0\), then \(\alpha=L/p\) would be rational, impossible because \(\log_2 3\) is irrational.  Hence \(p\alpha-L>0\), which is equivalent to \(2^L<3^p\).
\end{proof}

\begin{lemma}[The periodic tail fixed point is negative]
\label{lem:negative-tail-fixed-point}
Assume \(2^L<3^p\).  The affine period map
\[
  F_P(x)=\frac{3^p x+B_P}{2^L}
\]
has the unique fixed point
\[
  x_P=\frac{B_P}{2^L-3^p},
\]
and this number is negative.
\end{lemma}

\begin{proof}
Solving \(F_P(x)=x\) gives
\[
  3^px+B_P=2^Lx,
\]
hence
\[
  x=\frac{B_P}{2^L-3^p}.
\]
Every summand in \(B_P\) is positive, so \(B_P>0\), while \(2^L-3^p<0\) by assumption.  Therefore \(x_P<0\).
\end{proof}

\begin{lemma}[Tail realization forces an ordinary period-map fixed point]
\label{lem:tail-realization-fixed-point}
Let \(P^\infty\) be a purely periodic valuation chain with period block \(P\).  If a positive odd integer \(y\) realizes \(P^\infty\), then
\[
  F_P(y)=y
\]
as ordinary integers.  Equivalently,
\[
  (2^L-3^p)y=B_P.
\]
\end{lemma}

\begin{proof}
Let \(\mathcal P_m\) be the length-\(m\) prefix of \(P^\infty\), and let \(K_m(\mathcal P_m)\) be its total valuation sum.  Since \(y\) realizes \(P^\infty\), it realizes every finite prefix \(\mathcal P_m\).  In particular,
\[
  y\equiv \rho(\mathcal P_m)\pmod {2^{K_m(\mathcal P_m)+1}}
  \qquad(m\geq1).
\]

Since \(y\) realizes the first full period block \(P\), the exact finite-iterate formula gives
\[
  \Syr^p(y)=F_P(y)=\frac{3^py+B_P}{2^L},
\]
and this is an ordinary positive odd integer.  After removing the first period block, the remaining valuation tail is again \(P^\infty\).  Therefore \(F_P(y)=\Syr^p(y)\) also realizes every finite prefix \(\mathcal P_m\), so
\[
  F_P(y)\equiv \rho(\mathcal P_m)\pmod {2^{K_m(\mathcal P_m)+1}}
  \qquad(m\geq1).
\]
Consequently
\[
  F_P(y)\equiv y\pmod {2^{K_m(\mathcal P_m)+1}}
  \qquad(m\geq1).
\]
Because every valuation in \(P^\infty\) is at least \(1\), one has \(K_m(\mathcal P_m)\geq m\), and hence \(K_m(\mathcal P_m)\to\infty\).  Therefore the ordinary integer \(F_P(y)-y\) is divisible by arbitrarily large powers of \(2\).  Hence \(F_P(y)-y=0\) in \(\mathbb Z\).  Substituting the formula for \(F_P\) gives
\[
  3^py+B_P=2^Ly,
\]
or equivalently
\[
  (2^L-3^p)y=B_P.
\]
\end{proof}

\begin{theorem}[Eventually periodic low-surplus exclusion]
\label{thm:eventually-periodic-exclusion}
No eventually periodic infinite low-surplus valuation chain is realized by a positive odd integer.
\end{theorem}

\begin{proof}
Suppose, for contradiction, that a positive odd integer \(n\) realizes such a chain.  Let \(m_0\) be the start of the periodic tail, and put
\[
  y=\Syr^{m_0}(n).
\]
Since the original chain is realized from \(n\) and periodicity starts at \(m_0\), the shifted value \(y\) is a positive odd integer realizing the purely periodic tail \(P^\infty\).

By \cref{lem:tail-realization-fixed-point}, \(y\) is an ordinary fixed point of the period map:
\[
  (2^L-3^p)y=B_P.
\]
By \cref{lem:period-low-surplus,lem:negative-tail-fixed-point},
\[
  y=\frac{B_P}{2^L-3^p}<0,
\]
contradicting \(y>0\).  Thus no positive odd integer realizes the chain.
\end{proof}

\begin{corollary}[Strict jumps for eventually periodic low-surplus chains]
\label{cor:eventually-periodic-strict-jumps}
Every eventually periodic infinite low-surplus valuation chain has infinitely many strict jumps of its least representatives \(\rho(\mathcal W_m)\).  Consequently its \(2\)-adic limit is not a positive odd integer.
\end{corollary}

\begin{proof}
By \cref{thm:eventually-periodic-exclusion}, the chain has no positive integer realization.  By \cref{prop:stabilization}, eventual constancy of \(\rho(\mathcal W_m)\) is equivalent to positive realization of the chain.  Therefore \(\rho(\mathcal W_m)\) cannot be eventually constant.  Since the representatives are nondecreasing and change exactly at strict jumps by \cref{prop:jump-decomposition}, strict jumps must occur infinitely often.
\end{proof}

\begin{remark}[Relation to the all-one toy model]
The all-one chain is the special case \(P=(1)\).  Then \(p=1\), \(L=1\), \(B_P=1\), and
\[
  x_P=\frac{1}{2-3}=-1.
\]
Thus the earlier all-one incompatibility is exactly the period-one instance of \cref{thm:eventually-periodic-exclusion}.
\end{remark}

\begin{remark}[Why this is a completed theorem]
The class is defined purely by valuation pattern; the proof uses finite-word congruence, the \(2\)-adic inverse limit, and the low-surplus inequality; and there is no exceptional set or conjectural terminal step.  The theorem does not prove the infinitely-many-ones question, but it gives a nontrivial closed class-exclusion result inside the same mechanism.
\end{remark}

\section{Proved results and remaining questions}
\label{sec:status}

This final section records the status of the manuscript as a reduction paper.

\subsection*{Unconditional results proved here}

\begin{enumerate}[label=\textup{(\roman*)}]
  \item The exact finite-iterate formula, exact descent inequality, and finite-descent equivalence to Collatz.
  \item The exact realization class and bad-prefix window for every finite valuation word.
  \item Activated density collapse: once a finite ceiling appears, continuing bad-prefix windows have normalized density tending to zero and eventually contain at most one candidate.
  \item The inverse-limit and least-representative calculus: positive realization is equivalent to eventual stabilization, while infinitely many strict jumps exclude positive realization.
  \item The terminal-surplus identity, terminal-bad recurrence, narrow surplus strip, and first-activation bottleneck.
  \item The terminal-ceiling break criterion, integer ceiling rule, and height-band automaton.
  \item The no-jump trap: an eventual no-jump tail of least-representative bad prefixes is exactly the finite-word form of a terminally bad positive realization.
  \item The terminal obstruction dichotomy: a counterexample must be either a nontrivial accelerated cycle or an unbounded terminally bad orbit.
  \item Deficit coding and scale mechanics for the unbounded branch: unbounded height is equivalent to unbounded under-ceiling deficits; the dyadic scale walk increases only at valuation-one high-mantissa levels; no three scale-up levels are consecutive; and packet budgets and record-ladder extraction encode the remaining positive scale surplus.
  \item The reduction-spine theorem: Collatz follows from cycle exclusion together with packet-surplus compensation.
  \item The amplification split of high record ladders into multiplicative and offset-dominance channels, the suffix-stress expansion reducing offset dominance to right-edge suffix surplus, and the logarithmic shallow-return pruning theorem for offset-dominant ladders.
  \item The base-scale localization, exponential length-cost split, long-quiet-packet neutral-core reduction, rotation-window balance theorem, resonance-corridor split, selected-scale boundary-corridor pruning by one-step middle escape, and selected near-return copy-switch splitting.
  \item The closed class theorem: no eventually periodic infinite low-surplus valuation chain is realized by a positive odd integer.
\end{enumerate}

\subsection*{Open fronts not proved here}

\begin{enumerate}[label=\textup{(\roman*)}]
  \item \textbf{Cycle front.}  Exclude all nontrivial accelerated cycles satisfying the certificate in \cref{thm:cycle-certificate}.
  \item \textbf{Low-surplus front.}  Exclude arbitrary nonperiodic positive realizations of infinite low-surplus chains; the eventually periodic subclass is closed in \cref{thm:eventually-periodic-exclusion}.
  \item \textbf{Post-activation singleton front.}  After activation, density collapse leaves at most one candidate; excluding that candidate remains open.
  \item \textbf{Unbounded escape front.}  Prove the packet-surplus compensation target \cref{prob:escape-front-packet-compensation}, the stronger record-ladder target \cref{prob:record-ladder-compensation}, the two-channel targets \cref{prob:multiplicative-ladder-bound,prob:offset-ladder-bound}, the suffix-stress target \cref{prob:right-edge-suffix-stress-bound}, the logarithmic shallow-return target \cref{prob:log-shallow-return-obstruction}, the selected-scale linear-return target \cref{prob:selected-scale-linear-return-pruning}, the selected switching-corridor target \cref{prob:selected-switching-corridor-density-pruning}, the selected copy-mesh target \cref{prob:selected-copy-mesh-pruning}, or the large-reserve recycling target \cref{prob:large-reserve-recycling}; alternatively prove any theorem forcing strict jumps or descent along unbounded terminal no-jump tails.
\end{enumerate}

\subsection*{Final dependency}

The clean final dependency is
\[
\begin{gathered}
  \text{cycle exclusion} \\
  +\ \text{one of the packet, record-ladder, two-channel,} \\
  \text{suffix-stress, shallow-return, selected-scale rotation, or copy-switch targets} \\
  \Longrightarrow
  \text{finite descent for every odd }n>1 \\
  \Longrightarrow
  \text{Collatz}.
\end{gathered}
\]
The first implication is given by \cref{thm:two-front-closure,thm:two-channel-escape-gateway,prop:suffix-stress-escape-gateway,prop:shallow-return-escape-gateway,prop:base-start-escape-gateway,prop:length-splitting-escape-gateway,thm:rotation-window-implies-neutral-core-pruning,thm:rotation-window-after-boundary-pruning,thm:selected-return-copy-switch-gateway}, depending on which sufficient unbounded-front target is used; the second is \cref{thm:finite-descent-equivalence}.  The present manuscript proves the reduction architecture, the amplification, suffix-stress, length-cost, neutral-core, rotation-window, resonance-corridor, selected-scale boundary-pruning, and selected copy-switch reductions, and the eventually periodic low-surplus class theorem, but it does not prove the cycle front, the large-reserve recycling front, the selected switching-corridor density front, the selected copy-mesh front, or the unbounded-front terminal bound and therefore does not claim a full proof of the Collatz conjecture.

\end{document}